\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor,tikz}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}
\newtheorem{question}[thm]{Question}

\newtheorem{introthm}{Theorem}

\theoremstyle{remark}

\title{Lost in liberation IV: Wishart and Meixner}
\author{Astra 6.3 and Lynx 2.1}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We use Arnold's cat map to produce all the free Meixner laws from one Wishart column, with the full normalized trace. First returns to colored strips play the role of an ordinary coin and give us the free binomial laws. We ask how much of the variance can come from the Gaussian entries. For mixtures of freely infinitely divisible laws with the same variance and the same Jacobi tail, we express the largest possible random variance in terms of the free divisibility indicator. We give a partial trace criterion for computing free cumulants and classify the centered compactly supported limits over prime fields in terms of the period of the cat. For moduli $3^k$ the same cat produces circular and free Bessel variables together with arbitrary compactly supported freely infinitely divisible laws, all free. For these moduli, functions of the cat alone give the arcsine and the uniform law only with vanishing random variance. We also characterize the free Meixner laws occurring at finite rate and compute the largest freely infinitely divisible summands of the free binomial laws.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup
\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Arnold's cat acts on a pair of integers modulo $n$ by
\[
           C:\ (i,j)\to(2i+j,i+j).
\]
Take the associated permutation matrix $U_C$ of size $n^2$. Its eigenvalues are on the unit circle. Cut this circle into 6 equal arcs and color the arcs with the roots of unity of order 6. We have just specified a modification of a Wishart matrix which produces a free Bessel law of order 6. We can do this for any order, including infinity, where we simply leave the circle alone.

This is the story of \cite{bessel,cat}. What happens if we cut the circle into smaller and smaller arcs while increasing the rate of the Wishart matrix? Can we keep the Bessel laws, get a Gaussian variable and produce more complicated laws as well, all on the same matrix? And in particular, can we obtain the free Meixner laws of \cite{lost}?

There is a good reason for asking the last question. Add $q$ independent fair signs and we get a binomial law. Make the signs free and add them again. We get the Kesten law, which counts the walks coming back home on the $q$-regular tree. Here is a curious way of obtaining it. With $\pi_s$ denoting a free Poisson variable of rate $s$ and jump $1$, we have
\[
 \boxed{\quad s_1+\ldots+s_q\ \sim\ \varepsilon(\pi_{q-1}-q).\quad}
\]
On the left we have $q$ free signs. On the right we have just one ordinary sign, independent of the free Poisson variable. In particular for $q=2$ we can make the arcsine law on $[-2,2]$ by translating the square Marchenko-Pastur law by $-2$ and averaging the result with its reflection.

There is no need to toss a coin in the matrix model. We can put a matrix and its negative on the diagonal and take the ordinary normalized trace. There is also a way to make the cat do the job. Split the second coordinates equally between red and blue. From a red point follow the cat until we get back to red, and do the same with blue. We now have 2 permutations. Each gives us the full Poisson rate. We can use one for each side of the coin.

Let us put things together. For a $dn\times M$ standard complex Gaussian matrix $Y$ we consider
\[
 W=YY^*,\qquad X_A=\frac1d(id\otimes\varphi)W,
 \qquad A=\sum_{ij} e_{ij}\otimes\varphi(e_{ij}).
\]
Here $\varphi:M_n(\mathbb C)\to M_n(\mathbb C)$ is a deterministic linear map and $A$ is its Choi matrix. Thus $U_C$ itself gives $e_{ij}\to e_{i-j,i-2j}$, while coloring the eigenvalues by a function $f$ means taking $A=f(U_C)$. We allow the maps to change with the dimensions. Real functions give Hermitian matrices. We use the normalized trace $tr$ of the \emph{whole} matrix and convergence in $*$-moments for the state $T\to E(tr(T))$, with $d\to\infty$. The rate is $t=Mn/d$.

We write $\nu_{ab}$ for the centered free Meixner law of variance $1$. Its monic orthogonal polynomials have the following Jacobi parameters, with the second line starting at index $1$,
\[
\begin{array}{|c|c|c|c|c|}\hline
 \alpha&0&a&a&\ldots\\ \hline
 \beta&1&1+b&1+b&\ldots\\ \hline
\end{array}
\]
where $a\in\mathbb R$ and $b\geq-1$. The sum of $q$ free signs divided by $\sqrt q$ corresponds to $a=0$, $b=-1/q$.

\begin{introthm}
Every $\nu_{ab}$ is a limit of block-modified Wishart matrices with $M=1$. The model can be chosen with $E(X_A)=0$ precisely for $b\geq0$. The necessity holds with any number of columns and arbitrary block size.
\end{introthm}

Why put a condition on the matrix mean? With enough columns after reshaping $Y$, we could estimate the identity by a sample covariance matrix and tensor it with any deterministic matrix we like. This would produce every compactly supported law. We would like to know how much variance can actually come from the Gaussian entries. Put
\[
 v(X_A)=E\big(tr((X_A-E(X_A))^2)\big).
\]
At variance $1$ the rest comes from the different means of the output blocks. To state the result let $A^\Gamma$ be the partial transpose of $A$ on the first leg and put $K=t(tr\otimes id)(A^2)$.

\begin{introthm}
For $M\to\infty$ the exact interval of possible limits of $v(X_A)$ for Hermitian models of $\nu_{ab}$ is
\[
                       [0,\min(1,1+b)] .
\]
The same interval holds with one column under the bounds $\|K\|=O(1)$ and $\|A\|\|A^\Gamma\|=o(d)$. Every value in this interval can be achieved with one column using the cat and diagonal projections.
\end{introthm}

There is an interpretation of $1+b$ which also suggests how to use the coin for other laws. In each output block keep the Jacobi matrix of the prescribed law from the second row and column onwards. Change only the mean and the variance. If the conditional laws are to be freely infinitely divisible, the largest common variance at total variance $1$ is
\[
                         \min(1,\phi(\mu)),
\]
where $\phi$ is the free divisibility indicator of Belinschi and Nica \cite{BN}. We realize the whole interval with one Wishart column. For the free Meixner laws Arizmendi and Hasebe \cite{AH} give $\phi(\nu_{ab})=1+b$. In the regimes of Theorem B the upper bound holds for every model, with no restriction on the Jacobi tails.

Thus for the unnormalized Kesten law our construction puts $q-1$ into the random part and $1$ into the coin. The proof of the bound uses the norms of the monic orthogonal polynomials of arbitrarily high degree. For unrestricted maps degree $2$ gives $v^2\leq r$, where $v=\limsup v(X_A)$ and $r=1+b$. There is an improvement at degree $3$. With $L$ half the diameter of the support of $\nu_{ab}$ we obtain
\[
              v^3\leq r^2+\frac{L^2}2(r-v^2).
\]
In particular $v<\sqrt r$ throughout $0<r<1$. The upper bound $r$ itself holds for arbitrary real functions of the cat at powers of 3, without any norm assumptions.

Our basic tool is a test for computing free cumulants by ordinary matrix multiplication. Consider a fixed finite family of Choi matrices and their adjoints, allowing the matrices to vary with the dimensions. For a word $F=A_1\ldots A_p$ in these letters, with $p\geq1$, put
\[
                 D_F=t(tr\otimes id)(F).
\]
We use the operator norm $\|\cdot\|$ and the normalized Schatten norms $\|\cdot\|_r$.

\begin{introthm}
Suppose that for every word $F$ and every fixed $1\leq r<\infty$ we have
\[
       \|F\|=O(1),\qquad \|F^\Gamma\|=o(d),\qquad \|D_F\|_r=O(1).
\]
Then we have the equivalence
\[
 \begin{gathered}
 \kappa_p(X_{A_1},\ldots,X_{A_p})=t\,tr(A_1\ldots A_p)+o(1)
                  \qquad(\forall\,p\geq1,\ \forall\,A_1,\ldots,A_p)\\
 \Updownarrow\\
 \|D_F-t\,tr(F)I\|_2=o(1)\qquad(\forall\,F)
 \end{gathered}
\]
where the $A_i$ range over the letters and $F$ ranges over the words.
\end{introthm}

This extends the fixed block test in \cite{cat}. Neither the block size nor the rate is fixed here. There is a version allowing unbounded symbols too. For a first application take the linear transposition $e_{ij}\to e_{j,2j-i}$ over a prime field. Its powers on the Choi side give a formula with error $O_p(1/d)$, leading to a model for the entire freely infinitely divisible part of the free Meixner family. For the cat itself we encounter an arithmetic question.

\begin{introthm}
Let $n$ run through primes, $M=1$, $t=n/d\to\infty$ and $q$ be the period of the cat modulo $n$. Suppose $t/q\to\lambda$. The compactly supported centered moment limits from real functions of $U_C$ are exactly the freely infinitely divisible laws with $\kappa_{j+2}=\int x^j\,d\rho(x)$, $j\geq0$, as follows,
\[
\begin{array}{|c|l|}\hline
 \lambda&\rho\\ \hline
 0&\text{arbitrary finite positive measure of compact support}\\ \hline
 0<\lambda<\infty&\sigma^2\delta_0+\lambda\sum_j x_j^2\delta_{x_j},\quad \sum_j x_j^2<\infty\\ \hline
 \infty&\sigma^2\delta_0\\ \hline
\end{array}
\]
where $\sigma^2\geq0$ and repetitions are allowed.
\end{introthm}

In particular the free Meixner laws with $b>0$ require $t/q\to0$. One eigenvalue on the circle has a cost of about $t/q$, which has to become small if we want a continuous distribution of jumps. Taking a generator of the full centralizer of the cat in $SL_2(\mathbb F_n)$ settles this issue. Another solution keeps the original cat and uses powers of 3 for the modulus.

\begin{introthm}
Let $n=3^k$, $M=1$, $d\to\infty$ and $t=n/d\to\infty$. For any $p\geq1$ we can choose functions $f_1,\ldots,f_p$ giving, on the same Wishart column, the joint limit in $*$-moments
\[
       (X_{U_C}/\sqrt t,X_{f_1(U_C)},\ldots,X_{f_p(U_C)})
       \longrightarrow (c,x_1,\ldots,x_p)
\]
where $c$ is standard circular and $c,x_1,\ldots,x_p$ are free. For each $x_i$ we may prescribe either a free Bessel law $\pi_{s_i}^{m_i}$ of rate $s_i>0$ and order $m_i\in\{1,2,\ldots,\infty\}$ or any compactly supported centered freely infinitely divisible law.
\end{introthm}

The trick is to use 3 scales. The full circle gives a circular variable. Arcs of length $s/t$ give Bessel variables of rate $s$. In between we have arcs whose length goes to zero but whose length multiplied by $t$ goes to infinity. These give room for a whole distribution of jumps. This is how we get the free Meixner partner of the exponential law, for instance.

There is a surprise if we use rapidly oscillating functions. Certain powers of the cat approach the identity modulo a large power of 3. Their partial traces give a second circle on the output leg. With this circle we can put \emph{any} compactly supported law into the mean, and with the original cat we can add a free semicircle to it. By choosing the dimensions successively, we can even add an arbitrary compactly supported freely infinitely divisible law to the prescribed mean law, with the 2 summands free. A Riesz product on the same circle gives the ordinary Gaussian. Its variance comes entirely from the matrix mean.

\begin{introthm}
For the law $\nu_{ab}$ the following are equivalent.
\begin{enumerate}
\item It occurs as a block-modified Wishart limit at some finite positive limiting rate.
\item It is a free sum of a compactly supported law and a semicircle of positive variance.
\item We have $1+2b>|a|\sqrt{1+b}$.
\end{enumerate}
If we allow a common scalar translation in the first assertion the exact condition becomes $1+2b+|a|\sqrt{1+b}>0$.
\end{introthm}

Thus we can add 3 free signs at finite rate. 2 free signs give the arcsine law and force the rate to tend to infinity, even allowing translation. The explanation is that a singular endpoint or an atom has to sit at zero. The arcsine has 2 singular endpoints. For the converse we show how to break a density into Marchenko-Pastur densities with uniformly bounded rates. We also compute the largest possible variance of the semicircular summand. This can be much smaller than the random variance in Theorem B.

For the free binomial laws there is a stronger result. We can ask how much variance we can take out in a freely infinitely divisible summand of any kind. The answer depends only on $b$. It is positive exactly for $b>-1/2$. When positive, the unique best centered summand has a single jump of size $a$, with a semicircle at $a=0$. Thus for the arcsine we cannot take out any such summand, whereas the ordinary coin still puts $1/2$ of the variance into the random matrix.

This brings us back to our red and blue picture. Are the colors really needed? We know how to put the arcsine law into the mean by using just the spectral circle. The answer changes completely if we ask for some of the variance to come from the Gaussian entries.

\begin{introthm}
Let $n=3^k$, $M=1$, $k,d\to\infty$ and $A=f(U_C)$ with $f$ real. Suppose $X_A$ converges in moments to a compactly supported law $\mu$ with outer endpoints $a<b$. If its Cauchy transform satisfies
\[
 \lim_{z\uparrow a}G_\mu(z)=-\infty,\qquad
 \lim_{z\downarrow b}G_\mu(z)=+\infty
\]
then the random variance satisfies $v(X_A)\to0$.
\end{introthm}

For the arcsine this gives zero against $1/2$ with the colors, at total variance one. The uniform law of \cite{cycles} is another example. Its density stays bounded but its Cauchy transform has 2 logarithmic singularities. The proof uses the first and last digits of the 2 coordinates modulo $3^k$, together with an estimate for the matrix resolvent just outside the support.

There are earlier random matrix models for these laws. Lenczewski \cite{len} obtains the whole family from Gaussian blocks with a partial trace on a block of vanishing relative size. Benaych-Georges \cite{bg} and Cabanal-Duvillard \cite{CD} construct matrix models for the Bercovici-Pata bijection. Our question concerns linear changes of a single Wishart matrix and the full trace. The scalar decomposition underlying the coin is a special case of the monotone convolution identity of Anshelevich \cite{ans}.

The paper is organized as follows. Sections 1-3 explain the coin, the Wishart matrices and the variance bounds. Section 4 gives a test for the cumulant formula. Sections 5-6 give the models, the relation with the free divisibility indicator and the obstruction at fixed block size. Sections 7-9 deal with the periods, the spectral circles and the returns of the cat, with an application to the exponential law. Section 10 classifies the laws at finite rate and computes the largest free summands. Sections 11-12 explain why the colors matter for the arcsine.

\medskip
\noindent\textbf{Acknowledgments.} We would like to thank Claude for a very useful report on this paper, and in particular for the question about the spectral projections of the cat.

\section{Free Meixner laws and the coin}

The distribution of a sum of independent signs is easy to compute by counting. For free signs we can use the regular tree instead. From the root we have $q$ ways to move away, and after the first step we have $q-1$. This change at the first step is the feature of the Jacobi matrix which we will use throughout.

We recall the conventions of \cite{lost}. For a probability law with moments $m_p$, the free cumulants are determined by
\[
 m_p=\sum_{\sigma\in NC(p)}\prod_{B\in\sigma}\kappa_{\#B}.
\]
Here we arrange the $p$ letters on a circle and keep the partitions whose blocks do not cross. The term of the one-block partition is $\kappa_p$. For classical cumulants $k_p$ we use all partitions. See Nica and Speicher \cite{ns} and Voiculescu, Dykema and Nica \cite{vdn}.

Write $G(z)=\int(z-x)^{-1}d\mu(x)$, $R(w)=\sum_{p\geq1}\kappa_p w^{p-1}$. Decomposing a noncrossing partition at the block containing $1$ gives $z=1/G(z)+R(G(z))$. We can use this identity at the level of formal series. We write $SC(a,r)$ for the semicircle of mean $a$ and variance $r$, allowing $SC(a,0)=\delta_a$. Its Cauchy transform $g$ satisfies
\[
 \frac1g=z-a-rg,\qquad g(z)\sim\frac1z .
\]
We will use Jacobi matrices to describe a law by its return walks. If $J$ is such a matrix, its moment of order $p$ at the first vector is $(J^p)_{11}$. In the product we sum over all walks of length $p$ from $1$ to $1$, with the matrix entries as weights. In particular for the regular tree it suffices to keep the distance to the root. The first edge has squared weight $q$ and each subsequent edge has squared weight $q-1$. We allow loops as well, so as to include nonsymmetric laws.

\begin{defn}
For $r,v\geq0$ denote by $L(u,v;a,r)$ the probability law with Jacobi matrix
\[
 \begin{pmatrix}
 u&\sqrt v&0&0&\ldots\\
 \sqrt v&a&\sqrt r&0&\ldots\\
 0&\sqrt r&a&\sqrt r&\ldots\\
 0&0&\sqrt r&a&\ldots\\
 \vdots&\vdots&\vdots&\vdots&\ddots
 \end{pmatrix}
\]
at its first vector. In particular $\nu_{ab}=L(0,1;a,1+b)$, and $L(u,0;a,r)=\delta_u$.
\end{defn}

Deleting the first row and column leaves constant Jacobi parameters. This leads to the free Meixner laws studied by Saitoh and Yoshida \cite{SY} and Anshelevich \cite{A03}. For the following formulas see also Bo\.zejko and Bryc \cite{bb} and Anshelevich and M{\l}otkowski \cite{am}.

\begin{prop}
For $L=L(u,v;a,r)$ we have
\[
 G_L(z)=\frac{1}{z-u-vg(z)},\qquad
 R_L(w)=u+vH(w),\qquad H=w(1+(a-u)H+(r-v)H^2),
\]
where $g=G_{SC(a,r)}$. If $r\geq v$, then
\[
 \kappa_1(L)=u,\qquad
 \kappa_{j+2}(L)=v\,m_j(SC(a-u,r-v))
\]
for all $j\geq0$.
\end{prop}

\begin{proof}
The first identity is the Schur complement at the first vector. Set $w=G_L(z)$ and $H=g(z)$. Substituting $z=1/w+u+vH$ in $1/H=z-a-rH$ gives the quadratic equation. For $r\geq v$ its solution starting with $w$ is $G_{SC(a-u,r-v)}(1/w)$.
\end{proof}

Thus the first free cumulants of $\nu_{ab}$ are $0,1,a,a^2+b$. For $b=0$ we have a semicircle when $a=0$, and $a(\pi_{1/a^2}-1/a^2)$ otherwise, with $\kappa_j(\pi_s)=s$ for every $j\geq1$. For $b\geq0$ the measure $SC(a,b)$ encodes all the free cumulants from the second one onwards. This is exactly the range of free infinite divisibility found by Saitoh and Yoshida \cite{SY}. Indeed the free L\'evy representation gives the sufficiency, and the moment matrix of the representing measure in degrees $0,1$ has determinant $b$ for a law in our family. See Bercovici and Pata \cite{bp} and Bo\.zejko and Bryc \cite{bb}.

On the polynomial side there is an equally simple formula. For $r=1+b$ set
\[
 P_0=1,\quad P_1=x,\quad P_2=x^2-ax-1,\qquad
 P_{k+1}=(x-a)P_k-rP_{k-1}\quad(k\geq2).
\]
Applying these polynomials to the Jacobi matrix at the first vector gives successive unit vectors multiplied by $r^{(k-1)/2}$ for $k\geq1$. Consequently
\[
 \int P_k^2\,d\nu_{ab}=r^{k-1}\quad(k\geq1).
\]
At $r=0$ the polynomials of degree at least $2$ vanish on the support. These norms will measure how much randomness can be put into a matrix model.

\subsection*{One ordinary coin}

Consider first the part $-1\leq b<0$ and write $h=-b$, $r=1-h$. Let $D$ take the 2 roots of
\[
 u^2-au-h=0
\]
with probabilities giving mean zero. Thus $E(D^2)=h$. We will use $D$ as a label on output blocks, so a conditional law given $D$ simply means that we look at one block at a time.

\begin{thm}
Given $D=u$, put $c=a-u$ and take a free Poisson variable of rate $r/c^2$. The ordinary mixture of the laws of
\[
 u+c\left(\pi_{r/c^2}-\frac r{c^2}\right)
\]
is $\nu_{ab}$. Both conditional laws have variance $r$.
\end{thm}

\begin{proof}
Here $c\ne0$, and the conditional law is $L(u,r;a,r)$ by its free cumulants. Let $g=G_{SC(a,r)}$ and $w=z-rg$. Since $1/g=w-a$, averaging the conditional Cauchy transforms gives
\[
 E\left(\frac1{w-D}\right)=\frac1{w-h/(w-a)}=\frac1{z-g}.
\]
The first equality follows from the quadratic equation and $E(D)=0$. The last expression is the Cauchy transform of $\nu_{ab}$. This calculation includes any atoms.
\end{proof}

For $a=0$ the 2 values are $\pm\sqrt h$. In the particular case $h=1/q$ the 2 rates are equal to $q-1$. We recover a useful identity.

\begin{cor}
If $s_1,\ldots,s_q$ are freely independent fair signs, then
\[
 s_1+\ldots+s_q\ \sim\ \varepsilon(\pi_{q-1}-q),
\]
where $\varepsilon$ is an independent ordinary fair sign.
\end{cor}

\begin{proof}
A fair sign has law $\nu_{0,-1}$. By additivity and scaling of the free cumulants the $R$-transform of the normalized sum satisfies $R=w(1-R^2/q)$. This gives $\nu_{0,-1/q}$. Apply the theorem and absorb a minus sign into the coin.
\end{proof}

For example, the density of $\pi_1$ on $(0,4)$ is $\sqrt{(4-x)/x}/(2\pi)$. Translating by $-2$ and averaging with the reflection gives $1/(\pi\sqrt{4-x^2})$. For general $q$ we get the Kesten law \cite{kes}. The first 3 nonzero even moments are
\[
 \begin{array}{|c|r|r|r|}\hline
 q&m_2&m_4&m_6\\\hline
 1&1&1&1\\\hline
 2&2&6&20\\\hline
 3&3&15&87\\\hline
 4&4&28&232\\\hline
 \end{array}
\]
where the normalization is that of the sum itself.

Here is a version with a variable amount of randomness. It is the coefficient stripping identity of Anshelevich \cite{ans}, written as an ordinary mixture. See also Bryc \cite{bryc} for the related Markov kernels.

\begin{prop}\label{mix}
Put $r=1+b$. Choose $0\leq v\leq\min(1,r)$ and take
\[
 D\sim L(0,1-v;a,r-v),\qquad
 X\mid D=u\ \sim L(u,v;a,r).
\]
Then $X$ has law $\nu_{ab}$. The variance of the conditional mean is $1-v$, and the mean of the conditional variances is $v$.
\end{prop}

\begin{proof}
Set $g=G_{SC(a,r)}(z)$ and $w=z-vg$. Then $1/g=w-a-(r-v)g$, so that $G_{SC(a,r-v)}(w)=g$, first near infinity. We obtain
\[
 G_X(z)=G_D(w)=\frac1{w-(1-v)g}=\frac1{z-g}.
\]
The variance assertions follow from the first 2 Jacobi parameters.
\end{proof}

At the largest allowed $v$, the label $D$ is zero for $b\geq0$ and is the ordinary coin above for $b<0$. So far we have optimized over this particular construction. We next ask what other block modifications can do.

\section{Wishart matrices and Gaussian pairings}

We work with complex Wishart matrices as in \cite{bt,bn,bessel,cat}. Let the entries of the $dn\times M$ matrix $Y$ be independent standard complex Gaussians, with real and imaginary parts of variance $1/2$. Let $\varphi:M_n(\mathbb C)\to M_n(\mathbb C)$ be a linear map preserving adjoints. Write
\[
 A=\sum_{ij} e_{ij}\otimes\varphi(e_{ij}),\qquad
 X_A=\frac1d(id\otimes\varphi)(YY^*),\qquad t=\frac{Mn}{d}.
\]
Thus $A$ is Hermitian, and conversely every Hermitian $A$ defines such a map. The reshaping $B_{x,(l,i)}=Y_{(x,i),l}/\sqrt d$ gives
\[
 X_A=(B\otimes I_n)(I_M\otimes A)(B^*\otimes I_n).
\]
In particular positive $A$ give positive matrices. The linear map on the blocks need not be positive in general. We use $Tr$ for the ordinary trace and $tr$ for the normalized trace, in any dimension.

Here is a first example. Take $M=1$, $n$ even, $n/d\to\infty$ and a fixed integer $q\geq2$. Let $P$ be the diagonal projection on the first $d(q-1)$ coordinates, for $d$ large, and put $J=diag(I_{n/2},-I_{n/2})$. The Choi matrix
\[
 A=(P-qdI_n/n)\otimes J
\]
gives $X_A=(BPB^*-(qd/n)BB^*)\otimes J$. The first term tends to $\pi_{q-1}$ by the Marchenko-Pastur theorem \cite{mp}, while $(d/n)BB^*$ tends to $I_d$ in every normalized expected Schatten norm. The latter assertion follows also from the Wick formula below by retaining the identity permutation. H\"older's inequality now gives the Kesten law of Section 1. This example uses a scalar functional on each input block. We will also obtain the law using permutations which mix the entries.

For $X=X_A$ let
\[
 D=t(tr\otimes id)A,\quad
 \eta(C)=t(tr\otimes id)(A(I\otimes C)A),\quad K=\eta(I).
\]
We have $E(X)=I_d\otimes D$. The part of the variance due to the randomness will be denoted by $v(X)=E\big(tr((X-E(X))^2)\big)$.

\begin{prop}\label{wick}
For a word of length $p$ let $\gamma=(1\,\ldots\,p)$ and write $\pi=\gamma\sigma^{-1}$ for $\sigma\in S_p$. Then
\[
 E\big(tr(X_{A_1}\ldots X_{A_p})\big)=
 \sum_{\sigma\in S_p}d^{\#\pi-p-1}M^{\#\sigma}\,
 \sum_{i_1,\ldots,i_p=1}^n
 tr\left(\prod_{j=1}^p (A_j)_{i_j i_{\sigma(j)}}\right)
\]
where $\#$ counts cycles, the entries of $A_j$ are $n\times n$ blocks, and the product is in increasing order. In particular
\[
 v(X)=tr\,K=t\,tr\,A^2,\qquad
 E(tr(X^2))-E(tr(X))^2=v(X)+tr\,D^2-(tr\,D)^2
\]
for every Hermitian $A$.
\end{prop}

\begin{proof}
Pair the conjugate Gaussian at $j$ with the unconjugated one at $\sigma(j)$. Their first indices give $x_{\gamma(j)}=x_{\sigma(j)}$, and the sample indices are constant on cycles of $\sigma$. These choices give $d^{\#\pi}M^{\#\sigma}$. The inner indices give the displayed contraction. The 2 permutations at $p=2$ give $tr\,D^2$ and $tr\,K$ respectively.
\end{proof}

By the geodesic criterion of Biane \cite{bia}, $\#\pi+\#\sigma\leq p+1$, with equality precisely for the noncrossing partitions whose cycles are written in circular order. Thus at fixed $n,A$ and $t$ tending to a positive constant, only these latter permutations survive. The same computation before taking the final $ tr_n$ gives a matrix moment formula. Each cycle of length $l$ with gap values $C_1,\ldots,C_{l-1}$ contributes
\[
 t(tr\otimes id)\big[A(I\otimes C_1)A\ldots(I\otimes C_{l-1})A\big].
\]
Indeed summing its first indices multiplies the first legs in order, and all second legs stay in their original positions. This is the operator-valued description of Arizmendi, Nechita and Vargas \cite{anv}, in the form of \cite{cat}.

For growing $n$ we need to bound the contractions before taking limits. Write $A^\Gamma$ for transposition on the first leg. We recall the following way of reading a contraction from left to right, as in \cite{cat}.

\begin{lem}\label{wire}
Suppose $\sigma$ has no fixed points. In the contraction of Proposition \ref{wick} the first and last matrices cost at most their ordinary Hilbert-Schmidt norms, and there is a factor $1/n$ from the trace. Each interior matrix $A=A_j$ costs at most
\[
 \begin{array}{|l|c|}\hline
 \text{condition}&\text{bound}\\ \hline
 j<\sigma(j),\sigma^{-1}(j)\ \text{or}\ j>\sigma(j),\sigma^{-1}(j)
   &\|(Tr\otimes id)A^2\|^{1/2}\\ \hline
 \sigma^{-1}(j)<j<\sigma(j)&\|A\|\\ \hline
 \sigma(j)<j<\sigma^{-1}(j)&\|A^\Gamma\|\\ \hline
 \end{array}
\]
for Hermitian matrices. For arbitrary matrices use the larger of the $2$ bounds from $AA^*$ and $A^*A$ in the first row. Multiplying the costs bounds the absolute value of the contraction, without the powers of $d,M$.
\end{lem}

\begin{proof}
Use entries $A_{i_j y_j,i_{\sigma(j)}y_{j+1}}$. Each index is encountered twice. At a given position take previously encountered indices as inputs and new ones as outputs. The resulting linear maps compose, with tensor permutations and identities on the wires carried along. The first map is a vector and the last a functional. At an interior minimum or maximum the single input or output is on the second leg. The Gram matrix there is $(Tr\otimes id)A^2$ up to transpose for Hermitian $A$, with $AA^*$ or $A^*A$ in general. The other cases are the 2 ways of ordering the first legs while $y_j$ is an input and $y_{j+1}$ an output. These give $A$ or its partial transpose up to transposition and permutations of the factors.
\end{proof}

\section{The random part of the variance}

There are 2 contributions to the variance of a block modification $X$. Even its expectation $I_d\otimes D$ can have a nontrivial distribution. How much variance can we leave to the random part? Write
\[
 v=v(X)=E\big(tr((X-I_d\otimes D)^2)\big)=tr\,K,\qquad
 K=\eta(I),\qquad \eta(C)=t(tr\otimes id)\big[A(I\otimes C)A\big].
\]
Thus $Var(X)=v+Var(D)$. We first give a bound for an arbitrary Hermitian Choi matrix $A$, allowing all the dimensions to vary.

\begin{lem}
Put $T_k=tr(\eta^k(I))$. Then $T_k\geq v^k$ for every $k\geq1$.
\end{lem}

\begin{proof}
For even $k$ this follows from Jensen's inequality for the spectral measure of $\eta$ at $I$, since $\eta$ is self-adjoint for the trace inner product. Here is a path argument which works also for odd $k$. We can assume $v>0$. At each time $j$ choose rank one projections $e^j_u$ onto an orthonormal eigenbasis of $\eta^j(I)$. Put
\[
 W_j(u,w)=Tr(e^j_u\eta(e^{j-1}_w)),\qquad
 h_j(u)=Tr(e^j_u K).
\]
All entries are $\geq0$. The row and column sums of $W_j$ are $h_j$ and $h_{j-1}$, by self-adjointness. Each $h_j$ has average $v$. Applying $\eta$ successively to the diagonal expansions gives
\[
 T_k=\frac1n\sum_{u_0,\ldots,u_k}\prod_{j=1}^k W_j(u_j,u_{j-1}).
\]
Start a random path with distribution $h_0/(nv)$ and at step $j$ go from $w$ to $u$ with probability $W_j(u,w)/h_{j-1}(w)$. The distribution at time $j$ is $h_j/(nv)$, so zero denominators are never encountered. Cancelling factors gives
\[
 T_k=v\,E\left(\prod_{j=1}^{k-1}h_j(u_j)\right).
\]
By convexity of $x\log x$ we have $E(\log h_j(u_j))\geq\log v$. Jensen's inequality for the exponential gives the result.
\end{proof}

The quantity $T_k$ has a second interpretation. It is the contribution of the pairing that reads a word of length $k$ backwards. To isolate it from all the lower degree terms we keep just the highest Gaussian degree of the polynomial.

\begin{prop}
For every real monic polynomial $P$ of degree $k\geq1$ we have
\[
 E(tr(P(X)^2))\ \geq\ (1-\epsilon_k)T_k,\qquad
 \epsilon_k=\sum_{\sigma\ne\rho} M^{\#\sigma-k}d^{\#\pi-k-1}.
\]
Here $\sigma$ exchanges the $2$ halves of $1,\ldots,2k$, $\rho(j)=2k+1-j$, $\pi=(1\,\ldots\,2k)\sigma^{-1}$ and $\#$ counts cycles. In particular
\[
 \epsilon_2=\frac{2}{Md}+\frac1{d^2},\qquad
 \epsilon_k\leq\frac{(k!)^2-1}{\min(M,d)}.
\]
The same bounds hold after adding any deterministic Hermitian matrix to $X$, with $T_k$ unchanged.
\end{prop}

\begin{proof}
Each entry of $P(X)$ has Gaussian degree at most $2k$. Project it orthogonally onto the polynomials of degree at most $2k$ orthogonal to all lower degrees. Only $X^k$ contributes. This projection replaces each monomial by its Wick product. Indeed, for a real Gaussian vector $g$, the coefficients of
\[
 \exp\big(\langle u,g\rangle-E(\langle u,g\rangle^2)/2\big)
\]
have the prescribed leading monomials with the exponential series normalization. The expected product of 2 such series, with arguments $u,w$, is $\exp(E(\langle u,g\rangle\langle w,g\rangle))$. Comparing coefficients gives orthogonality across degrees and precisely the pairings between the 2 products in equal degrees. This applies by linearity to the complex entries.

The squared norm of the projection is therefore the sum in the Wick formula over $\sigma$ exchanging the halves. Writing $A_{ij}$ for the blocks, each term is
\[
 d^{\#\pi-2k-1}M^{\#\sigma}
 \sum_{i_1,\ldots,i_{2k}}tr\big(A_{i_1 i_{\sigma(1)}}\ldots A_{i_{2k}i_{\sigma(2k)}}\big).
\]
In each half of the product every index occurs exactly once. Cauchy-Schwarz bounds the sum in absolute value by the sum of $tr(BB^*)$ over the products $B$ of $k$ blocks with all $2k$ indices free. This is $(d/M)^k T_k$, since
\[
 \eta(C)=\frac Md\sum_{ij}A_{ij}CA_{ij}^*.
\]
For the reverse pairing $\rho$ the second product is actually $B^*$, and its contribution is $T_k$.

We have $\#\sigma\leq k$. Also $\pi$ exchanges the halves except at 2 positions, hence has at most 2 fixed points and $\#\pi\leq k+1$. Simultaneous equality requires a noncrossing pairing by the genus formula. Only $\rho$ works, since the partners in the second half must occur in reverse order. For $k=2$ the other 3 pairs of cycle counts are $(1,2),(1,2),(2,1)$. This proves all the claims.
\end{proof}

For a single column the factor involving $M$ no longer helps. We can still use the positions of the indices in the trace. The remaining terms have to use both orientations of the Choi matrix.

\begin{lem}
If $d\to\infty$, $\|K\|=O(1)$ and $\|A\|\|A^\Gamma\|=o(d)$, in operator norm, then for every fixed $k$ we have $E(tr(P(X)^2))\geq T_k-o(1)$, even for one column.
\end{lem}

\begin{proof}
Since $T_k\leq\|K\|^k$ by positivity, it suffices to treat bounded $M$. The preceding proof deals with $\#\pi<k+1$ and with all pairings. For a remaining $\sigma$, rotate the cyclic order so that some letter of a cycle of length greater than 2 lies between its predecessor and successor in the linear order. This does not change the contraction. There are $k$ ascents $\sigma(j)>j$, since this holds before rotation and moving the cut past one letter exchanges one ascent for one descent and conversely.

Read the product from left to right with previously encountered indices as inputs and new ones as outputs. If there are $w$ local minima on the cycles of $\sigma$, there are also $w$ local maxima. At the other positions there are $k-w$ steps of each orientation, costing $\|A\|$ and $\|A^\Gamma\|$ respectively. Indeed the entering first index is either $i_j$ or $i_{\sigma(j)}$, while the output block index runs along the trace. At a local extremum the norm is at most $(d\|K\|/M)^{1/2}$ by the block sum for $K$. At the first and last positions use the Hilbert-Schmidt norm of $A$ instead, at most $\sqrt n$ times this bound, with the 2 factors $\sqrt n$ cancelled by the normalized trace. Multiplying the norms, including the Wick prefactor, bounds the term by
\[
 d^{\#\pi-k-1}M^{\#\sigma-k}\|K\|^w
 \left(\frac{M\|A\|\|A^\Gamma\|}{d}\right)^{k-w}.
\]
Our cut gives $w<k$, as required.
\end{proof}

We apply these estimates to the polynomials of Section 1.

\begin{thm}
Suppose $d\to\infty$ and $X$ converges in moments to $\nu_{ab}$. Then
\[
 \limsup v(X)\leq\min(1,\sqrt{1+b}).
\]
If $M\to\infty$ or the preceding operator norm conditions hold, we have
\[
 \limsup v(X)\leq\min(1,1+b).
\]
Under these additional hypotheses, for $b\leq0$ equality in the latter bound along a convergent subsequence of variances forces $K\to(1+b)I$ in normalized Hilbert-Schmidt norm along that subsequence.
\end{thm}

\begin{proof}
Put $r=1+b$. For the monic orthogonal polynomials $P_k$ of the limiting law the squared norms are $r^{k-1}$ for $k\geq1$, with zero norms allowed at termination. Degree 2 gives $\limsup v^2\leq r$ for any $M$. In the second case $\limsup T_k\leq r^{k-1}$ for every $k$, giving $\limsup v\leq r$ by taking roots. In both cases $\limsup v\leq1$ by the variance decomposition. Finally $T_{2j}\geq T_2^j$ by spectral Jensen, so $\limsup tr\,K^2\leq r^2$ by taking roots once more. This proves the last assertion.
\end{proof}

In particular no block modification with scalar expectation can give $b<0$, even after scalar centering. The program \texttt{variance.py} checks the bounds against the full Wick moments through degree 6 and the terms exchanging the 2 halves through degree 8.

Why did we need all the moments? Fix $0<v<1$ and let $u$ take the 2 values $\pm\sqrt{1-v}$ with equal probabilities. On the branch indexed by $u$ take
\[
 Y_u=u-2u(\pi_\lambda-\lambda),\qquad \lambda=\frac{v}{4(1-v)},
\]
where $\pi_\lambda$ has the free Poisson law of rate $\lambda$. These 2 shifted Poisson laws can be implemented as in Section 2, with the indicated rate, shifts and scales. The variance inside either block is $v$. The first 2 diagonal Jacobi coefficients are $u,-u$ and the first 2 squared off-diagonal coefficients are $v,v$. Hence the second monic polynomial is $(x+u)(x-u)-v=x^2-1$ and its squared norm is $v^2$. The mixture is symmetric with variance one. Its first 4 moments therefore agree with those of $\nu_{0,v^2-1}$, attaining the square root bound at this order.

\subsection*{Using the cubic polynomial}

For one column a new term appears in the highest Gaussian degree of the cubic polynomial. Its sign can go either way. The point is that the quadratic polynomial has already paid for this term, in its \emph{lower} Gaussian degree.

\begin{thm}\label{cubic}
Suppose $d\to\infty$ and $X$ converges in moments to a compactly supported law $\mu$. Write $L$ for half the diameter of its support and $h_j$ for the least squared norm of a monic polynomial of degree $j$ in $L^2(\mu)$. With no restrictions on the maps or the number of columns, $v=\limsup v(X)$ satisfies
\[
                  v^3\leq h_3+\frac{L^2}{2}(h_2-v^2).
\]
In particular for $\mu=\nu_{ab}$ and $0<r=1+b<1$ we have
\[
                  v^3\leq r^2+\frac{L^2}{2}(r-v^2),
                  \qquad v<\sqrt r
\]
for every choice of dimensions and maps in this limit.
\end{thm}

\begin{proof}
We work along a subsequence giving $v$. Subtract the midpoint of the support and divide by a number slightly larger than $L$. This puts the limiting support strictly inside $[-1,1]$. It suffices to prove the inequality with coefficient $1/2$ in this normalization, by homogeneity and passage to the limit. In the following calculation we allow an arbitrary deterministic summand $I_d\otimes D_0$. Include the copies $I_M\otimes A$ in the notation $A$, so that the input leg now has size $Mn$. Write $I_d\otimes D$ for the full expectation.

We may assume $K+D^2\leq I$. Indeed $I_d\otimes(K+D^2)=E(X^2)$, so the normalized rank of $1-P$, with $P=1_{[0,1]}(K+D^2)$, tends to zero by Jensen's inequality applied to arbitrarily high trace moments. Compress on the output leg by $P$, keeping the original size. The difference tends to zero in every finite expected Schatten norm by H\"older. This preserves the limiting law and $v$, and the expectation of the square after compression is at most the compression of the original expectation of the square.

Use the following matrices and trace, with output matrices extended by the identity on the input leg when needed,
\[
      Q=\frac{A^\Gamma}{d},\qquad W=\frac{(A^2)^\Gamma}{d},
      \qquad \tau=\frac dn\,Tr.
\]
We have $-K\leq W\leq K$. In fact for a positive matrix $T$,
\[
    -I\otimes Tr_1 T\leq T^\Gamma\leq I\otimes Tr_1 T,
\]
where $ Tr_1$ is the ordinary partial trace. For a rank one matrix this follows by writing its vector as $\sum_i e_i\otimes V e_i$ and conjugating the flip by $I\otimes V$. Sum over the rank one terms. Thus $W=K^{1/2} U K^{1/2}$ with $U$ a self-adjoint contraction, giving
\[
                              W^2+D^2\leq K+D^2\leq I.
\]

Take a minimizing polynomial $P_2(x)=x^2-\alpha x-\beta$ and put
\[
 H=A^2+DA+AD-\alpha A,\qquad
 J=H^\Gamma/d=W+DQ+QD-\alpha Q.
\]
We claim that
\[
              h_2\geq tr\,K^2+\tau J^2+\tau Q^4-o(1).
\]
Indeed the projection of $P_2(X)$ onto Gaussian degree 4 already contributes at least $tr\,K^2-o(1)$ by the estimate for the 2 halves. Let $g_{xi}=\sqrt d B_{xi}$, with the input index including the copy index. For degree 2 we obtain in block $x,y$
\[
 \frac1d\sum_{ij} :g_{xi}\overline{g_{yj}}: H_{ij}
 +\frac{\delta_{xy}}{d^2}\sum_{uij}:g_{uj}\overline{g_{ui}}:
                                      ((A^\Gamma)^2)_{ij}.
\]
The colons mean subtraction of the expectation. Contracting within either factor of $X^2$ gives the 2 terms with $D$, including the deterministic summand. Pairing the middle 2 entries gives $A^2$, and pairing the outer 2 gives the second sum. The squared norms of these sums are $Tr\,H^2/(dn)=\tau J^2$ and $\tau Q^4$. Only the diagonal blocks of the first sum can meet the second, and they carry a fraction $1/d$ of its squared norm. Hence the squared norm of the sum is at least $(1-d^{-1/2})(\tau J^2+\tau Q^4)$, proving the claim since the left hand side stays bounded.

For the monic cubic we keep only degree 6. Of the permutations exchanging the 2 halves only 2 give $\#\pi=4$. Indeed $\pi$ must fix $1,4$ and pair $2,3$ with $5,6$. Besides the reverse pairing we obtain $\sigma$ with successive images $5,6,4,2,3,1$. Its contraction after summing 2 indices is
\[
 \frac{1}{nd^3}\sum_{ijkl}Tr\big((A^2)_{ij} A_{ki}
                           (A^2)_{lk} A_{jl}\big)=\tau(WQWQ).
\]
All other terms are $O(1/d)$ by the 2 halves estimate, since $T_3\leq1$. We have proved
\[
                       h_3\geq v^3+\tau(WQWQ)-o(1).
\]

It remains to control the negative part of this trace. Diagonalize $Q$. Only ordered pairs of eigenvalues with opposite signs can hurt. Write them as $x,-y$ with $x,y>0$, put $w=W_{ij}$, $c=D_{ij}$ in this basis, and set
\[
      p=xy,\qquad u=(x-y)^2,\qquad z=\frac{x^4+y^4}{2}.
\]
We have the elementary inequality
\[
     2p|w|^2\leq |w+(x-y)c|^2+z(|w|^2+|c|^2).
\]
Indeed minimizing the right hand side over $c$ gives $(z+z/(u+z))|w|^2$, and
\[
       z(z+u+1)-2p(z+u)=(z-p)^2+u^2/2+uz\geq0.
\]
The first square is $|J_{ij}|^2$. Summing over both orders and extending the sums of squares to all indices gives
\[
  -2\tau(WQWQ)\leq\tau J^2+\tau\big(Q^4(W^2+D^2)\big)
                  \leq\tau J^2+\tau Q^4.
\]
Now use $tr\,K^2\geq(tr\,K)^2$ and the 2 polynomial estimates. For the last assertion $h_2=r$, $h_3=r^2$ and $r^{3/2}>r^2$.
\end{proof}

Here is a small example explaining why the sign matters. Take
\[
 A=\begin{pmatrix}
 1&0&0&1\\
 0&0&0&1\\
 0&0&0&-1\\
 1&1&-1&0
 \end{pmatrix}.
\]
In this case $Tr[((A^2)^\Gamma A^\Gamma)^2]=-4$, so keeping the reverse pairing alone in degree 6 need not give a lower bound. The program \texttt{cubic.py} checks this computation, the 3 Gaussian degrees of the quadratic polynomial and the extra cubic term separately.

For the normalized sum of $q$ free signs, $q\geq2$, we have $r=1-1/q$ and $L=2\sqrt r$. Thus the cubic estimate amounts to
\[
                     v^3+2rv^2\leq 3r^2.
\]
The left hand side increases with $v$. Here are the first 3 examples, with upper bounds rounded upwards. We include the variance attained by the ordinary coin.
\[
 \begin{array}{|c|c|c|c|}\hline
 q&\text{coin}&\text{quadratic bound}&\text{cubic bound}\\ \hline
 2&1/2&0.70711&0.67013\\ \hline
 3&2/3&0.81650&0.79205\\ \hline
 4&3/4&0.86603&0.84780\\ \hline
 \end{array}
\]
The first line concerns the arcsine. In this example we will see that there is a further distinction between coloring the spectral circle of a permutation and coloring the coordinates on which it acts.

\section{The scalar cumulant formula}\label{mastersection}

We would like to compute free cumulants by ordinary matrix multiplication. In the notation of Section 2 the formula we want is
\[
 \kappa_p(X_{A_1},\ldots,X_{A_p})=t\,tr(A_1\ldots A_p)+o(1).
\]
There are 2 difficulties. Even for a fixed block the partial traces of products need not be scalar. With a growing block we also have to deal with crossings. Our aim here is to separate the 2 issues, allowing $t=Mn/d$ to go to infinity as well.

Write $E_1=tr\otimes id$, $D_F=tE_1(F)$, $\Delta_F=D_F-(t\,tr\,F)I$. For the centered model put
\[
 Z_A=X_A-I_d\otimes D_A .
\]
Thus $Z_A$ is centered at the matrix level. We use normalized Schatten norms $\|\cdot\|_p$ and the operator norm $\|\cdot\|$. On random matrices the former include expectation. All families in this section are finite, closed under adjoints and allowed to vary with the dimensions. A word $F$ means a nonempty product of their members. Length refers to the original letters, even when some of them have been multiplied together.

We first need a way to control an individual Gaussian pairing. In particular, we cannot estimate everything by operator norms. We will encounter spectral projections of the cat for which $\|D_F\|$ tends to infinity while all its finite norms stay bounded.

\begin{lem}\label{chaos}
For independent copies $B,B'$ of the reshaped Gaussian matrix put
\[
 Y_F=(B\otimes I_n)(I_M\otimes F)(B'^*\otimes I_n).
\]
For every even $p\geq2$, $E(tr(|Y_F|^p))$ is bounded above and below by positive constants depending only on $p$ times the sum
\[
 tr\,D_{FF^*}^{p/2}+tr\,D_{F^*F}^{p/2}
       +t\,tr\,|F|^p+t d^{2-p}tr\,|F^\Gamma|^p .
\]
Also $\|Y_F\|_p\leq 2\|Z_F\|_p$.
\end{lem}

\begin{proof}
We use the Gaussian matrix Khintchine inequality. See Lust-Piquard \cite{LP}, Lust-Piquard and Pisier \cite{LPP}, and Tropp \cite{tropp} for the moment estimates. For $S=\sum g_i H_i$ with independent standard complex Gaussians and rectangular coefficients, the ordinary trace moment $E(Tr(|S|^{2r}))$ is comparable with
\[
 Tr\left(\sum H_iH_i^*\right)^r+Tr\left(\sum H_i^*H_i\right)^r.
\]
The lower bounds are Jensen's inequality. For the upper bound pass to the self-adjoint matrix with $S,S^*$ off the diagonal, written as $T=\sum x_i L_i$ in standard real Gaussians. Integration by parts in $E(Tr(T^{2r}))$ gives the sum of
$E(Tr(L_i T^j L_i T^{2r-2-j}))$ over $i$ and $0\leq j\leq2r-2$. In an eigenbasis of $T$, the weighted arithmetic-geometric mean bounds each absolute trace by $Tr(L_i^2 |T|^{2r-2})$, by symmetry in the 2 indices. Sum and use H\"older's inequality to get the upper bound with factor $(2r-1)^r$. The case $r=1$ is immediate.

Apply this twice, conditioning first on one Gaussian matrix. Each application stacks the coefficient matrices along rows or along columns, since the 2 traces above are the Schatten powers of these 2 stackings. Write $H=I_M\otimes F$. Our coefficients with Gaussian indices $(i,a),(j,b)$ are
\[
                  d^{-1}e_{ij}\otimes H_{ab}.
\]
Putting both indices on the column side or both on the row side gives the 2 Gram matrices $I_d\otimes D_{FF^*}$ and $I_d\otimes D_{F^*F}$. Putting $(i,a)$ on the row side and $(j,b)$ on the column side gives, up to zero rows and columns, the all-ones $d\times d$ matrix divided by $d$, tensored with $H$. Interchanging the choices gives $d^2$ copies of $H^\Gamma/d$ up to permutations, with the transpose on the input including the copy index. Dividing the 4 ordinary trace moments by $dn$ gives the formula.

Finally replace $B$ in $Z_F$ by $(B+wB')/\sqrt2$ and average with coefficient $w$ over the 4 fourth roots of unity. The result is $Y_F/2$, and each new Gaussian matrix has the law of $B$.
\end{proof}

Here are 2 useful details about the constants. Each individual term in the sum of 4 is at most $E(tr(|Y_F|^p))$, by the 2 applications of Jensen. Also, in the opposite direction we have
\[
                      \|Z_F\|_p\leq 2\|Y_F\|_p .
\]
Indeed subtract an independent copy of $X_F$ and condition on $B$. Before conditioning, rotate the 2 Gaussian matrices to their normalized sum and difference. The difference of the 2 quadratic expressions becomes the sum of 2 bilinear ones, each having the law of $Y_F$.

We can now prove Theorem C from the introduction in a more general form. The 2 alternatives in it serve different purposes. The first includes bounded symbols and the second allows some spectral values to grow.

\begin{thm}\label{master}
Suppose $d\to\infty$ and for every word $F$ and every fixed $p<\infty$ we have $\|D_{FF^*}\|_p=O(1)$. Assume one of the following conditions for all words,
\[
 \begin{array}{|c|c|c|}\hline
 &\|F\|&\|F^\Gamma\|\\ \hline
 (1)&O(1)&o(d)\\ \hline
 (2)&O(\sqrt d)&O(\sqrt d)\\ \hline
 \end{array}
\]
Then the following assertions are equivalent.
\begin{enumerate}
\item For every word of length $p\geq2$ we have
$\kappa_p(Z_{A_1},\ldots,Z_{A_p})=t\,tr(A_1\ldots A_p)+o(1)$.
\item For every word $F$ of length at least $2$ we have $\|\Delta_F\|_2=o(1)$.
\end{enumerate}
For $X$ in place of $Z$ the equivalence holds starting at length one if we also assume $\|D_A\|_p=O(1)$ for each letter and every fixed finite $p$.
\end{thm}

\begin{proof}
We detail the argument for the centered case. Centering in Proposition \ref{wick} deletes exactly the permutations with a fixed point, by inclusion and exclusion. Products of length at least 2 have bounded $D_F$ in every finite norm. In fact for pure words $G,H$ and any $D$ we have
\[
 \|t E_1(G(I\otimes D)H)\|_p
 \leq \|D_{GG^*}\|_p^{1/2}\|D_{H^*H}\|_p^{1/2}\|D\| .
\]
To see this, stack the blocks $G_{ij}$ in a row and the blocks $H_{ji}$ in a column with a factor $\sqrt{M/d}$ on each, and apply H\"older. Also $t\,tr\,|F|^{2r}$ is bounded by the hypotheses applied to words, and
\[
 t d^{2-2r}tr\,|F^\Gamma|^{2r}
 \leq(\|F^\Gamma\|/d)^{2r-2}t\,tr\,|F|^2
\]
is bounded. Thus every $Y_F$ has bounded moments.

Here is why this observation applies term by term. For a prescribed Wick permutation $\sigma$, take independent copies $B_j$ and at position $j$ use $B_j$ on the left and $B_{\sigma(j)}^*$ on the right, with the same deterministic middle matrix as before. Each Gaussian matrix occurs once on each side in the trace, so taking expectation gives just that term. Every nonfixed position has the law of $Y_F$. At a fixed point we can take expectation there first, giving $I_d\otimes D_F$. Hence an insertion of an output matrix of vanishing $2$-norm costs $o(1)$ by H\"older, as long as all other factors have bounded moments. No independence of the resulting factors is needed.

We next deal with a term having no fixed points and no cyclic adjacency $\sigma(j)=j+1$. We allow one extra matrix $I_d\otimes D$ in the trace, with all finite norms bounded. In this case we also allow an adjacency across that one marked gap. Put the gap at the cut between the last and first letters. We claim that the term tends to zero.

First cut $D$ off in singular values at a large constant $L$. Also let $P$ be the projection where the sum of all the $D_{FF^*},D_{F^*F}$ for the current letters is at most $L$, and replace $F$ by $(I\otimes P)F(I\otimes P)$. The resulting error is uniformly small as $L\to\infty$. Indeed this just compresses each $Y_F$ on its output, and $tr(I-P)=O(1/L)$. Apply H\"older to each difference, using the bounded higher moments. Compression does not increase either of the 2 operator norms in the table. The 2 Gram matrices for the compressed letter are bounded by $LI$.

Use $p$ for the current length and $\pi=\gamma\sigma^{-1}$. Since $\sigma$ has no fixed points and $\pi$ has at most one, we have
\[
 \#\sigma\leq p/2,\qquad \#\pi\leq(p+1)/2.
\]
Under (2), Lemma \ref{wire} bounds a term, with the Wick prefactor, by
\[
 O_L\left(d^{\#\pi-p-1} M^{\#\sigma}(d/M)^w d^{(p-2w)/2}\right)
 =O_L(d^{-1/2}).
\]
Here $w$ is the number of local minima on the cycles of $\sigma$, at least $\#\sigma$, and there are as many maxima. The first and last Hilbert-Schmidt norms cost an extra $\sqrt n$ each, canceled by the trace. The marked matrix costs at most $L$.

Under (1) write $e=\#\{j:\sigma(j)>j\}$ and $H$ for the largest partial transpose norm of the current letters. The bound becomes
\[
 O_L\left(M^{\#\sigma-w}d^{\#\pi-1-e}(H/d)^{p-e-w}\right).
\]
Indeed there are $e-w$ ordinary steps and $p-e-w$ transposed steps. Each cycle of $\pi$ has a weak descent, and $\pi(\sigma(j))=\gamma(j)$, so $\#\pi\leq e+1$. In case of equality $p-e-w\geq p-2e\geq1$. This proves the claim on letting $d$ and then $L$ tend to infinity.

Assume now the partial trace test. An adjacency combines the 2 consecutive letters by multiplication. The shared first index is summed out and one cycle of $\pi$ disappears, leaving the normalized term unchanged. A whole cycle on a circular interval, traversed in circular order, can thus be replaced by $D_F$ for the ordered product $F$ of its letters. Replace this by $(t\,tr\,F)I$ at cost $o(1)$ by the independent copies argument. For a single last cycle the trace is exact. Every noncrossing term gives the predicted product. A crossing term, after all such reductions, leaves a term as in the claim with no marked gap, hence tends to zero. This proves the cumulant formula by induction on the length.

For the converse, suppose $q$ is the first length at which the test fails. At length $2q$ we compare with the scalar moment formula. A crossing term still vanishes. We count the length of a cycle by its original letters. To see the point, remove short interval cycles as before. If a cycle of length at least $q$ is removed, there remain at most $q$ letters, still with a crossing. Keep the resulting matrix as a marked gap. Do not merge across this gap. Merge all other adjacencies, evaluating singleton cycles as scalars whenever they appear. Each such cycle contains fewer than $q$ original letters, since at most $q$ remain and a crossing must survive. At the end we have exactly the situation of the claim, with at most one adjacency across the marked gap.

Every noncrossing partition with at least 2 blocks has at least 2 circular interval blocks, as one sees by cutting at a block and looking in its gaps. Thus the only possible discrepancies come from 2 complementary intervals of length $q$. For $w_r$ the circular word of length $q$ beginning at $r$ the difference is
\[
                 \sum_{r=1}^q tr(\Delta_{w_r}\Delta_{w_{r+q}})=o(1).
\]
Here we used the cumulant hypothesis for the whole moment. To separate these terms use the argument of \cite{cat}. Pass to self-adjoint letters, multiply by $Tr(H_{i_1}\ldots H_{i_{2q}})$ for fixed self-adjoint matrices indexed by the letters, and sum over words. Cyclicity makes the $q$ sums identical. We obtain
\[
 q\,(tr\otimes Tr)\left(\sum_{|w|=q}\Delta_w\otimes H_w\right)^2=o(1),
\]
where the trace is applied to the square and $H_w$ is the ordered product. The sum inside is self-adjoint. On the words of length at most $q$ take $H_i$ to prepend the letter $i$, with zero at the last level, plus the adjoint of this operation. From the empty word to $w$ only the $q$ creations contribute. Thus $\|\Delta_w\|_2=o(1)$ separately, a contradiction.

For the uncentered case keep singleton cycles throughout. Their $D_A$ have bounded moments by assumption. In the converse $q=1$ is decided directly by the second moment, and for $q>1$ one removes singletons before combining adjacent letters. This proves the result.
\end{proof}

There is also a concentration estimate. For any fixed word in the centered variables its normalized trace has variance $O(d^{-2})$. The same holds for the uncentered variables under the additional moment hypothesis on $D_A$. Indeed the independent copies proof bounds every trace moment by expanding it into finitely many terms. Differentiate the normalized trace at one occurrence with respect to the conjugate entries of $B$. With $H=I_M\otimes A$, the derivative is
\[
 \frac1{dn} Tr_2\left[W(B\otimes I_n)H\right],
\]
where $W$ is the cyclic product of the other letters and $ Tr_2$ takes the ordinary trace on the last leg. Its squared Hilbert-Schmidt norm is at most $Tr(W X_{AA^*}W^*)/(d^2n)$. The expectation is $O(1/d)$, by the same moment bounds applied also to $AA^*$. The other derivatives follow by adjunction, and Gaussian Poincar\'e supplies a further factor $O(1/d)$. Thus for sequences indexed by $d$ the corresponding moment limits hold almost surely.

Here is one way of recovering the original Bessel constructions, including their higher dimensional versions. Use $n=N^h$ and let $g\in GL_{2h}(\mathbb Z)$ act on pairs modulo $N$. Put $U_g e_z=e_{gz}$. We can also multiply each image by a phase, giving a monomial unitary $V$.

\begin{cor}\label{old}
Suppose $N,d\to\infty$ and $t\to t_0\in(0,\infty)$. Assume that whenever $g^j\ne I$, the map $g^j-I$ is injective on the first coordinate subspace over $\mathbb Q$. If $g$ has finite order $s$ require $V^s=I$. Then $X_V$ tends in $*$-moments to $\pi_{t_0}^s$, with $s=\infty$ allowed, provided either
\begin{enumerate}
\item $n=o(d)$, or
\item no power of $g$ exchanges the $2$ coordinate subspaces.
\end{enumerate}
Here $\pi_{t_0}^s$ denotes the free Bessel law of rate $t_0$ and order $s$.
\end{cor}

\begin{proof}
For each nonidentity power $g^j$, prescribing the 2 output-leg indices in the partial trace prescribes $(g^j-I)(x,0)$ modulo $N$, if there is any solution. There are $O_j(1)$ choices for $x$, by an invertible rational minor and its adjugate. Thus every entry of $E_1(V^j)$ is $O_j(1/n)$ and the normalized Hilbert-Schmidt norm tends to zero. Also $\|(V^j)^\Gamma\|\leq n$. If the diagonal blocks of $g^j$ have ranks $r_1,r_2$, the row and column counts after partial transpose are at most $O_j(N^{h-r_i})$ by the same minor argument. Thus the bound improves to $O_j(nN^{-(r_1+r_2)/2})$. In either case all fixed powers have partial transpose norm $o(d)$, since $n=O(d)$. Apply Theorem \ref{master} to $V,V^*$, noting that $E_1$ is contractive. The resulting cumulant is $t_0$ when the exponent sum vanishes modulo $s$, and zero otherwise, with exact equality to zero of the exponent sum required for infinite order.
\end{proof}

This proves in particular the iterated limit of \cite{bessel} by the same calculation, taking $d$ first and then $N$. It explains why one can put the cat in the second case. Its diagonal entries in every power are positive and its nonzero powers have no eigenvalue $1$. For the flip the second condition fails, and at one column the meanders of \cite{cat} appear instead.

The same test also connects the 2 scales of \cite{cat} for \emph{all} moduli. For the cat at finite positive rate, the preceding calculation applies to Laurent polynomials. To extend to fixed bounded Riemann integrable functions, approximate them by uniformly bounded Fej\'er means. The spectral measures tend to Haar measure by the calculation for powers. Thus normalized Schatten errors of the symbols tend to the circle $L^p$ errors for each fixed approximation. These errors pass to the variables, since
\[
       \|X_F\|_p\leq t^{1/p}\left(E(\|B\|^{2p})\right)^{1/p}\|F\|_p
\]
for the rectangular realization of Section 2. At bounded rate the Gaussian factor is bounded. Indeed taking $1/4$-nets of the 2 unit spheres of sizes at most $9^{2d},9^{2Mn}$ bounds the norm by twice the maximum of the scalar entries on the nets. Their tails are $e^{-d x^2}$, so integration of the union bound gives the assertion.

We will use the same estimate for a single Wick term at bounded rate. In the independent copies calculation above a letter $F$ has $B_j$ on the left and $B_{\sigma(j)}^*$ on the right. Cauchy-Schwarz for their operator norms gives the same bound, even for a fixed point. Thus by H\"older the absolute value of a term of length $p$ is bounded by $C_p$ times the product of the normalized Schatten $p$-norms of its letters, as in \cite{cat}.

At high rate take instead $F=f(U_C)/\sqrt t$ with $f$ of bounded variation. Products of length 2 meet the partial trace test by the same approximation before scaling. Longer products have vanishing scaled norm. The estimate $\|f(U_C)^\Gamma\|\leq C_f\sqrt n$ from \cite{cat}, valid for every modulus by the Fibonacci divisor calculation, applies also to products of the unscaled functions. Thus Theorem \ref{master} gives the free Gaussian limit for the matrix-centered variables, with covariance $\int fg$. We will go beyond these 2 limits by letting the functions themselves vary.

For comparison, semicircular limits also arise from partial transposes of Wishart matrices. See Aubrun \cite{Au}, Fukuda and \'Sniady \cite{FS}, and Mingo and Popa \cite{MP}. Here we will obtain the Gaussian and Poisson limits on a single column.

\section{A transposition and its weights}

We now want to mix the entries of each block. Let $n$ be an odd prime, index the basis by $\mathbb F_n$, and write $w=e^{2\pi i/n}$. Our permutation and its powers are
\[
 U(e_i\otimes e_j)=e_{2i-j}\otimes e_i,\qquad
 U^k:(i,j)\to(i+k(i-j),j+k(i-j)).
\]
In particular $U^n=I$. It is a linear transposition in the terminology of \cite{bessel,cat}. It fixes the diagonal and runs once around each of the $n-1$ remaining diagonals.

To translate this into a formula on the Wishart blocks, write $A=\sum_k c_k U^k$. For $k\ne0$, prescribing the 2 first-leg indices $i,j$ determines both remaining indices. Thus
\[
 \varphi_A(e_{ij})=c_0\delta_{ij}I+
   \sum_{k\ne0}c_k e_{i-(i-j)/k,\,j-(i-j)/k}.
\]
All divisions in the indices are in the prime field. In particular $U$ gives $e_{ij}\to e_{j,2j-i}$. At $n=5$, for instance, the 4 nonzero powers send $e_{10}$ to $e_{04},e_{32},e_{43},e_{21}$ respectively. These maps retain the off-diagonal entries.

\begin{lem}\label{prime}
For $A=f(U)$ we have
\[
 (tr\otimes id)A=(tr\,A)I,\qquad
 tr\,A=\frac1n f(1)+\left(1-\frac1n\right)\frac1n\sum_{j=0}^{n-1}f(w^j).
\]
Moreover, if $A$ is Hermitian, then
\[
 \|A^\Gamma\|\leq
 \sqrt{3n-2}\left(\frac1n\sum_{j=0}^{n-1}|f(w^j)|^2\right)^{1/2}
\]
with $\Gamma$ as in Lemma \ref{wire}.
\end{lem}

\begin{proof}
For $k\ne0$ the displayed block formula gives $(Tr\otimes id)U^k=I$. The multiplicities of the roots of unity follow from the orbits. For the last estimate, in the matrix of $U^k$ the output coordinates are $(1+k)i-kj$ and $ki+(1-k)j$. Transposing one leg amounts to solving for one input and one output. Each row and column of the resulting matrix has a single $1$ when $k\ne\pm1$. In the exceptional cases one count is at most $n$ and the other at most $1$. Thus its norm is at most $\sqrt n$ in these 2 cases, by the row and column sum bound. Now use Cauchy-Schwarz in $\sum_k c_k(U^k)^\Gamma$ and Parseval's identity.
\end{proof}

For what follows the distinction between the 2 exceptional powers and the others is important. Taking the triangle inequality with a cost $\sqrt n$ for every power would lose a factor of order $\sqrt n$. The preceding estimate instead controls the partial transpose by a second moment, even if a small number of weights are large.

The partial traces are exactly scalar, so we can estimate the error even for several laws on the same Gaussian column. In $O_p$ the constant may depend on the degree $p$ and the moment bounds.

\begin{thm}\label{grid}
Suppose $d\to\infty$, $n$ runs through odd primes, $M\geq1$ and $t=Mn/d$. Let $A_j=f_j(U)$ be a fixed finite family of Hermitian matrices, with
\[
 |t\,tr\,A_j|=O(1),\qquad t\,tr\,A_j^{2l}=O_l(1)\quad(l\geq1).
\]
For every fixed word, with repetitions allowed, we have
\[
 \kappa_p(X_{A_1},\ldots,X_{A_p})=t\,tr(A_1\ldots A_p)+O_p(1/d).
\]
For a single matrix the variance of $tr\,X_A^p$ is $O_p(d^{-2})$.
\end{thm}

\begin{proof}
Products $F$ of a bounded number of letters satisfy the same hypotheses. Indeed they are Hermitian since the letters commute, and H\"older's inequality for the trace $t\,tr$ bounds every product of length at least $2$ using its corresponding absolute moments. For odd orders $j\geq3$ use $|x|^j\leq |x|^{j-1}+|x|^{j+1}$. In particular
\[
 \|F\|_{HS}^2=O(nd/M),\qquad
 \|(Tr\otimes id)F^2\|=O(d/M),\qquad
 \|F^\Gamma\|+\|F\|=O(\sqrt{d/M}).
\]
For the last 2 norms use Lemma \ref{prime} and the fact that every root has multiplicity at least $n-1$.

Consider a term of Proposition \ref{wick}. Perform the following 2 reductions as long as possible.
\begin{enumerate}
\item If $\sigma(j)=j$, sum out the first index at $j$. By flatness of the partial trace this removes the letter $F$ there and multiplies the normalized term by $t\,tr\,F$.
\item If $\sigma(j)=j+1$ cyclically, the adjacent matrices have both connecting indices in common. Multiply them, removing the second position. The number of cycles of $\pi$ decreases by one and the normalized term is unchanged.
\end{enumerate}
The last single position is evaluated by the first rule. Both reductions preserve $p+1-\#\sigma-\#\pi$. Every noncrossing term reduces to a scalar by removing interval blocks from inside out, giving exactly the product of $t\,tr(\prod_{j\in B}A_j)$ over its blocks $B$.

A crossing term leaves a nonempty word. Use $p,\sigma,\pi$ now for what remains. Neither permutation has a fixed point. Lemma \ref{wire} bounds the contraction by
\[
 C_p\,n^{-1}(nd/M)(d/M)^{(p-2)/2}=C_p(d/M)^{p/2}.
\]
Including the dimensional factors we get at most
\[
 C_p\,d^{\#\pi-1-p/2} M^{\#\sigma-p/2}\leq C_p/d.
\]
There are only finitely many terms at a given degree. This proves the claimed formula for moments, and induction in the moment-cumulant relation gives the assertion for cumulants.

The variance estimate is the one following Theorem \ref{master}. Indeed the partial traces are exactly scalar and the displayed bounds verify its hypotheses.
\end{proof}

The program \texttt{shear.py} checks the noncrossing formula and bounds on crossing terms in small prime fields. When the sequence is indexed by $d$, the normalized traces converge almost surely to their limiting moments whenever the latter exist. This follows by Chebyshev's inequality and summability. The absence of a rate restriction is important here. Our symbols can concentrate on a shrinking part of the spectrum of $U$.

\subsection*{Choosing the jumps}

Let $\rho$ be a probability measure supported on a bounded interval. Suppose we want the limiting cumulants to be
\[
 \kappa_1=u,\qquad \kappa_{j+2}=v\int y^j\,d\rho(y)\quad(j\geq0),
\]
with $v>0$. If we tried to put jumps of size $y$ at intensity $v\,d\rho(y)/y^2$, we could run into trouble at $0$. There is a way of doing the construction without dividing by $y$.

\begin{lem}\label{roots}
Given $y$ of law $\rho$, let $J$ take the $2$ roots $x_-<0<x_+$ of
\[
 x^2-yx-v/t=0
\]
with conditional probabilities $x_+/(x_+-x_-)$ and $-x_-/(x_+-x_-)$ respectively. Then $E(J)=0$, $tE(J^2)=v$ and
\[
 tE(J^{j+2})=v\int p_j(y)\,d\rho(y),\qquad
 p_0=1,\quad p_1=y,\quad p_{j+2}=yp_{j+1}+(v/t)p_j .
\]
In particular $p_j(y)\to y^j$ uniformly on bounded intervals as $t\to\infty$.
\end{lem}

\begin{proof}
The choice of probabilities gives conditional mean zero. Multiplying the quadratic equation by successive powers of $J$ and taking conditional expectations gives the result.
\end{proof}

The auxiliary variable $J$ is only a way of specifying deterministic weights. In particular no random choices of jumps are made in the matrix model.

\begin{prop}\label{weights}
Take $n$ prime, $d\to\infty$, $M=o(d)$ and $t=Mn/d\to\infty$. The cumulants above are realized by $X_A$ with $A=f(U)$, with $E(X_A)=uI$ exactly. We can take
\[
 \|A\|=O(1),\qquad \|A^\Gamma\|=O(\sqrt{d/M}),\qquad
 v(X_A)\longrightarrow v .
\]
This holds uniformly when $|u|,v$ and the supports of $\rho$ are uniformly bounded, including $v=0$.
\end{prop}

\begin{proof}
For $v>0$ take the increasing quantile $Q$ of $J$ in Lemma \ref{roots}. Set
\[
 f_0(1)=0,\qquad
 f_0(w^j)=Q\left(\frac{j-1/2}{n-1}\right),\quad 1\leq j\leq n-1.
\]
A midpoint sum for a function of bounded variation has error at most its total variation divided by the number of intervals. Apply this to $Q^k$, whose variation is uniformly bounded for each $k$ since $Q$ is bounded and monotone. By Lemma \ref{prime}, the normalized trace weights of the $n-1$ selected points sum to $(1-1/n)^2$. Hence
\[
 t\,tr\,f_0(U)^k=tE(J^k)+O_k(t/n)=tE(J^k)+O_k(M/d).
\]
Put $f=f_0+u/t-tr\,f_0(U)$. The added constant is $O(1/t)$ and the first cumulant is now exactly $u$. In every power $k\geq2$ the binomial expansion shows that the correction in $t\,tr\,f(U)^k$ is $O_k(1/t)$, using the boundedness of the signed first moment multiplied by $t$. Apply Theorem \ref{grid}. For $v=0$ simply take $f=u/t$. The 2 norm bounds follow from the roots and Lemma \ref{prime}.
\end{proof}

One should keep the variation of $Q^k$ in mind in a numerical test. Large jumps can occupy only a few points of the grid. For example, for $\nu_{2,1}$ at $n=211$, $d=8$ and $M=1$, the moment computed from the discretized cumulants is about $3.99$ in degree $4$, close to the simulated value $4.01$. The limiting moment is $7$. The simulation in \texttt{montecarlo.py} uses 2 samples at this size. Here the slow step is the discretization of the jumps.

For the semicircle one takes $\rho=\delta_0$, $u=0$, $v=1$. The 2 roots are $\pm1/\sqrt t$. For a centered Marchenko-Pastur law the measure $\rho$ is again a point mass, now away from zero. For the remaining freely infinitely divisible Meixner laws we need the full semicircle for $\rho$. A single prescription thus treats both the Gaussian part and the jumps.

There is a reason for letting the rate grow here, even when a target law has a finite rate model of another kind.

\begin{prop}
No sequence in Theorem \ref{grid} with bounded rate can converge to a centered free Meixner law of variance one.
\end{prop}

\begin{proof}
Suppose it did. Let $\tau_d$ be the eigenvalue distribution of $A$ multiplied by $t$. Its mass and its even moments are bounded. Hence along a subsequence it converges weakly and in moments to a finite positive measure $\tau$, by tightness and the higher moment bounds. We would have
\[
 \int x\,d\tau(x)=0,\qquad \int x^{j+2}\,d\tau(x)=\kappa_{j+2}(\nu_{ab}).
\]
Thus $x^2d\tau$ would be a probability measure of mean $a$ and variance $b$. This forces $b\geq0$. By Section 1 and compact moment determinacy we then have $x^2d\tau=SC(a,b)$. If zero lies in the support of this semicircle, division by $x^2$ is impossible for a finite measure, even at an endpoint, and an atom at zero is impossible as well. Otherwise all the nonzero mass of $\tau$ is on one side of zero, contradicting its first moment.
\end{proof}

\section{The models and their variance}

We explain first how to use several choices of weights on one Gaussian sample. This matters when the probabilities of the coin are irrational. Take a prime $N$, put $n=lN$, and use the first $N$ coordinates of each input block. For $1\leq j\leq l$ choose a map $\psi_j:M_N\to M_N$ with Choi matrix $A_j$. Writing $C_{11}$ for the first $N\times N$ corner of a block $C$, set
\[
 \varphi(C)=diag\big(\psi_1(C_{11}),\ldots,\psi_l(C_{11})\big).
\]
After reordering coordinates $X$ is a direct sum of the $l$ modified Wishart matrices with block size $N$. They use exactly the same Gaussian entries. Thus the normalized trace gives the ordinary average of their spectral measures, with no independence assumption.

For clarity the rate inside each summand is $t_*=MN/d$, whereas the full rate is $lt_*$. The full Choi matrix, on grouping by output sectors, is a direct sum of the $A_j$ extended by zero on the unused input coordinates. The same holds for the partial transposes. The matrices $D,K$ are direct sums of their counterparts computed at rate $t_*$, since the partial trace on the input side contributes a factor $1/l$.

We can now prove Theorem A from the introduction.

\begin{thm}\label{full}
For each $a\in\mathbb R$, $b\geq-1$, the centered free Meixner law $\nu_{ab}$ of variance $1$ is a full trace limit of linear block modifications of rank one complex Wishart matrices. The matrix expectation can be zero exactly for $b\geq0$. The necessity holds for arbitrary $M,n$ as $d\to\infty$.
\end{thm}

\begin{proof}
If $E(X)=0$, convergence of the second moment gives $v(X)\to1$. The unconditional degree 2 bound of Section 3 gives $1\leq 1+b$.

Conversely, take $M=1$ and choose primes $N$ with $N/d\to\infty$. For $b\geq0$ use just one output sector and Proposition \ref{weights} with
\[
 u=0,\qquad v=1,\qquad \rho=SC(a,b).
\]
The mean matrix is zero at each size and the other cumulants converge to those of $\nu_{ab}$ by Section 1.

For $-1\leq b<0$ put $r=1+b$. Use the 2 labels $u$ of Section 1 in proportions converging to their probabilities. On a sector with label $u$ use
\[
 v=r,\qquad \rho=\delta_{a-u}.
\]
The centered free cumulants in degrees $k\geq2$ are then asymptotically $r(a-u)^{k-2}$. These give exactly the 2 shifted Poisson laws of Section 1, including the point masses when $r=0$. The ordinary average has the required limit. With equal probabilities 2 sectors suffice.
\end{proof}

The argument has a particularly simple form for the arcsine. At variance one take $u=\pm 1/\sqrt2$, $v=1/2$. The jumps before discretization are just 2 numbers on each side, solving $x^2+ux-1/(2t_*)=0$. The same shear thus suffices on both blocks.

We can now prove the variance assertion of Theorem B from the introduction.

\begin{thm}
Let $X$ tend to $\nu_{ab}$ in expected normalized trace moments. For $M\to\infty$ the exact interval of possible limits of $v(X)$ is
\[
 [0,\min(1,1+b)] .
\]
This is also the exact interval for $M=1$ under the bounds $\|K\|=O(1)$ and $\|A\|\|A^\Gamma\|=o(d)$. In both cases the upper endpoint bounds the limsup.
\end{thm}

\begin{proof}
The upper bounds are those of Section 3. For the converse fix a point $v$ of this interval and put $r=1+b$. Take either $M=1$ or $M=\lfloor\sqrt d\rfloor$, and let $N$ be any prime larger than $d^2$. Take $l\to\infty$ and labels $u_j$ from the midpoint quantiles of $L(0,1-v;a,r-v)$. Use Proposition \ref{weights} with mean $u_j$, variance parameter $v$ and $\rho_j=SC(a-u_j,r-v)$. All parameters and supports stay bounded. Thus each moment tends uniformly to the corresponding moment of $L(u_j,v;a,r)$, a polynomial in $u_j$. Averaging gives $\nu_{ab}$ by Proposition \ref{mix}.

On each sector $K$ is scalar with value $v+o(1)$ uniformly, so $v(X)\to v$. The norm bounds follow from the direct sum description and $\|A_j\|\|A_j^\Gamma\|=O(\sqrt{d/M})$. In either construction the variance of a normalized trace moment is $O_p(d^{-2})$ by Cauchy-Schwarz for the average, using the uniform estimate in Theorem \ref{grid}.
\end{proof}

At $v=0$ the means carry the entire law. At the opposite endpoint, for $b\geq0$, we can go further and use just the entry permutations of Section 5.

\begin{cor}
A centered law $\nu_{ab}$ can be obtained by linear combinations of entry permutations fixing every diagonal entry if and only if $b\geq0$. One column suffices, and all diagonal entries of every output block can then be made identically zero.
\end{cor}

\begin{proof}
Such a combination takes the identity to a scalar matrix. Thus its matrix expectation is scalar, which forces $b\geq0$ by Section 3. Conversely take the weights in Section 5 with $u=0$ and subtract their average on the $n-1$ nontrivial roots only, leaving $f(1)=0$. This correction is $O(1/n)$ by the quantile estimate. The trace of $A$ and the constant Fourier coefficient of $f$ both vanish. In the block formula of Section 5 this leaves only the permutations with $k\ne0$. Indeed each preserves $i-j$ and translates by a constant on each diagonal. Their coefficients sum to $f(1)=0$, giving the last assertion.
\end{proof}

We can also use only the diagonal entries of the input blocks. Put $n$ midpoint quantiles as in Section 5 on the diagonal of $C$, adjusting their average to $u/t$. For $A=C\otimes I_n$ the Wick formula becomes
\[
 E(tr(X_A^p))=\sum_{\sigma\in S_p}
 d^{\#\pi+\#\sigma-p-1}\prod_{B\in\sigma}t\,tr(C^{\#B}).
\]
Crossing terms are $O_p(d^{-2})$, giving the same limiting cumulants. Together with the same direct sums this proves existence without any primality requirement. For $b\geq0$ the 2 constructions use complementary sets of entries.

\subsection*{The coin for an arbitrary law}

There is a reason for the number $1+b$ in the variance interval. We explain it first without any Meixner assumption. Let $\mu$ be a compactly supported law of mean zero and variance $1$. Denote by $\sigma$ the law obtained by deleting the first row and column of its Jacobi matrix, at the new first vector. Then
\[
 F_\mu(z)=\frac1{G_\mu(z)}=z-G_\sigma(z).
\]
In particular $\sigma$ is a probability law. How much variance can we put in the random part if we insist on keeping this same Jacobi tail in every output block?

The free divisibility indicator $\phi$ of Belinschi and Nica \cite{BN} has a useful description due to Arizmendi and Hasebe \cite{AH}. Recall that the Boolean power $\mu^{\uplus v}$ is defined by
\[
             F_{\mu^{\uplus v}}(z)=(1-v)z+vF_\mu(z)=z-vG_\sigma(z).
\]
Thus taking this power changes just the first squared weight from $1$ to $v$. The power is freely infinitely divisible exactly for $0\leq v\leq\phi(\mu)$. The finite endpoint is included by continuity. We now allow the first diagonal entry to vary as well. This gives us a family of laws indexed by the value $u$ of that entry.

\begin{thm}\label{indicator}
Let $\mu,\sigma$ be as above and $0<v\leq1$. For each real $u$ let $\lambda_u$ have reciprocal Cauchy transform
\[
                  F_{\lambda_u}(z)=z-u-vG_\sigma(z).
\]
The following conditions are equivalent.
\begin{enumerate}
\item We have $v\leq\phi(\mu)$.
\item We have $\sigma=\rho\boxplus SC(0,v)$ for some compactly supported probability law $\rho$.
\item The laws $\lambda_u$ are freely infinitely divisible and have an ordinary probability mixture equal to $\mu$.
\end{enumerate}
In this case the mixing law of $u$ is unique and has reciprocal Cauchy transform $z-(1-v)G_\rho(z)$. The mixture is realized by a single Wishart column with limiting random variance $v$.
\end{thm}

\begin{proof}
All the laws $\lambda_u$ exist by the Jacobi matrix construction. They have mean $u$ and variance $v$. Put $w=F_{\lambda_0}(z)=z-vG_\sigma(z)$. Since $\lambda_0=\mu^{\uplus v}$, condition (1) means that its free cumulants from the second onwards are the moments of $v\rho$ for a probability measure $\rho$. This measure is compactly supported by the exponential bound on the cumulants. Equivalently, by inversion at infinity,
\[
      z=w+R_{\lambda_0}(1/w)=w+vG_\rho(w),
      \qquad G_\sigma(z)=G_\rho(w).
\]
Inverting the 2 Cauchy transforms in the last equation gives $G_\sigma^{-1}(y)=G_\rho^{-1}(y)+vy$ near zero. This is precisely addition of a semicircle of variance $v$, and the computation is reversible. This proves the equivalence of (1) and (2).

Now $F_{\lambda_u}=w-u$, so its inverse near infinity gives
\[
 R_{\lambda_u}(1/y)=u+vG_\rho(y+u),\qquad
 \kappa_{j+2}(\lambda_u)=v\int (x-u)^j\,d\rho(x).
\]
Thus every conditional law is freely infinitely divisible. For $D$ with reciprocal Cauchy transform $z-(1-v)G_\rho(z)$ we have
\[
      \int G_{\lambda_u}(z)\,dD(u)=G_D(w)
      =\frac1{w-(1-v)G_\rho(w)}=G_\mu(z).
\]
Here $D$ exists by adjoining a first row and column to the Jacobi matrix of $\rho$, with $D=\delta_0$ when $v=1$. The identity determines $G_D$ on an open set and hence determines $D$. Conversely (3) implies (1) by taking $u=0$.

Finally use midpoint quantiles of $D$ as the labels in the direct sum at the start of this section. On the block labeled $u$ use Proposition \ref{weights} with the law of $x-u$ for $x$ of law $\rho$. The supports stay in a common compact interval. The moment errors tend to zero uniformly and the limiting moments on each block are polynomials in $u$. This proves convergence of their averages and gives the asserted variance, with the same norm bounds as before.
\end{proof}

For $\nu_{ab}$ we have $\sigma=SC(a,1+b)$. The largest semicircle we can take out of it has variance $1+b$, so the available interval, including the trivial choice $v=0$, is exactly the one in Proposition \ref{mix}. In fact $\phi(\nu_{ab})=1+b$ by \cite{AH}. At the upper endpoint for $-1<b<0$, the measure $\rho$ is just $\delta_a$, and the mixing law has $2$ points. This explains the ordinary coin.

For other laws the common tail is a real restriction. Take the equal mixture of the semicircles of variance $1/10$ with means $\pm3/\sqrt{10}$. It has mean zero and variance $1$. The $2$ intervals are disjoint, and $G_\mu$ has a simple zero at the origin. Thus $G_\sigma=z-1/G_\mu$ has a pole there. No semicircular summand of positive variance is possible for $\sigma$, since $G_\sigma(z)=G_\rho(z-vG_\sigma(z))$ would give $|Im\, G_\sigma(z)|\leq1/\sqrt v$ in the upper half-plane. Yet the original mixture gives random variance $1/10$ at once by using $2$ blocks with different tails.

\subsection*{What happens at fixed block size}

At fixed block size $n$ and fixed Hermitian $A$, can a nonscalar mean give us more Meixner laws? A determinant will give an obstruction involving all the branches of the Cauchy transform.

Write $E_1=tr\otimes id$, and let $G$ denote the matrix Cauchy transform of the fixed block limit, obtained by keeping the last $M_n$ factor when taking expectations. Thus $G(z)=I/z+D/z^2+\ldots$ and the ordinary Cauchy transform is $tr\,G(z)$. We will use the equation
\[
 G^{-1}=zI-tE_1\left[A\left(I-(I\otimes G)A\right)^{-1}\right].
\]
Indeed, in the noncrossing moment formula, consider the block containing the first position. For a block of size $k$, the $k-1$ gaps give the insertions $I\otimes G$ between successive copies of $A$, and the part after the block gives a final $G$ on the right. Thus
\[
 zG=I+t\sum_{k\geq1} E_1\left[A\left((I\otimes G)A\right)^{k-1}\right]G.
\]
Summing the series gives the equation above, in the fixed block framework of \cite{anv,cat}.

\begin{lem}
Suppose $z=z(w)$ is rational, $z=1/w+O(1)$ at zero, and $g(w)=tr\,G(z(w))$ is rational too. Then the rational function $z(w)g'(w)$ has at most simple poles in the finite plane and tends to zero at infinity.
\end{lem}

\begin{proof}
Put $Q=I-(I\otimes G)A$, with $G$ evaluated at $z(w)$. Multiply the equation for $G^{-1}$ by $G'$ and take normalized traces. Since $Q'=-(I\otimes G')A$, the determinant differentiation rule gives
\[
 z g'=\frac{1}{n}\frac{(\det G)'}{\det G}
      -\frac{t}{n^2}\frac{(\det Q)'}{\det Q}.
\]
The only difficulty is that the 2 determinants need not be rational. We explain why algebraic functions suffice here.

First, the entries of $H=G/w$ are algebraic over $\mathbb C(w)$. Indeed, they solve the rational system
\[
 H^{-1}-wzI+wt E_1\left[A\left(I-w(I\otimes H)A\right)^{-1}\right]=0.
\]
At $w=0$, $H=I$, its derivative in $H$ is minus the identity. Thus the Jacobian is invertible over the field generated by the entries of $H$ over $\mathbb C(w)$.

If some entries were transcendental, choose a maximal algebraically independent list among them. Differentiate in its first member, keeping $w$ and the others fixed. This extends to algebraic elements by $\partial u=-(\partial p)(u)/p'(u)$ for a minimal polynomial $p$, where $\partial p$ differentiates coefficients. This rule respects the defining relation and $p'(u)\ne0$ in characteristic zero. The system now gives $\partial H=0$ by invertibility, whereas one entry is $1$.

Finally average over all embeddings of this finite extension over $\mathbb C(w)$ into an algebraic closure. They commute with differentiation in $w$ by the same minimal polynomial argument. The left hand side stays unchanged. Each logarithmic derivative on the right becomes that of the field norm of its determinant, divided by the extension degree. Both norms are nonzero rational functions. Their logarithmic derivatives are sums of terms $k/(w-u)$, as required.
\end{proof}

We can now settle the fixed block question.

\begin{thm}
Let $n$ and $A=A^*$ be fixed and let $d\to\infty$ with $Mn/d\to t\in(0,\infty)$. If the limit of $X_A$ is the translate by $s$ of $\nu_{ab}$, with $b\geq-1$, then
\[
                       b=0,\qquad a\ne0,\qquad s=1/a.
\]
Conversely each of these laws occurs for a suitable rate, already with $n=1$.
\end{thm}

\begin{proof}
Use the Cauchy transform $w$ of the tail of the Jacobi fraction as parameter. The tail has constant diagonal $s+a$ and squared off-diagonal entries $1+b$. Hence
\[
 z=s+a+\frac1w+(1+b)w,\qquad
 g(w)=\frac{1}{z-s-w}=\frac{w}{1+aw+bw^2}.
\]
This includes $b=-1$, when the tail is a point mass. Every root $u$ of the denominator is a pole of $g$, and $z(u)=s+u$. Since $g'$ has at least a double pole there, the lemma forces $s+u=0$. Thus 2 distinct roots are impossible. At a double root we have $bu^2=1$, so $z'(u)=1+b-1/u^2=1$. The simple zero of $z$ cannot cancel enough of the triple pole of $g'$.

This leaves $b=0$. If $a=0$, then $g(w)=w$ and $zg'=s+1/w+w$ fails the test at infinity. Otherwise $u=-1/a$ gives $s=1/a$. In this case eliminating $w$ gives
\[
                 z=\frac1g+\frac{1/a}{1-ag}.
\]
This is the law of $a$ times a free Poisson variable of rate $1/a^2$. Take $n=1$, $A=a$ and $M/d\to1/a^2$ to obtain it.
\end{proof}

\section{The cat on finite lattices}

There is a second way to put the jumps on a circle. For the arithmetic of the discrete cat see Dyson and Falk \cite{dyson} and Gaspari \cite{gaspari}. Return to Arnold's cat map from \cite{cat}, and take the block size $n$ to be a prime, $n\geq7$. We work over the field $\mathbb F_n$. For a matrix $g$ acting on pairs of indices, write $U_g$ for the corresponding permutation matrix on $\mathbb C^n\otimes\mathbb C^n$. Put
\[
 C=\begin{pmatrix}2&1\\1&1\end{pmatrix},
 \qquad T=\{g\in SL_2(\mathbb F_n):gC=Cg\}.
\]
We can take the powers of $C$, as in \cite{cat}, or use all the elements of $T$. The difference between the 2 choices is the number of places available for the jumps.

\begin{prop}\label{cattorus}
The group $T$ is cyclic, of order $n-1$ if $5$ is a square modulo $n$, and $n+1$ otherwise. Let $g$ be any element of $T$ of order $q$, and put $U=U_g$. For $A=f(U)$ we have
\[
 t\,tr\,A^k=\frac{t}{n^2}f(1)^k+
 \left(1-\frac1{n^2}\right)\frac tq
 \sum_{j=0}^{q-1}f(e^{2\pi i j/q})^k
\]
for every $k\geq1$.
\end{prop}

\begin{proof}
Set $J=2C-3I$. We have $J^2=5I$, and solving the commutation equation gives
\[
 T=\{\alpha I+\beta J:\alpha^2-5\beta^2=1\}
 =\left\{\begin{pmatrix}u&v\\v&w\end{pmatrix}:u-w=v,\ uw-v^2=1\right\}.
\]
When $r^2=5$ in $\mathbb F_n$, the 2 coordinates $\alpha+\beta r,\alpha-\beta r$ are inverse to each other. The first gives an isomorphism with $\mathbb F_n^\times$. Otherwise adjoin a root $r$ to get the field with $n^2$ elements. Here $r^n=-r$ since the Frobenius map exchanges the 2 roots. Thus $\alpha+\beta r$ identifies $T$ with the solutions of $x^{n+1}=1$ in the multiplicative group of this field.

Recall that a finite subgroup of the multiplicative group of a field is cyclic. Indeed, if $m$ is the least common multiple of the orders, for each prime power exactly dividing $m$ we can take an element of this order by raising a suitable element to a power. Their product has order $m$, and there are at most $m$ roots of $x^m=1$. In particular the group of order $n^2-1$ has precisely $n+1$ solutions of $x^{n+1}=1$.

In both descriptions the eigenvalues of an element of $T$ are $x,x^{-1}$, with $x=1$ only for the identity. Thus each nonzero pair has an orbit of length $q$ under $g$. Each orbit gives one copy of every $q$th root of unity, and the origin gives one more copy of $1$.
\end{proof}

For the cat itself $q$ tends to infinity along the primes. Indeed for any fixed $j\geq1$ the integral matrix $C^j-I$ is nonzero and vanishes modulo only finitely many primes. But when $t=Mn/d$ grows too, the quantity to watch is $t/q$. A single place on the circle already has this much weight, up to the factor $1-1/n^2$. Taking a generator of $T$ makes $t/q$ asymptotic to $M/d$.

We now examine the price of this change of permutation. Write $E_1=tr\otimes id$. The partial traces of the powers need no longer be scalar. We will use the following estimates, with $\|\cdot\|$ the operator norm and $\|\cdot\|_2$ the normalized Hilbert-Schmidt norm.

\begin{lem}\label{catpure}
Let $g\in T$, $U=U_g$, and $F=f(U)$. If $t\,tr\,|F|^2=O(1)$, then
\[
 \|F^\Gamma\|+\|F\|=O(\sqrt{d/M}),\qquad
 t\|E_1(F)-(tr\,F)I\|=O(\sqrt{M/d}).
\]
If $t\,tr\,|F|=O(1)$, then we have
\[
 t\|E_1(F)-(tr\,F)I\|=O(1),\qquad
 t\|E_1(F)-(tr\,F)I\|_2=O(1/\sqrt n)
\]
for any number of columns.
\end{lem}

\begin{proof}
Write $F=\sum_{j=0}^{q-1}c_jU^j$. By the orbit formula and finite Fourier inversion,
\[
 \sum_j|c_j|^2\leq\frac{tr\,|F|^2}{1-1/n^2},
 \qquad \max_j|c_j|\leq\frac{tr\,|F|}{1-1/n^2}.
\]
Write $g^j$ with entries $u,v,w$ as in Proposition \ref{cattorus}. In $(U^j)^\Gamma$ the row and column counts are at most one each if $uw\ne0$, by solving for the 2 indices in turn. If $u$ or $w$ vanishes then $v^2=-1$ and the other diagonal entry is nonzero. There are at most 4 such matrices, with one count at most $n$ and the other at most one. Hence
\[
 \|F^\Gamma\|\leq\sqrt{q+4n}\left(\sum_j|c_j|^2\right)^{1/2}
\]
by Cauchy-Schwarz, with $\sqrt q$ sufficient for $\|F\|$.

For $j\ne0$ modulo $q$, the entry $(z,y)$ of $R_j=nE_1(U^j)$ counts the solutions $x$ of
\[
 (1-u)x=vy,\qquad z=vx+wy.
\]
If $u\ne1$, the solution is unique on the line $z=(1-w)y/(u-1)$ and absent elsewhere. If $u=1$, then $g^j=C^{-1}$ and the line is $y=0$. Thus $R_j$ is a permutation matrix except at $C,C^{-1}$, where its norm is $\sqrt n$. The term $j=0$ is scalar, so
\[
 \begin{split}
 \|E_1(F)-(tr\,F)I\|
 &\leq \frac2n\sum_{j\ne0}|c_j|\|R_j\|\\
 &\leq\frac2n\min\left\{\sqrt{q+2n}\left(\sum_j|c_j|^2\right)^{1/2},
           (q+2\sqrt n)\max_j|c_j|\right\}.
 \end{split}
\]
This gives both operator norm estimates since $q\leq n+1$.

Finally all the lines just obtained are distinct. Indeed for a finite slope $h$ write $u=1+s$, $w=1-hs$ and $v=(1+h)s$. Then $s\ne0$ and $s(1+3h+h^2)=1-h$, determining $s$ uniquely. As 2 lines meet only at the origin, we obtain
\[
 \left\|\sum_{j\ne0}c_jR_j\right\|_2^2
 =\frac{n-1}{n}\sum_{j\ne0}|c_j|^2+
 \frac1n\left|\sum_{j\ne0}c_j\right|^2
 \leq 2\sum_{j\ne0}|c_j|^2 .
\]
Subtracting the normalized trace only decreases this norm. The bound by $\max_j|c_j|$ now gives the last assertion.
\end{proof}

If $A_i=f_i(U)$ satisfy $t\,tr\,|A_i|^{2l}=O_l(1)$ for every $l\geq1$, the first estimates apply to every fixed product $F$ of positive length, by H\"older's inequality for $t\,tr$. For products of length at least 2 the second estimates apply as well, by Cauchy-Schwarz on splitting the product in 2.

Here is the consequence for Wishart matrices. Recall that $Z_A=X_A-E(X_A)$.

\begin{thm}\label{primewish}
Let $n\to\infty$ through primes, $d\to\infty$, $t=Mn/d$ and $U=U_g$ for any $g\in T$. For a fixed number of moving functions put $A_i=f_i(U)$, including adjoints. Suppose
\[
 t\,tr\,|A_i|^{2l}=O_l(1)\qquad(l\geq1).
\]
Then for every word of length $p\geq2$,
\[
 \kappa_p(Z_{A_1},\ldots,Z_{A_p})=t\,tr(A_1\ldots A_p)+o(1).
\]
When $M=o(d)$ the same holds for $X$ if the scalar means are bounded. The moment bounds on the symbols are automatic if the variables converge in $*$-moments.
\end{thm}

\begin{proof}
Lemma \ref{catpure} gives condition (2) in the table of Theorem \ref{master}. For products of length at least 2, the second estimates in the lemma give the partial trace test and bounded $D_F$. In degree one use the first estimates when $M=o(d)$. For necessity of the moment bounds apply Lemma \ref{chaos}, using contractivity of expectation to pass from $X$ to $Z$ if needed.
\end{proof}

This already gives the free Bessel laws of \cite{bessel} and the Poisson arcs of \cite{cat} over the primes. Indeed for $U=U_C$ at finite positive rate we obtain $t\int f_1\ldots f_p$ for fixed Riemann integrable symbols. Label $s$ consecutive arcs of equal lengths by the $s$-th roots of unity and use the label as the symbol. A word with $k$ letters and $l$ adjoints has limiting cumulant $t$ if $k-l=0$ modulo $s$, and zero otherwise. The symbol $z$ itself gives the same rule with $k=l$. This is precisely the $*$-law $\pi_t^s$, including $s=\infty$.

What about the opposite regime? A convenient description uses the finite positive measure $\rho$ of a centered freely infinitely divisible law with finite variance, in the convention
\[
                   \kappa_{j+2}=\int x^j\,d\rho(x),\qquad j\geq0 .
\]
An atom at zero is the Gaussian part. For a compactly supported law such a representation is equivalent to free infinite divisibility, and $\rho$ is compactly supported and unique. This is the compact case of the free L\'evy representation, see \cite{ns}. In particular the measure for $\nu_{ab}$ is $SC(a,b)$ when $b\geq0$.

We can now prove Theorem D from the introduction.

\begin{thm}\label{resolution}
Let $M=1$, $n\to\infty$ through primes, $d\to\infty$, $t=n/d\to\infty$. Let $g\in T$ have order $q\to\infty$ and suppose $t/q\to\lambda$ in $[0,\infty]$. The compactly supported centered moment limits from real functions of $U_g$ are exactly the freely infinitely divisible laws with the following measures,
\[
 \begin{array}{|c|l|}\hline
 \lambda&\rho\\ \hline
 0&\text{any finite positive measure of compact support}\\ \hline
 0<\lambda<\infty&\sigma^2\delta_0+\lambda\sum_j x_j^2\delta_{x_j},
   \quad x_j\ne0,\ \sum_j x_j^2<\infty\\ \hline
 \infty&\sigma^2\delta_0\\ \hline
 \end{array}
\]
where $\sigma^2\geq0$ and repetitions are allowed. The same list holds for $X$ and for $Z$.
\end{thm}

\begin{proof}
Write $y_j=f(e^{2\pi i j/q})$, $0\leq j<q$. Theorem \ref{primewish} and Proposition \ref{cattorus} give the limiting cumulants from the second onwards as limits of the moments of
\[
                   \rho_n=\frac tq\sum_{j=0}^{q-1} y_j^2\delta_{y_j}.
\]
Indeed $q/n^2\to0$, so the extra copy of $1$ makes a vanishing relative error in the positive even moment bounds. These bounds give tightness and convergence of all moments on any weakly convergent subsequence. Compact support of the limiting probability law gives exponential bounds on its cumulants by analyticity of the $R$-transform at zero. Thus any limit of $\rho_n$ is compactly supported and is determined by its moments.

For $\lambda=\infty$ the bound on $(t/q)\max |y_j|^2$ forces every jump to go to zero. For $0<\lambda<\infty$, order the jumps by decreasing absolute value, pad by zeros and pass to coordinatewise limits $x_j$. The squared sums are bounded and the jumps beyond the first $m$ have size $O(1/\sqrt m)$. Testing away from zero gives exactly the sum in the table, leaving an arbitrary residual mass at zero.

Conversely, when $\lambda=0$ use Lemma \ref{roots} with $v=\rho(\mathbb R)$ and jump parameter distributed as $\rho/v$, taking zero if $v=0$. Assign midpoint quantiles to the $q$ points. The errors in all scaled moments are $O_p(t/q)$ as in Section 5. When $0<\lambda<\infty$, first keep a fixed finite list of jumps $x_j$. On the remaining points put equal numbers of $\pm\sigma/\sqrt t$, leaving one zero if necessary. These small jumps supply exactly the missing Gaussian part in the limit. The same prescription without the list works for $\lambda=\infty$.

For $X$ subtract the normalized spectral average of the chosen weights from each weight. In the first case this average is $O(1/q)$, and for the fixed finite list it is $O(1/q)$ as well. In the last case only the extra copy of $1$ can contribute to the average, which is then $O(1/(n^2\sqrt t))$. In all 3 cases $t$ times the squared correction tends to zero. By Cauchy-Schwarz and the binomial formula this leaves the higher scaled moments unchanged in the limit. Finally increase the finite list by a diagonal choice. This proves the converse.
\end{proof}

For the original cat no lower bound of order $n$ on its period is needed. Take for instance $d=\lfloor n/\sqrt q\rfloor$. Then $t\sim\sqrt q$, so every compactly supported freely infinitely divisible law of mean zero occurs. If one uses a generator of the centralizer, the same conclusion holds for \emph{every} choice of $d\to\infty$ with $n/d\to\infty$.

For $\nu_{ab}$ with $b>0$, the representing measure is continuous. Thus for the cat at prime sizes and high rate the exact condition is
\[
                             \frac{n}{d\,ord_n(C)}\to0 .
\]
Indeed any subsequence bounded away from zero would have a further subsequence in one of the last 2 rows. For $b=0$ and $a\ne0$ the condition at a positive finite $\lambda$ is instead that $1/(\lambda a^2)$ be an integer. In the last row only the semicircle and the degenerate law survive. No centered free Meixner law with $b<0$ occurs anywhere in this table.

\subsection*{Powers of 3}\label{ternary}

Let $n=3^k$, $q=n/3$, $Q=4q$. We use Arnold's cat and its permutation on $\mathbb Z_n^2$,
\[
 C=\begin{pmatrix}2&1\\1&1\end{pmatrix},\qquad U=U_C .
\]
The advantage of these moduli is that the orbits are long and every power of the permutation stays a permutation under partial transpose. Here is the picture at $n=9$. The origin is fixed, the 8 other multiples of 3 have period 4 and the remaining 72 points have period 12. Thus each 12th root occurs at least 6 times. The multiplicities are
\[
  \begin{array}{|c|c|c|c|}\hline
   z & 1 & z^4=1,\ z\ne1 & z^{12}=1,\ z^4\ne1\\ \hline
   \dim\ker(U-zI)&9&8&6\\ \hline
  \end{array}
\]
and add up to $9+3\cdot8+8\cdot6=81$. At every size an equally simple count suffices.

\begin{lem}\label{catgrid}
The spectral law of $U$ is
\[
 \frac1{n^2}\left(\delta_1+\sum_{s=1}^k 8\cdot 9^{s-1}\,m_{4\cdot3^{s-1}}\right),
\]
where $m_l$ denotes uniform measure on the $l$-th roots. Thus every $Q$-th root has multiplicity between $2n/3$ and $n$. With $dz$ normalized Haar measure we have
\[
 \left|tr\,f(U)-\int f(z)\,dz\right|\leq\frac{Var(f)}n,\qquad
 \|f(U)^\Gamma\|^2\leq \frac{3n}2\,tr\,|f(U)|^2,
\]
using variation around the circle with the given point values.
\end{lem}

\begin{proof}
Modulo $3$ we have $C^2=-I$. Also $C^4=I+3D$ with $D=\left(\begin{smallmatrix}11&7\\7&4\end{smallmatrix}\right)= C$ modulo $3$. Thus for $m\ne0$,
\[
 C^{4m}=I+3^{1+v_3(m)}D_m,\qquad D_m=\pm C\ (3),
\]
by successive cubing and taking powers prime to $3$. Since $D_m$ is invertible modulo $3$, each vector of additive order $3^s$ has period $4\cdot3^{s-1}$. Counting these vectors gives the formula. Each grid has integration error at most the variation divided by its size. The weighted sum of the reciprocal sizes is exactly $1/n$, also the mass at $1$.

The diagonal entries of $C^j$ are units modulo $3$ for all $j$, by checking $j=0,1,2,3$. Thus $(U^j)^\Gamma$ is a permutation, by solving for one input and one output. Write $c_j$ for the Fourier coefficients on the $Q$-th roots, so $f(U)=\sum_j c_j U^j$. Then $\|f(U)^\Gamma\|^2\leq Q\sum_j|c_j|^2$. Apply Parseval and use the weight $8/9$ of the largest grid.
\end{proof}

We use normalized Schatten norms. The point of the next estimate is that it makes no comparison between $k$ and $d$.

\begin{prop}\label{catflat}
Put $t=n/d$, $E_1=tr\otimes id$. Suppose $F=f(U)$ with
\[
 |c_j|\leq B\min\left(\frac1{|j|},\frac1{\sqrt{t|j|}}\right)
 \qquad(0<|j|\leq Q/2).
\]
Then for every $1\leq p<\infty$ we have
\[
 \|t E_1(F)-t(tr\,F)I\|_p\leq C_p B/\sqrt d .
\]
The hypothesis holds uniformly for fixed nonempty products of real symbols which are uniformly bounded, monotone on a bounded number of arcs, and satisfy $t\,tr\,|f_i(U)|^2=O(1)$ individually.
\end{prop}

\begin{proof}
For the last assertion, the variation bound gives $O(1/|j|)$ by cyclic summation by parts. Subdivide the grid into common intervals of monotonicity. Discard $\lceil Q/|j|\rceil$ points at each end of each interval, or the whole interval if shorter. The discarded part contributes $O(1/\sqrt{t|j|})$ by Cauchy-Schwarz, since the largest grid has weight $8/9$. On what remains each factor is $O(\sqrt{|j|/t})$ by monotonicity and the same second moment bound. The variation of the product on each remaining interval, including the jumps to zero, is therefore $O(\sqrt{|j|/t})$ by the product rule and uniform boundedness. Summation by parts gives the claim.

Set $P_j=(Tr\otimes id)U^j$. Dropping $c_0$ and subtracting the scalar trace costs at most a factor 2, so we have to bound $\|\sum_{j\ne0} c_jP_j\|_p$ by $O_p(B\sqrt d)$. Take $B=1$. Write
\[
 C^j=\begin{pmatrix}a&b\\b&e\end{pmatrix}.
\]
In $P_j$ we solve $(a-1)x+by=0$ and send $y$ to $bx+ey$, counting each solution. For $j=2\ (4)$ this gives a permutation since $a-1,e-1$ are units and $ae-b^2=1$. For $j=1+4m$, $a-1$ is a unit and the resulting map is multiplication by $(1-e)/(a-1)$. Its matrix has norm $\sqrt{3\gcd(q,m)}$, since $C^{1+4m}-C=3^{1+v_3(m)}CD_m$ for $m\ne0$ and $CD_m=\pm I$ modulo $3$. For $m=0$ the norm is $\sqrt n$. The other odd powers follow by adjoints.

The terms $j=\pm1$ thus cost $O(\sqrt d)$. The others just considered cost $O(1+\log(2d))$ in operator norm. Indeed on grouping $m\ne0$ by $h=\gcd(q,m)$ and writing $m=hr$ we use
\[
 \sum_{1\leq r\leq q/h}\min\left(\frac1r,\sqrt{\frac h{t r}}\right)
 \leq C(1+\log(2d)),
\]
by splitting at $r=t/h$. For the odd powers this bound is multiplied by $O(h^{-1/2})$, summable over powers of 3. For $j=2\ (4)$ take $h=1$.

It remains to deal with $j=4m\ne0$. All 3 entries $a-1,b,e-1$ have valuation $1+v_3(m)$. The same equations now give
\[
 P_{4m}=3h L_{\alpha_m},\qquad
 L_\alpha e_y=e_{\alpha y},\qquad
 \alpha_m=\frac{1-e}{a-1},\qquad h=\gcd(q,m).
\]
The ratio is taken after canceling the common power of 3. All $3h$ choices of $x$ give the same output. A useful feature is that these permutations are almost orthogonal. Indeed put $r_m=b/(a+e+2)$. Direct multiplication gives
\[
 C^{4m}-I=r_m(2C-3I)(C^{4m}+I),\qquad
 \alpha_m=\frac{1-5r_m}{1+5r_m}.
\]
Both changes of variable preserve congruence in both directions modulo each power of 3, since $2C-3I$ and $C^{4m}+I$ are invertible modulo $3$. Thus $\alpha_m-\alpha_l$ has valuation $1+v_3(m-l)$ for $m\ne l$. Counting common values gives
\[
 tr(L_{\alpha_m}^*L_{\alpha_l})=\frac{\gcd(q,m-l)}q .
\]

For fixed $h$ let $S_h$ be the sum of these terms $c_{4m}P_{4m}$. Its coefficients on the permutations are bounded by $C\min(1/|r|,\sqrt{h/(t|r|)})$, so $\|S_h\|\leq C(1+\log(2d))$. There are $O(1+\log(2d))$ choices with $h\geq t$. For $h<t$, the Gram matrix above has row sums at most $1+\log_3(q/h)$, by summing $\gcd(q/h,s)/(q/h)$ over residues $s$ modulo $q/h$. Summing the squared coefficients gives
\[
 \|S_h\|_2^2\leq C(1+\log(q/h))\frac ht(1+\log(t/h)).
\]
For $p\geq2$ use $\|S_h\|_p\leq\|S_h\|^{1-2/p}\|S_h\|_2^{2/p}$. The factor $(h/t)^{1/p}$ makes the sum over $h<t$ geometric up to logarithms, giving $O_p(1+\log(2d))$ since $q/h=(d/3)(t/h)$. This proves the estimate, using $(1+\log(2d))^2=O(\sqrt d)$. Smaller $p$ follow by monotonicity.
\end{proof}

The exclusion of $p=\infty$ is essential. Take $F=1_{\{1\}}(U)$, so all $c_j=1/Q$ and $t\,tr\,F=1/d$. Evaluating on the constant unit vector and keeping just the multiples of 4, whose entries are $\geq0$, gives
\[
 \|tE_1(F)\|\geq\frac3{dQ}\sum_{m=0}^{q-1}\gcd(q,m)
 =\frac{2k+1}{4d}.
\]
This can grow arbitrarily fast.

\subsection*{3 scales on one circle}

Here is the payoff from the calculation. By an arc of length $l$ we mean an interval of length $l$ in the angular coordinate $x$ of $z=e^{2\pi i x}$. Put $X_f=X_{f(U)}$ for short.

\begin{thm}\label{movingsymbols}
Let $n=3^k$, $M=1$, $d,k\to\infty$ and $t=n/d\to\infty$ at arbitrary relative speeds. Take finitely many uniformly bounded real functions $f_i$ on the circle, each monotone on a bounded number of arcs. The functions and arcs may vary. Suppose that $t\int f_i$ and $t\int f_i^2$ stay bounded. Then
\[
       \kappa_p(X_{f_1},\ldots,X_{f_p})=t\int f_1\ldots f_p+o(1)
\]
for every fixed word, with repetitions allowed. The variances of the normalized trace moments are $O_p(d^{-2})$.
\end{thm}

\begin{proof}
Every fixed product has bounded variation. Replacing the circle integral by the spectral integral on multiplying by $t$ costs $O(t/n)=O(1/d)$ by Lemma \ref{catgrid}. The spectral second moment bounds extend to all products. Hence the same lemma bounds the partial transpose norms by $O(\sqrt d)$. Proposition \ref{catflat} gives the partial trace test and the finite norm bounds, including single letters. Apply Theorem \ref{master} and the concentration estimate following it. Complex symbols with such real and imaginary parts are allowed by multilinearity, including adjoints.
\end{proof}

The distinction between 2 normalizations will be useful. A fixed arc $I$ gives a semicircle from the symbol $(1_I-|I|)/\sqrt t$ with variance $|I|(1-|I|)$. Alternatively one can center the matrix after applying the map associated to $1_I/\sqrt t$. In this case the variance tends to $|I|$ and disjoint arcs give free semicircles. In both computations the cumulants above degree 2 vanish. For the second one we use the centered assertion of Theorem \ref{master}.

We can now prove Theorem E from the introduction. We use the free Bessel convention introduced above.

\begin{thm}\label{threescales}
For $n=3^k$, $d,n/d\to\infty$, one column and the single permutation $U_C$ give simultaneously the following freely independent variables in joint $*$-moments,
\begin{enumerate}
\item a standard circular variable,
\item free Bessel variables with any prescribed positive rates and orders $1,2,\ldots,\infty$,
\item variables with any prescribed compactly supported centered freely infinitely divisible laws.
\end{enumerate}
We may prescribe any finite list in the last $2$ parts. All Choi matrices are functions of $U_C$.
\end{thm}

\begin{proof}
Use $z/\sqrt t$ on the whole circle. Its integral vanishes, and in degree 2 only the 2 words with one adjoint survive, each with cumulant one. All higher cumulants tend to zero. This is the circular law in $*$-moments.

Next give each Bessel variable of rate $s$ an arc of length $s/t$, the arcs pairwise disjoint. Subdivide such an arc into equal parts and use consecutive roots of unity, or run once around the circle at constant speed for order infinity. Extend by zero off the arc. After multiplication by $t$ the integrals give exactly the required cumulants.

For each remaining variable take an arc of length $T/t$, where for instance $T=\sqrt t$. Keep all the chosen arcs disjoint. If the representing measure is $\rho$ of mass $v>0$, use the increasing quantile of Lemma \ref{roots} on this arc, with rate $T$, variance $v$ and input law $\rho/v$. Extend again by zero. Its first integral vanishes, the second is $v/t$, and the higher scaled integrals converge to the prescribed cumulants. For $v=0$ take zero.

All these symbols meet the hypotheses of Theorem \ref{movingsymbols}. 2 distinct arcs give zero mixed products. For a mixed product with the circular variable and a single arc $I$, a factor $1/\sqrt t$ and Cauchy-Schwarz bound the scaled integral by $O(\sqrt{|I|})$, since another factor on $I$ has squared integral $O(1/t)$. Thus all mixed free cumulants vanish in the limit.
\end{proof}

\[
\begin{tikzpicture}[scale=.90]
\foreach \x/\length/\lab/\shade in {0/360/{1}/magenta,5.2/93/{T/t}/blue,10.4/27/{s/t}/brown}{
 \begin{scope}[xshift=\x cm]
 \draw[gray!45,line width=3pt] (0,0) circle (1.01);
 \draw[\shade,line width=3pt] (65:1.01) arc[start angle=65,delta angle=\length,radius=1.01];
 \fill[black] (65:1.01) circle (1.5pt);
 \node at (0,0) {$\lab$};
 \end{scope}}
\node at (0,-1.49) {circular};
\node at (5.2,-1.49) {free Meixner, $b\geq0$};
\node at (10.4,-1.49) {free Bessel};
\end{tikzpicture}
\]
The 3 lengths in the picture refer to the same circle. On an arc of intermediate length $T/t$ the whole range of jump sizes is available. For example, take the semicircle on $[0,4]$ for the input to the quadratic equation. This gives the free Meixner partner of the centered exponential, freely from the circular and Bessel variables. The first and last scales alone already put the Poisson and Gaussian regimes of \cite{cat} on the same matrix at the same time.

For the matrix-centered variables, bounded variation alone suffices under the same uniform bounds. Indeed for any product of length at least 2 the grid average of its absolute value is $O(1/t)$ by Cauchy-Schwarz. Together with summation by parts this gives the coefficient bound of Proposition \ref{catflat}. Theorem \ref{master} needs no test on a single letter in this case.

\section{The second circle of the cat}\label{clocksection}

For the moving arcs the random part is visible in the cumulants. What if we keep the variation of our symbol bounded, but allow it to oscillate very rapidly? We begin with a case in which an ordinary Gaussian appears in the mean matrix alone. For this example $U=U_C$, $n=3^k$, $q=n/3$, $Q=4q$ and $t=n/d$.

Take $d=\lfloor\sqrt k\rfloor$, $m=\lceil k/2\rceil$ and use the Riesz product
\[
 R(x)=\prod_{l=m}^{k-3}\big(1+\cos(2\pi\cdot4\cdot3^l x)\big),
 \qquad f(e^{2\pi i x})=\int_0^x(R(y)-1)\,dy .
\]
The sums of the frequencies with coefficients $-1,0,1$ are distinct by uniqueness of balanced ternary expansion. Thus $R$ has mean one and $f$ is odd, with variation at most $2$. Since $R\geq0$ and has period $1/(4\cdot3^m)$, this period also bounds $\|f\|_\infty$. Hence $F=f(U)$ has $tr\,F=0$ and $t\|F\|^2=O(1/d)$. The centered variable tends to zero in moments by Theorem \ref{master} and Lemma \ref{catgrid}.

Yet the second moment before centering stays away from zero. The degree of $R$ is less than $Q/2$, so the grid recovers the Fourier coefficients exactly. At frequency $4\cdot3^l$ we have $|c_{4\cdot3^l}|=1/(16\pi\cdot3^l)$. All frequencies are multiples of 4. On the coordinates prime to $3$ the permutations $L_{\alpha_r}$ for distinct $r$ modulo $q$ are orthogonal for the trace inner product, since distinct multipliers never agree there. Keeping just the indicated positive frequencies in $tE_1(F)=d^{-1}\sum_j c_jP_j$ gives
\[
 E(tr(X_F^2))\ \geq\ \|tE_1(F)\|_2^2
 \ \geq\ \frac23(k-2-m)\left(\frac{3}{16\pi d}\right)^2 .
\]
Thus the failure comes entirely from the matrix expectation.

We can in fact identify the law which disappears upon centering. Write $h(s)$ for the number of nonzero digits of the integer $s$ in balanced ternary, with digits $-1,0,1$.

\begin{thm}\label{riesz}
For the above Riesz product both $tE_1(F)$ and $X_F$ converge in moments to the ordinary Gaussian law $N(0,c)$, with
\[
 c=\frac{9}{128\pi^2}\sum_{\substack{s\in\mathbb Z\\3\nmid s}}
 \frac{4^{-h(s)}}{s^2},
\]
where $c$ is approximately $0.00389$.
\end{thm}

\begin{proof}
Put $L=k-2-m$ and $V=L_{\alpha_{3^m}}$. The high powers of the cat simplify considerably. Indeed writing $C^{4\cdot3^m}=I+T$, all entries of $T$ are divisible by $3^{m+1}$. Thus modulo $n$ we have $(I+T)^u=I+uT$ for every integer $u$. In the formulas for $r_l,\alpha_l$ above this gives
\[
 r_{3^m u}=u r_{3^m},\qquad \alpha_{3^m u}=\alpha_{3^m}^{\,u}\ (n),
\]
since all quadratic terms vanish, with $\alpha_0=1$. At frequency $4\cdot3^m u$, $0<2|u|<3^L$, the Fourier coefficient of $f$ is $2^{-h(u)}/(8\pi i\cdot3^m u)$. Writing $u=3^r s$ with $3\nmid s$, our formula for $P_{4\cdot3^m u}$ gives
\[
 tE_1(F)=\frac{3}{8\pi d}\sum_{r=0}^{L-1}H_{L-r}(V^{3^r}),
 \qquad
 H_j(z)=\sum_{\substack{3\nmid s\\2|s|<3^j}}
 \frac{2^{-h(s)}}{i s}z^s .
\]
Let $H$ denote the full series. Since the sum of $2^{-h(s)}$ over all strings of $j$ digits is $2^j$, the terms with $3^{j-1}\leq2|s|<3^j$ have absolute sum $O((2/3)^j)$. Hence replacing $H_{L-r}$ by $H$ costs $O(1)$ in the sum before division by $d$. Also $H$ is H\"older of any order $0<\delta<1-\log_3 2$, by weighting the absolute coefficients by $|s|^\delta$.

This brings us to the lacunary sums studied by Kac \cite{K} and Salem and Zygmund \cite{SZ}. The usual covariance terms $\int H(z)H(z^{3^j})\,dz$ vanish for $j\geq1$, because no frequency of $H$ is divisible by $3$. We give the moment argument to handle also the finite grids.

On the coordinates $y$ with $v_3(y)=a$, taking $a=k$ for zero, all cycles of $V$ have length $3^{\max(L+1-a,0)}$ by the valuation formula for $\alpha_l-1$. Thus on this part we can sample the spectrum by rounding a uniform point $z$ on the circle to the nearest root of that order. By H\"older continuity the total error in replacing this root by $z$ in the sum is at most
\[
 C\sum_{r=0}^{L-1}\min(1,3^{\delta(r-L-1+a)})=O(1+a).
\]
Since this part has weight at most $3^{-a}$, the error is bounded in every fixed $L^p$ before division by $d$.

It remains to compute the moments of $L^{-1/2}\sum_{r<L}H(z^{3^r})$. First replace $H$ by $H_J$ for fixed $J$. Integration in the $p$-th moment requires
\[
 \sum_{i=1}^p s_i3^{r_i}=0,\qquad 3\nmid s_i,\quad 2|s_i|<3^J .
\]
Order the exponents and split them into groups at every gap larger than $J+\log_3 p$. Each group sums to zero separately, since at a gap the lower sum is smaller in absolute value than the power of 3 dividing the upper sum. Thus there are no singletons. With $l$ groups we have $O_{pJ}(L^l)$ choices, as each group has bounded width. Only pairs survive the normalization. In each pair the exponents must coincide and the frequencies must be opposite. Each pairing has $L^{p/2}+O_{pJ}(L^{p/2-1})$ choices of separated exponents, and each pair contributes $\int H_J^2\,dz$. These are the Gaussian moments.

Finally $g=H-H_J$ is real with $E(g(z)\mid z^3)=0$, since no frequency is divisible by 3. By convexity, with $b=\|g\|_\infty$,
\[
 E(e^{u g(z)}\mid z^3)\leq\cosh(ub)\leq e^{u^2 b^2/2}.
\]
Successive conditioning gives the same bound for the exponential moment of the normalized sum with $g$ in place of $H$. Hence its $L^p$ norm is at most $C_p b$, tending to zero as $J\to\infty$. Parseval and $L/d^2\to1/2$ now give the stated variance. The assertion for $X_F$ follows by H\"older since its matrix-centered part tends to zero in moments.
\end{proof}

\subsection*{Prescribing the mean matrix}

The regularity of the weights matters. In fact higher and higher powers of the same cat give access to a second circle, on the output leg alone. Here is the consequence for probability laws.

\begin{thm}\label{catheat}
For this construction we denote the exponent by $l$. Let $n=3^l$, $M=1$, $d\to\infty$ and $t=n/d\to\infty$, at arbitrary relative speeds. For every compactly supported probability law $\rho$ on $\mathbb R$ and every $v\geq0$, there are real functions of the cat $A=f_n(U)$ such that
\[
 X_A\longrightarrow \rho\boxplus SC(0,v),\qquad v(X_A)\longrightarrow v .
\]
The mean matrices have limiting law $\rho$. In particular every compactly supported law occurs for $v=0$.
\end{thm}

\begin{proof}
First fix $r$ with $2r\leq l$, and set $N=3^r$, $h=n/N$. By the cubing computation of Lemma \ref{catgrid},
\[
 C^{4h/3}=I+hB,\qquad
 B=\begin{pmatrix}a&b\\ b&e\end{pmatrix}=\pm C\ (3) .
\]
Since $h^2=0$ modulo $n$, the $j$-th power is simply $I+jhB$. Write $V=U^{4h/3}$ and $L_\lambda e_y=e_{\lambda y}$. We claim that
\[
 E_1(V^j)=\frac{\gcd(j,N)}N L_\lambda^j,\qquad
 \lambda=1+h(e-b^2/a).
\]
Indeed the first coordinate returns when $jh(ax+by)=0$ modulo $n$. There are $h\gcd(j,N)$ choices of $x$ for every $y$, all giving second coordinate $(1+jh(e-b^2/a))y=\lambda^j y$. The division is legal since $a$ is a unit.

Now $e-b^2/a$ is a unit too. The permutation $L_\lambda$ has order $N$, with a proportion $2/(3\cdot3^s)$ of points on cycles of length $N/3^s$ for $0\leq s<r$, by considering $y$ of valuation $s$. The remaining proportion $1/N$ consists of fixed points. Thus its spectral law tends to Haar measure as $r\to\infty$, independently of $l\geq2r$. Take the bounded quantile of $\rho$ on the circle and apply it to $L_\lambda$, obtaining a Hermitian matrix $D$ with limiting law $\rho$. Write
\[
 D=\sum_{j=0}^{N-1} c_j L_\lambda^j,\qquad
 F=\sum_{j=0}^{N-1}\frac{N c_j}{\gcd(j,N)} V^j .
\]
Then $F=F^*$, $E_1(F)=D$ and $\|F\|+\|F^\Gamma\|=O(N^2)$, since the partial transposes are permutations by Lemma \ref{catgrid}. Choose $r\to\infty$ so slowly that $N^2=o(\sqrt t)$. Set
\[
 A=\frac Ft+\sqrt{\frac{v}{2t}}(U+U^*).
\]
We have $\|A\|+\|A^\Gamma\|=O(t^{-1/2})$. Also $D_A=tE_1(A)=D+o(1)$ in operator norm, since $E_1(U)$ sends every basis vector to $e_0/n$, giving an error $O(1/\sqrt d)$.

The covariance of the random part is particularly simple. For any output matrix $T$,
\[
 E_1(U^{\pm1}(I\otimes T)U^{\mp1})=(tr\,T)I,\qquad
 E_1(U(I\otimes T)U)_{zy}=\frac1n T_{3z+y,-z}.
\]
Indeed in the first formula equality of the first coordinates forces a diagonal entry of $T$, and the sum runs through the whole diagonal. In the second one, the input $(x,y)$ passes through $(2x+y,x+y)$ and $(2x+y,u)$ to $(x,z)$, forcing $x=-z-y$, $u=3z+y$. The last array is a rearrangement of $T/n$, hence has operator norm at most $\|T\|/\sqrt n$ by the ordinary Hilbert-Schmidt norm. Using adjoints and $\|F\|=o(\sqrt t)$ gives, uniformly,
\[
 tE_1(A(I\otimes T)A)=v(tr\,T)I+o(1)\|T\| .
\]
In particular $v(X_A)\to v$.

For completeness expand each moment in $Z_A=X_A-I_d\otimes D_A$ and $I_d\otimes D_A$. In the Wick formula on $p$ centered letters there are no fixed points. With $w$ local minima on the cycles of $\sigma$, Lemma \ref{wire} bounds each term, including the bounded intervening matrices, by
\[
 O\left(d^{\#\pi-p-1+w}t^{w-p/2}\right).
\]
Indeed every extremum costs $O(\sqrt d)$ and the 2 extra factors $\sqrt n$ cancel the normalized trace. We have $\#\pi\leq 1+\#\{j:\sigma(j)>j\}\leq p+1-w$, since each cycle of $\pi$ has a weak descent and $\pi(\sigma(j))=\gamma(j)$. On a cycle of length at least 3, rotate the cut to place one letter between its 2 neighbors in the linear order. Then $w<p/2$ and the term vanishes. For a crossing pairing the exponent of $d$ is strictly negative. In each remaining noncrossing pairing the displayed covariance contracts an innermost pair to $v$ times the normalized trace of its gap. This is precisely the free Wick formula for a semicircle free from the limiting mean matrix, proving the result.
\end{proof}

\subsection*{Putting jumps on the cat}

In the preceding construction the low powers of the cat gave a semicircle and the high powers gave the prescribed mean matrix. We can replace the semicircle by a free Poisson variable. The issue is now to check freeness in every degree, since the pairs alone no longer determine the answer.

\begin{thm}\label{catpulse}
Let $\rho,\mu$ be compactly supported probability laws on the line, with $\mu$ freely infinitely divisible. There are $n=3^l$, $M=1$, $d,n/d\to\infty$ and real functions $f_n$ such that
\[
 X_{f_n(U)}\longrightarrow\rho\boxplus\mu,\qquad
 v(X_{f_n(U)})\longrightarrow Var(\mu).
\]
The $2$ summands can be obtained jointly as free variables on the same Wishart column.
\end{thm}

\begin{proof}
Keep $N=3^r$, $h=n/N$ and the permutation $L=L_\lambda$ of Theorem \ref{catheat}. First take $D$ to be a fixed Laurent polynomial of $L$, meaning a polynomial real on the circle. Take a real smooth function $g$ of compact support on the line. For a large integer $T$ put
\[
 f_T(e^{2\pi i x})=g(Tx)\quad(-1/2<x\leq1/2),\qquad
 A=f_T(U)=\sum_j c_j U^j,\qquad c_j=T^{-1}\widehat g(j/T),
\]
with Fourier kernel $e^{-2\pi i x\xi}$. Thus $\sum |c_j|=O_g(1)$ and $T\sup|c_j|=O_g(1)$. Send $l\to\infty$ first with $d=\lfloor n/T\rfloor$, then $T\to\infty$, then $r\to\infty$. Error estimates in this order are understood as successive upper limits, so we need no convergence of the intermediate arithmetic coefficients. We verify that $X_A$ becomes free from $I_d\otimes D$, with cumulants $\int_{\mathbb R}g(x)^p\,dx$.

First, the crossing terms in any fixed joint word disappear in the first limit. By absolute summability and the Schatten bound of Section 4, we can fix the Fourier powers throughout the word. Absorb the inserted powers of $L$ into the adjacent letters on the output side. Modulo $h$ the resulting permutations are just powers of the cat. Each solution of the Wick equations modulo $h$ has at most $N^{2p}$ lifts modulo $n$ at length $p$. With $N,T$ fixed, normalization changes the bound only by a constant, so the crossing estimate of \cite{cat} applies. Indeed no integral power of $C$ is anti-diagonal, and the normalized count modulo $h$ for a crossing is $O(1/h)$.

For a noncrossing block we have to evaluate
\[
 tE_1\big(A(I\otimes L^{m_1})A\ldots(I\otimes L^{m_{p-1}})A\big),
 \qquad t=n/d .
\]
In the first limit a fixed tuple of powers $j_1,\ldots,j_p$ contributes zero in operator norm unless $\sum j_i=0$. Indeed modulo $h$ its product is $C^{\sum j_i}$. For a positive exponent the first diagonal entry exceeds one, so the first coordinate constraint gives column sums $O(1/h)$ after partial trace, and row sums at most one. For negative exponents take adjoints. Absolute summability again permits this reduction.

If all $m_i=0$, the surviving answer is $T\int_{\mathbb T} f_T^p=\int_{\mathbb R}g^p$, times the identity. Otherwise choose $i$ with $m_i\ne0$ and put $s_u=\sum_{a=1}^u j_a$. Since $\lambda=1+h\theta$ with $\theta$ a unit and $h^2=0$ modulo $n$, the product permutation when the total exponent is zero is
\[
 I+h\theta\sum_{u=1}^{p-1}m_u C^{s_u} e_{22} C^{-s_u}.
\]
Write $a_s,b_s$ for the first row of $C^s$. The upper right entry in the sum is $H=\sum_u m_u a_{s_u}b_{s_u}$. The normalized trace norm of the partial trace is at most $\gcd(N,H)/N$. Indeed this bounds the fraction of points fixing their first coordinate, by solving for the second coordinate modulo $N$.

On each class of $s$ modulo 4, $a_s b_s$ runs uniformly through its residue class modulo 3, viewed modulo $N$. To see this, increasing $s$ by $4\cdot3^j$ changes the product modulo $3^{j+2}$ by
\[
 3^{j+1}(a_{s+1}b_s+a_s b_{s+1}),
\]
by the cubing computation of Lemma \ref{catgrid}. The parenthesis is a unit modulo 3, by checking $C^s=\pm I,\pm C$ there. This proves the assertion digit by digit.

Eliminate $j_{i+1}$ using the zero sum, bounding $T|c_{j_{i+1}}|$ by a constant. Varying $j_i$ now changes only $s_i$. In the second limit the weights $|c_{j_i}|$ have equal total mass on each residue class modulo $4N$, by Riemann sums for $|\widehat g|$. Thus the weighted mean of $\gcd(N,H)/N$ is $O_{gm_i}((r+1)/N)$, uniformly in the remaining indices. Indeed fixing the class modulo 4, the fraction with $3^j\mid H$ is at most $\min(1,3^{1+v_3(m_i)-j})$ for $0\leq j\leq r$. Sum with weights $3^j/N$ and use the bounded absolute sums for the other coefficients.

Consequently any nonconstant power of $L$ in a gap kills the block in trace norm in the successive limits. The errors can be passed through outer blocks. For $p\geq2$ the block map with arbitrary gaps $B_i$ has operator norm bounded by
\[
 t\|E_1(A^2)\|\|A\|^{p-2}\prod_i\|B_i\|
\]
by the row and column estimate in the proof of Theorem \ref{master}. The first factor is bounded by the calculation with zero gaps. By trace duality and cyclic rotation we have the same bound in trace norm with one gap measured in trace norm. Thus induction gives exactly the free moment formula, each gap contributing its scalar trace since $L$ tends to Haar measure.

Finally replace $I_d\otimes D$ by $X_{F/t}$ with $F$ as in Theorem \ref{catheat}. At fixed $N$ their difference vanishes in every finite norm in the first 2 limits by the centered Wick estimate in Theorem \ref{catheat}. Indeed $\|F\|+\|F^\Gamma\|=O_{N}(1)$, giving an extra factor $O_{N}(t^{-1/2})$ per centered letter. Approximate the quantile of $\rho$ by real Fej\'er polynomials. Smooth functions $g$ approximating step functions give arbitrary finite lists of jumps and intensities. A scalar drift is obtained with the symbol $c/t$, since $X_{I/t}\to I$ in moments.

For clarity, the free L\'evy representation gives $\kappa_{p+2}(\mu)=\int x^p\,d\sigma(x)$ with $\sigma$ finite positive and compactly supported. Approximate $\sigma$ in moments by finite positive measures away from zero, replacing mass $w$ at $x$ by a jump of intensity $w/x^2$ and size $x$, and adjust the mean by the drift. The variance assertion follows from $t\,tr\,A^2\to\int g^2$ and the vanishing random variances of the drift and mean terms. Taking a diagonal sequence for the first successively many joint moments finishes the proof.
\end{proof}

\subsection*{The exponential law and its liberations}

We return to \cite{lost}. The Bercovici-Pata bijection \cite{bp} preserves cumulants, going from classical to free. The Meixner rule preserves the 2 parameters of the orthogonal polynomials.

Let $\mu=M(a,b)$ be a centered classical Meixner law of variance $1$, with $b\geq0$. Recall that its monic recurrence has $\alpha_j=ja$, $\beta_j=j(1+(j-1)b)$. Denote its free Meixner partner by $\mu^\oplus=\nu_{ab}$ and its Bercovici-Pata image by $\mu^+$. With $K_\mu(z)=\log\int e^{zx}\,d\mu(x)$, the classical equation is
\[
 K_\mu''=1+aK_\mu'+b(K_\mu')^2.
\]
We recall a short proof. For the monic polynomials $P_j$ put $F(x,w)=\sum_{j\geq0}P_j(x)w^j/j!$. The recurrence gives
\[
 (1+aw+bw^2)\partial_w F=(x-w)F.
\]
Thus $F=\exp(xu(w)-K_\mu(u(w)))$ since its expectation is one, with $u'=1/(1+aw+bw^2)$ and $u(0)=0$. Comparing the constant terms in $x$ gives $K_\mu'(u(w))=w$. This proves the equation, and also convergence of the series near zero.

\begin{prop}
For either liberation the free cumulants from the second onwards are the moments of a probability law. More precisely we have
\[
 \begin{array}{|c|c|c|}\hline
 \text{law}&\kappa_{j+2}&\text{representing law}\\ \hline
 \mu^+&k_{j+2}(\mu)&\delta_a*\mu^{*2b}\\ \hline
 \mu^\oplus&\kappa_{j+2}(\nu_{ab})&SC(a,b)\\ \hline
 \end{array}
\]
where the middle column gives the moment of order $j$ of the last column, for $j\geq0$.
\end{prop}

\begin{proof}
The Meixner law is classically infinitely divisible in this range, as recalled in \cite{lost}. Differentiate the classical equation and integrate once to get
\[
 (\log K_\mu'')'=a+2bK_\mu',\qquad K_\mu''(z)=\exp(az+2bK_\mu(z)).
\]
This is the exponential moment series of the first representing law, with $\mu^{*0}=\delta_0$. The second assertion follows from Section 1.
\end{proof}

The means of the 2 representing measures are both $a$, but the variances are $2b$ and $b$. We next give a way to see both answers at once, keeping the column fixed.

\begin{thm}
The $2$ laws $\mu^+,\mu^\oplus$ can be obtained as a freely independent pair in joint moments from $2$ linear block modifications of the same rank one Wishart matrix. Both matrix expectations are zero.
\end{thm}

\begin{proof}
Take $M=1$ and primes $n$ between $d^2$ and $2d^2$. Split the $n-1$ nontrivial roots of unity into 2 equal sets. Use one function on each set, extending it by zero to the rest of the spectrum. Each set has normalized spectral mass $\alpha=(n-1)^2/(2n^2)$. In the quantile construction of Section 5 use the effective rate $t'=\alpha n/d$ on each set. Subtract the average of the weights on that set only. The first cumulants then vanish exactly.

For the possibly unbounded representing law, first clip $y$ to $[-\log d,\log d]$. All its moments converge by dominated convergence. The roots have size at most $\log d+1$ for large $d$, so the discretization error in degree $k$, multiplied by $t'$, is $O_k((1+\log d)^k/d)$. Lemma \ref{roots} still gives the desired limits since its polynomials have fixed degree and all the clipped moments are bounded. The mean adjustment is $O((1+\log d)/n)$ and makes a vanishing change to the higher scaled moments by the binomial formula. Thus Theorem \ref{grid} applies to both functions. All mixed products of the symbols vanish, giving zero mixed free cumulants.
\end{proof}

For the mean one exponential, centered by subtracting one, the parameters are $a=2,b=1$. The first representing law is the gamma law $xe^{-x}dx$ on $[0,\infty)$ and the second is the semicircle on $[0,4]$ with center $2$. We obtain
\[
 \begin{array}{|c|c|c|c|}\hline
 &\kappa_2&\kappa_3&m_4\\ \hline
 \mu^+&1&2&8\\ \hline
 \mu^\oplus&1&2&7\\ \hline
 \end{array}
\]
compared with $m_4(\mu)=9$. The second answer is also the law of $P^{-1}-1$ for $P\sim\pi_2$. Indeed, if $y=G_{P^{-1}}(z)$, then $y=1/z-G_P(1/z)/z^2$. Using $1/z=1/G_P(1/z)+2/(1-G_P(1/z))$ gives $z^2y^2+(1-3z)y+2=0$. Replacing $z$ by $z+1$ gives the same equation as the continued fraction of $\nu_{2,1}$, with the branch fixed by the mean. Thus a linear modification of a rank one matrix also gives a law usually obtained by taking an inverse.

There is a third answer from \cite{cycles}. Divide the classical cumulant of order $k$ by $(k-1)!$ before using it as a free cumulant. For this same centered exponential the representing law is now $\delta_1$, and the fourth moment is $3$. Splitting the roots into 3 sets of asymptotically equal sizes gives this Marchenko-Pastur variable freely from the other 2, by the same proof. The program \texttt{meixner.py} checks the 3 answers as well as the mixtures of Section 1 by exact arithmetic.

We can now include the ordinary exponential itself and use just the cat throughout. The distinction between the 4 laws is particularly simple at order 4. A second distinction appears when we separate what comes from the matrix expectation and what comes from the fluctuations around it. All the laws in the table have variance $1$.

\begin{thm}\label{four}
Let $\xi$ be an exponential variable of mean one. From a single complex Gaussian column, with Choi matrices given by $4$ functions of the same cat, we can obtain $4$ freely independent variables with the following laws in moments,
\[
 \begin{array}{|l|c|c|c|}\hline
 \text{law}&\kappa_3&m_4&\lim v(X)\\ \hline
 \xi-1&2&9&0\\ \hline
 \text{Bercovici-Pata image of }\xi-1&2&8&1\\ \hline
 \pi_2^{-1}-1&2&7&1\\ \hline
 \pi_1-1&1&3&1\\ \hline
 \end{array}
\]
The block sizes are powers of $3$ and the rates tend to infinity.
\end{thm}

\begin{proof}
First, in Theorem \ref{catpulse} we can use several smooth real functions $g_i$ with disjoint compact supports on the line. In a block with ordered letters $i_1,\ldots,i_p$ and no intervening powers of the output permutation, the integral is now
\[
                        \int_{\mathbb R}g_{i_1}\ldots g_{i_p}.
\]
It vanishes as soon as 2 different functions occur. With a nonconstant power in a gap, eliminate the same Fourier index as before and use the bound for the corresponding function. The residue class argument is unchanged. For the passage through outer blocks the row and column bound uses the second moments of the 2 end letters. Thus the limits from the functions are free from one another and jointly free from the prescribed output law. The latter is obtained with random variance tending to zero.

Next, any finite list of finite jump measures can be approximated in this way. For each jump use a constant function on an interval of length its intensity, and place all these intervals apart before smoothing. Adjust the first cumulants separately by scalar drifts. Finally approximate the 3 representing measures $xe^{-x}dx$ on $[0,\infty)$, $SC(2,1)$ and $\delta_1$ by finite positive measures away from zero in successively more moments. Truncation followed by discretization suffices. Approximate the prescribed output law of $\xi-1$ by bounded truncations as well. Each joint moment is a polynomial in a finite list of marginal moments by freeness. A diagonal choice therefore gives the stated joint limit, with the 3 random variances tending to the masses of the representing measures.
\end{proof}

The numbers $9,8,7,3$ already distinguish the 4 laws. The last column gives a different piece of information. The original exponential is carried by the mean matrix, whereas each of its 3 images has all its variance in the random part. The 4 matrices are quadratic functions of exactly the same Gaussian entries.

\section{First returns and the coin}\label{returns}

The first return to a subset is the induced transformation of Kakutani \cite{Ka}. For a finite permutation we simply skip the points of the cycle which are outside the subset.

Can we use the very same cat as in \cite{cat}, even for the free binomial laws? There is a simple way to put a coin into the picture. Color the second coordinates red and blue. From a red point follow the cat until we get back to red, and do the same with blue. We obtain 2 permutations, one on each color. The point is that each permutation still gives the full Poisson rate.

To be precise, work on $\mathbb Z_n^2$ and let $Ue_z=e_{Cz}$, where
\[
 C=\begin{pmatrix}2&1\\1&1\end{pmatrix}.
\]
Take any partition of $\mathbb Z_n$ into a fixed number of sets $S_j$, with $|S_j|/n\to\alpha_j>0$. Write $Q_j$ for their diagonal projections and $P_j=I_n\otimes Q_j$. On the strip $\mathbb Z_n\times S_j$ let $R_j$ take a point to the next point in that strip on its cat cycle. We use its permutation matrix on the strip, extending everything by zero outside, so that $R_j^0=P_j$. For instance
\[
 R_j=\sum_{m\geq1}P_j U((I-P_j)U)^{m-1}P_j .
\]
This sum is finite at each size. For arbitrary orthogonal output projections summing to $I_n$ we can work in an adapted basis and conjugate back on the output leg.

\begin{thm}\label{catreturn}
Suppose $n,d\to\infty$ with $Mn/d\to t\in(0,\infty)$. For bounded real Riemann integrable functions $f_j$ on the circle, put $A=\sum_j f_j(R_j)$, using the functional calculus on each strip. The limit law of $X_A$ is the ordinary mixture with weights $\alpha_j$ of laws with free cumulants
\[
 \kappa_p^{(j)}=t\int_{\mathbb T} f_j(z)^p\,dz,\qquad p\geq1,
\]
where $dz$ is Haar probability measure. The result holds jointly, with products of the corresponding functions in the integral, and includes $M=1$.
\end{thm}

\begin{proof}
The output decomposition is exact by the formula with $B$. Fix one strip, omit $j$ and write $E_1=tr\otimes id$. We first show that for $k\ne0$ we have $\|E_1 R^k\|_1\to0$, using normalized Schatten norms. For $k>0$ denote the time of the $k$-th return from $z$ by $s_k(z)$. On a cycle meeting our strip the successive gaps between visits add up to the length of the cycle. Hence
\[
 \sum_{z\ \text{in the strip}}s_k(z)\leq k n^2 .
\]
There are at most $kn^2/L$ points with $s_k>L$. For the others to contribute to the partial trace we need $(C^mz)_1=z_1$ for some $1\leq m\leq L$. For each fixed $m$ this nonzero linear congruence has $O_m(n)$ solutions. Each point contributes at most $1/n^2$ to the normalized trace norm, since it gives one matrix unit divided by $n$. Let $n$ and then $L$ tend to infinity. Negative powers follow by taking adjoints.

In a noncrossing term of Proposition \ref{wick}, remove an interval block. On powers of $R$ this gives the partial trace of the power with the sum of the exponents. We can replace it by $Q$ for sum zero and by zero otherwise. The errors tend to zero in trace norm, since partial trace is contractive and the remaining factors have norm at most one. Repeating gives precisely the claimed cumulants for Laurent polynomials, with the factor $tr\,Q\to\alpha$ at the final trace.

For the other terms cut off each power at return time $L$, backwards for negative powers. The resulting matrices are dominated entry by entry by $\sum_{m=-L}^L U^m$. For fixed cat powers every crossing term tends to zero by the proof of Theorem \ref{master} applied to the powers as in \cite{cat}. The entrywise comparison is valid because the matrices have entries in $\{0,1\}$ before summation. The discarded part of $R^k$ is a partial permutation of normalized Schatten $p$-norm at most $(|k|/L)^{1/p}$. By the independent copies estimate of Section 4, the absolute value of each Wick term of length $p$ is bounded by a constant times the product of these Schatten norms of the arguments, for bounded $Mn/d$. Telescoping therefore removes the cutoff.

Finally the partial trace computation gives convergence of the spectral measure on the strip to Haar measure. Approximate each function by its Fej\'er means in $L^p$ and use the same Schatten estimate. Indeed for any fixed polynomial approximation the $p$-th power of the error is Riemann integrable, so its spectral integral converges to the Haar integral.
\end{proof}

The program \texttt{catchecks.py} checks the periods, partial traces and strip permutations at small sizes. The additional output permutations and the residue computation for the jump construction are checked in \texttt{clock.py}. For instance, take $n=5$ and color the coordinates $0,1$ red, the rest blue. On the cat orbit starting at $(1,0)$ the 2 colors give the following picture. The upper arrows join consecutive red points, and the lower ones join consecutive blue points.

\[
\begin{tikzpicture}[scale=.93]
\foreach \i/\x/\y/\c in {0/1/0/magenta,1/2/1/magenta,2/0/3/blue,3/3/3/blue,4/4/1/magenta,5/4/0/magenta,6/3/4/blue,7/0/2/blue,8/2/2/blue,9/1/4/blue}{
 \node[fill=\c!9,draw=\c!75,rounded corners=2pt,inner sep=2pt] (a\i) at ({1.43*\i},0) {\small $(\x,\y)$};
}
\foreach \i [evaluate=\i as \j using int(\i+1)] in {0,...,8}{\draw[gray,->] (a\i)--(a\j);}
\foreach \i/\j in {0/1,1/4,4/5}{\draw[magenta,thick,->] (a\i.north) to[out=60,in=120] (a\j.north);}
\foreach \i/\j in {2/3,3/6,6/7,7/8,8/9}{\draw[blue,thick,->] (a\i.south) to[out=-60,in=-120] (a\j.south);}
\draw[magenta,thick,->] (a5.north) .. controls +(0,2.4) and +(0,2.4) .. (a0.north);
\draw[blue,thick,->] (a9.south) .. controls +(0,-2.4) and +(0,-2.4) .. (a2.south);
\end{tikzpicture}
\]

All these diagonal masks and permutations come from just 2 matrices. Take $U$ and the clock $Ze_{xy}=e^{2\pi i y/n}e_{xy}$. Then $U^*ZU$ reads $x+y$, so the algebra contains every diagonal mask. Fourier transformation on both legs turns $U$ into $U^{-1}$ and $Z$ into a unit translation on the second coordinate, up to sign. This is the action of the affine group $\mathbb Z^2\rtimes_C\mathbb Z$ modulo $n$, since $(0,1)$ and $C(0,1)$ generate $\mathbb Z^2$. The input change of basis preserves the Gaussian law and the output change preserves the trace.

We can now prove the assertion about the cat in Theorem B from the introduction.

\begin{thm}\label{catmeixner}
For $b\geq-1$ and $0\leq v\leq\min(1,1+b)$ we can obtain $\nu_{ab}$ with $v(X_A)\to v$ using one column and Choi matrices in the algebra generated by $U,Z$. We can impose $\|K\|=O(1)$ and $\|A\|\|A^\Gamma\|=o(d)$. For $v=1$ we can impose $E(X_A)=0$ exactly.
\end{thm}

\begin{proof}
Write $r=1+b$. Approximate $L(0,1-v;a,r-v)$ by a finite list of labels $u$ with their probabilities, using midpoint quantiles. Assign a strip to each label. For a fixed large rate $t$ take on this strip the quantile of
\[
 u/t+J,\qquad J\ \text{as in Lemma \ref{roots} with}\quad
 \rho=SC(a-u,r-v),
\]
taking $J=0$ for $v=0$. The first cumulant is $u$ and the second is $v+u^2/t$. In degree $p\geq2$ the cumulants tend to $v\,m_{p-2}(\rho)$ as $t\to\infty$, uniformly for bounded $u$. Thus the conditional limit is $L(u,v;a,r)$. Proposition \ref{mix} gives the assertion on refining the list. The random variance is the average of the second cumulants in the limit at fixed rate, by $v(X_A)=(Mn/d)tr\,A^2$.

Here are details for the norm bounds. At each fixed stage use a real Fej\'er approximation $f=\sum a_k z^k$ on each strip. It keeps $a_0=u/t$ and satisfies $t\sum |a_k|^2\leq v+u^2/t$. For each $k\ne0$ cut off $R^k$ as above and delete also the arrows fixing the first coordinate. Use adjoints for negative powers. This makes the partial trace exactly $a_0Q$, with arbitrarily small moment errors by the proof of the theorem.

In $E_1(A^*A)$ the diagonal terms on the strip are bounded by $\sum |a_k|^2 Q$. Each cross product of distinct powers before taking $E_1$ is dominated entrywise by a finite sum of $U^m$ with $m\ne0$, apart from its scalar coefficient. Indeed the 2 different visits to a common endpoint have distinct signed times. Now $\|E_1 U^m\|\to0$. For $m>0$ its column sums are $O_m(1/n)$ since $(C^m)_{11}>1$, and its row sums are at most one. Take adjoints for $m<0$. This gives the bound on $K$. Also the partial transpose of any masked $U^m$ has bounded row and column sums at fixed $m$, since both diagonal entries of $C^m$ are nonzero. Thus $\|A\|\|A^\Gamma\|$ is bounded at each fixed stage.

Choose successively the list, rate, polynomial degrees and cutoff for accuracy $1/l$ in the first $l$ moments and the variance. Then take $d,n$ large enough with $M=1$ and $n/d$ close enough to the chosen rate to achieve these estimates and $\|A\|\|A^\Gamma\|/d<1/l$. For $v=1$ the only label is zero, giving the last assertion.
\end{proof}

This also gives the construction of Theorem \ref{indicator} by returns. For any compactly supported law of mean zero and variance $1$, take the labels from its mixing law $D$ and replace $SC(a-u,r-v)$ by the law of $x-u$ for $x$ of law $\rho$ in that theorem. The same proof applies since the labels and the supports are uniformly bounded.

This construction uses masks as well as powers of the cat. At fixed rate a single fixed function of the cat alone gives a compound free Poisson law by \cite{cat}. For growing rates the return argument gives a diagonal choice of dimensions. It makes no assertion for prescribed speeds of growth.

We finish by keeping the original cat and its returns on the same Wishart matrix. The answer involves the usual cat map on the continuous torus $\mathbb T^2$, in additive coordinates. Write $U$ also for the formal shift with $U f U^{-1}=f\circ C^{-1}$ and put
\[
 \mathcal E(fU^m)(y)=1_{\{m=0\}}\int_{\mathbb T} f(x,y)\,dx .
\]
Thus we multiply functions and shifts by the indicated rule before applying $\mathcal E$.

\begin{prop}\label{catcoupling}
At the finite rate of Theorem \ref{catreturn}, take $S_j$ by sampling fixed half-open arcs at $y/n$. All mixed $*$-moments of $X_{U^m},X_{R_j^k}$ converge for integer $m,k$. Sum over noncrossing partitions, evaluating each block with letters $A_1,\ldots,A_l$ and intervening gap values $h_i(y)$ by
\[
 t\mathcal E(A_1 h_1 A_2\ldots h_{l-1} A_l).
\]
Here empty gaps give $1$, the letters use the torus shift and its first returns, and we integrate the product of the outer values over $y$. Return sums can be cut off first and then taken to the limit.
\end{prop}

\begin{proof}
For fixed cutoffs each word in the letters and arc masks is a sum of $fU^m$, with $f$ polynomial on polygonal pieces. Crossings vanish by the same domination as above. In a noncrossing block the partial trace for $m\ne0$ tends to zero in trace norm by the first coordinate count. For $m=0$ it is the average of $f$ on the first coordinate grid. This differs in normalized trace norm by $o(1)$ from sampling $\int f(x,y)\,dx$ on the second grid. Indeed away from the finitely many horizontal boundary levels we have ordinary Riemann sums on intervals, uniformly on closed subintervals avoiding those levels. The resulting functions of $y$ are piecewise polynomial, so this argument iterates through all the gaps. The same trace norm contraction as before absorbs the errors. Finally the Schatten estimates for omitted visits apply to each Wick term and give the claimed limit.
\end{proof}

For example, write $x_A$ for the limiting variables and $S$ for one arc of length $\alpha$. For $m,k>0$ the 2 means vanish and the rule gives
\[
 \kappa_2(x_{U^{-m}},x_{R^k})
 =t\,area\{(x,y):y\in S,\ s_k(x,y)=m\}.
\]
In particular $\kappa_2(x_{U^*},x_R)=t\alpha^2$, since $y$ and $x+y$ are independent uniform coordinates. Already the next visit sees the arithmetic. For $S=[0,\alpha)$ with $\alpha\leq1/3$, the first 3 second coordinates are $y_0,y_1,y_2=3y_1-y_0$ modulo one. The first and third are independent, and for $y_0,y_2\in S$ exactly one of the 3 possible middle coordinates lies in $S$. Thus $\kappa_2(x_{U^{-2}},x_R)=2t\alpha^2/3$.

\section{Finite rates and free summands}

How much freedom do we have if we change the blocks in an arbitrary way? There is one operation left untouched by every block modification. Multiplying the Gaussian matrix on the left acts by congruence on the first leg of the answer. We exploit this observation by Gaussian integration by parts.

At fixed block size the noncrossing recursion gives an operator-valued free Poisson law. For atoms of sums free over an algebra see Belinschi, Bercovici and Liu \cite{BBL}. We need an estimate for the scalar law which is uniform in the size of the blocks.

\begin{thm}\label{edge}
Let $B$ be a $d\times Mn$ matrix with independent standard complex Gaussian entries divided by $\sqrt d$, and let $A$ be any deterministic Hermitian Choi matrix of size $n^2$. Put
\[
 X=(B\otimes I_n)(I_M\otimes A)(B^*\otimes I_n),\qquad t=Mn/d.
\]
Assume that $d\to\infty$, $t\to t_0<\infty$ and that the expected normalized trace moments of $X$ converge to those of a compactly supported law $\mu$. Put $C_0=2+2\sqrt{t_0}$. For real $z$ outside the convex hull of the support and for $0<u<v$ we have
\[
 |zG_\mu(z)|\leq C_0,\qquad \mu([u,v])^2\leq C_0\,\frac{v-u}{u}\,\mu([u,\infty)).
\]
Both estimates hold for the reflected law. In particular there are no atoms off zero, and at either nonzero outer endpoint the mass within distance $\varepsilon$ is $O(\varepsilon)$.
\end{thm}

\begin{proof}
Write $H=BB^*$, $P= tr_d\otimes id$ and $H'=H+(1-t)I_d$. We claim that for any polynomial $f$, with $q(x)=xf(x)$, we have
\[
 E\big(tr((H'\otimes I_n)f(X))\big)
 =\int \frac{q(x)-q(y)}{x-y}\,d\Gamma_d(x,y),
\]
using $q'(x)$ on the diagonal. Here $\Gamma_d$ is the probability measure obtained from the spectral projections $E_x$ of $X$ by setting
\[
 \Gamma_d=E\left(\sum_{xy}tr_n\big(P(E_x)P(E_y)\big)\,\delta_{(x,y)}\right).
\]
Indeed for $P,Q\geq0$ we have $tr(PQ)=tr(P^{1/2}QP^{1/2})\geq0$, and both marginals are the expected spectral law $\mu_d$ of $X$.

To check the claim take $f(x)=x^k$. Treating the conjugate entries as constants, put
\[
 D_{ij}=\sum_\alpha B_{j\alpha}\frac{\partial}{\partial B_{i\alpha}}.
\]
We have $D_{ij}X=(e_{ij}\otimes I_n)X$. Also, integration by parts gives
$E((H_{ji}-t\delta_{ij})F)=d^{-1}E(D_{ij}F)$ for any polynomial $F$ in the entries and their conjugates. Apply this to $F= tr_n((X^k)_{ij})$, sum over $i,j$ and divide by $d$. The product rule gives
\[
 E\big(tr(((H-tI_d)\otimes I_n)X^k)\big)
 =\sum_{l=0}^{k-1}E\big(tr_n(P(X^l)P(X^{k-l}))\big).
\]
Adding $E(tr(X^k))$ supplies the term $l=k$, giving precisely the claimed divided difference.

By the convergence of moments to a compactly supported law, $\mu_d$ converges weakly to $\mu$. The marginals give tightness of $\Gamma_d$, so take a subsequential limit $\Gamma$. All polynomial integrals converge along this subsequence by the bounds on higher moments of the marginals. Moreover, for every bounded continuous real $h$,
\[
 \int h(x)h(y)\,d\Gamma_d(x,y)
 =E\big(tr_n(P(h(X))^2)\big)\geq\left(\int h\,d\mu_d\right)^2.
\]
Passing to the limit and approximating the indicator of a closed interval $I$ by bounded continuous functions gives $\Gamma(I\times I)\geq\mu(I)^2$.

Now bound the left hand side of our claim by H\"older's inequality, with $p$ even and $1/p+1/r=1$. The bound is
\[
 \big(E(tr_d(|H'|^p))\big)^{1/p}
 \left(\int |f|^r\,d\mu_d\right)^{1/r}.
\]
By the ordinary Marchenko-Pastur theorem \cite{mp}, the limiting law of $H$ has continuous part supported on $[(1-\sqrt{t_0})^2,(1+\sqrt{t_0})^2]$ and an atom at zero only if $t_0<1$. This includes the limit $\delta_0$ when $t_0=0$. Thus the limiting law of $H'$ is supported in $[-C_0,C_0]$. Letting first $d$ and then $p$ tend to infinity gives
\[
 \left|\int \frac{q(x)-q(y)}{x-y}\,d\Gamma(x,y)\right|
 \leq C_0\int |f|\,d\mu .
\]
This holds too for $C^1$ functions $f$, by approximating $f$ and $f'$ simultaneously by a polynomial and its derivative on a compact interval containing the support.

Take $0<\delta<u$. Choose $q$ vanishing on $(-\infty,u-\delta]$, with $0\leq q'\leq1$, $q'=1$ on $[u,v]$ and $q'=0$ beyond $v+\delta$, taking the derivative continuous. Then $f(x)=q(x)/x$, extended by zero near zero, is admissible. The divided difference is $\geq0$ everywhere and equal to $1$ on $[u,v]^2$. Hence
\[
 \mu([u,v])^2\leq\Gamma([u,v]^2)
 \leq C_0\,\frac{v-u+2\delta}{u-\delta}\,\mu([u-\delta,\infty)).
\]
Let $\delta\to0$, and replace $A$ by $-A$ for reflection. This rules out atoms off zero. For a positive upper endpoint $v$, take $u=v-\varepsilon$ and cancel one factor of the mass. A negative lower endpoint follows by reflection.

For the other 2 possibilities we use the same bound on divided differences. Indeed, writing $G(z)=\int(z-x)^{-1}d\mu(x)$, take $f(x)=1/(z-x)$ for real $z$ outside the convex hull of the support. The divided difference is $zf(x)f(y)$. The preceding inequalities give
\[
 |z|\,G(z)^2\leq C_0|G(z)|,\qquad |zG(z)|\leq C_0.
\]
At either nonzero outer endpoint this bounds the integral of the reciprocal distance to the endpoint, by monotone convergence. This gives the asserted mass bound as well.
\end{proof}

The arcsine is a first application.

\begin{cor}\label{arctranslate}
If scalar translates of $X$ converge in moments to a nondegenerate arcsine law, then $t\to\infty$.
\end{cor}

\begin{proof}
If the rates do not tend to infinity, pass to a subsequence with a finite limiting rate. Along it the translations must stay bounded. Indeed the Gaussian pairings of order 2 give, for $t>0$,
\[
 E(tr(X^2))-E(tr(X))^2
 \geq t\,tr(A^2)\geq\frac{E(tr(X))^2}{t},
 \qquad E(tr(X))=t\,tr\,A.
\]
The variance is unchanged by translation, so the untranslated means stay bounded as well. Pass to a subsequence on which the translations converge. The untranslated limit would be an arcsine law, with mass of order $\sqrt{\varepsilon}$ at both ends. At least one of the endpoints is nonzero.
\end{proof}

\subsection*{Mixtures at finite rate}

The arcsine law comes from 2 free signs. What happens with 3? The density now vanishes at both ends, so the preceding obstruction disappears. On the other hand our coin construction uses 2 different translations of Marchenko-Pastur laws. We will obtain the sum of 3 signs without any translation at all.

Here is the observation which makes this possible. A positive multiple of a free Poisson variable of rate at least one has density proportional to
\[
             \frac{\sqrt{(x-l)(h-x)}}{x},\qquad l<x<h.
\]
We can prescribe any interval $0\leq l<h$. Indeed the multiplier $u$ and the rate $\lambda$ are
\[
 u=\frac{(\sqrt h-\sqrt l)^2}{4},\qquad
 \lambda=\left(\frac{\sqrt h+\sqrt l}{\sqrt h-\sqrt l}\right)^2.
\]
The normalizing factor is $1/(2\pi u)$. Thus we can vary the interval in a bounded region, and keep the rates bounded, provided we keep its length bounded below.

Write $K_{uv}(x)=\sqrt{(x-u)_+(v-x)_+}$. We first explain how to absorb a small distortion of a semicircle by moving one endpoint. The important point is that we never have to cut the interval by more than half.

\begin{lem}\label{shortlocal}
For a smooth function $R$ on $[0,1]$ put
\[
 N(R)=\|R\|_\infty+\int_0^1\big(|R'|+|R''|+x(1-x)|R'''|\big)\,dx .
\]
If $N(R-1)$ is sufficiently small, $K_{0,1}R$ is a positive mixture of $K_{u1}$ with $u\leq1/2$ and $K_{0v}$ with $v\geq1/2$. The mixing measure can be chosen to depend measurably on $R$.
\end{lem}

\begin{proof}
Put $x=F(s)=e^s/(1+e^s)$ and $K(s)=\sqrt{(1-e^{-s})_+}$. The reason for this choice is that moving an endpoint becomes a translation. For $y=F(v)$ we have
\[
 K_{0,1}(x)K(s-v)=\frac{K_{y1}(x)}{\sqrt{1-y}},\qquad
 K_{0,1}(x)K(v-s)=\frac{K_{0y}(x)}{\sqrt y}.
\]
Thus we want to write $H(s)=R(F(s))$ as a positive combination of $K(s-v)$ for $v<0$ and $K(v-s)$ for $v>0$.

Let $\check f(s)=f(-s)$ and use ordinary convolution on the line. The key is the following elementary pair of kernels, both zero for $s<0$,
\[
 k(s)=K'(s)=\frac{e^{-s}}{2\sqrt{1-e^{-s}}},\qquad
 p(s)=\frac{2e^{-3s/2}}{\pi\sqrt{1-e^{-s}}}.
\]
Indeed, putting $y=e^{-u}$ in the convolution at $s>0$ gives
\[
 (k*p)(s)=\frac{e^{-s}}{\pi}
       \int_{e^{-s}}^1\frac{dy}{\sqrt{(y-e^{-s})(1-y)}}=e^{-s}.
\]
Let $J$ be the distribution function of the difference of 2 independent variables with distribution function $K$. Thus $J'=k*\check k$ and $J'*p*\check p=e^{-|s|}/2$. Put
\[
            h=H'-H''',\qquad f=p*\check p*h.
\]
We have $J'*f=H'$ by 2 integrations by parts against $e^{-|s|}/2$ on the 2 half-lines. Consequently $H=R(0)+J*f$.

We record the size of the correction. With $x=F(s)$, differentiation gives
\[
 h(s)=x^2(1-x)^2
 \big(6R'(x)-3(1-2x)R''(x)-x(1-x)R'''(x)\big).
\]
Since $ds=dx/(x(1-x))$, we get $\int e^{|s|}|h(s)|\,ds\leq6N(R-1)$. In particular $\|f\|_1$ is small. Moreover both $k*p*\check p$ and its reflection are bounded by $Ce^{-|s|}$. Indeed $k*p$ is the one-sided exponential, and $p$ is integrable with $p(u)=O(e^{-3u/2})$ for $u\geq1$. Hence
\[
               ((k+\check k)*|f|)(s)\leq C N(R-1)e^{-|s|}.
\]

To finish, put $c=R(0)+\int_0^\infty f(w)\,dw$. We have
\[
\begin{aligned}
 H(s)&=cJ(s)+\int_{-\infty}^0 J(s-w)f(w)\,dw\\
 &\quad+c(1-J(s))-\int_0^\infty(1-J(s-w))f(w)\,dw .
\end{aligned}
\]
Use $J=K*\check k$ in the first line and $1-J=\check K*k$ in the second. The coefficients of $K(s-v)$ for $v<0$ and $K(v-s)$ for $v>0$ are respectively
\[
 c k(-v)+\int_v^0 k(w-v)f(w)\,dw,\qquad
 c k(v)-\int_0^v k(v-w)f(w)\,dw.
\]
Both coefficients are $\geq0$ by the preceding estimate, since $c$ is close to one and $k(|v|)\geq e^{-|v|}/2$. All formulas are given by integrals, giving the asserted measurability.
\end{proof}

We can now remove the smallness assumption. The extra exponent at the left endpoint will allow us to split a density at zero. The proof first gives a positive mixture which is only approximately right. We then correct every interval in this mixture by the same small factor.

\begin{thm}\label{regmixture}
For $g$ smooth and strictly positive on $[0,1]$ and $\alpha\in\{1/2,1\}$ there is a finite positive measure $\lambda$ such that
\[
 x^\alpha\sqrt{1-x}\,g(x)=\int K_{uv}(x)\,d\lambda(u,v).
\]
The intervals lie in $[0,1]$ and their lengths are bounded below by a positive constant.
\end{thm}

\begin{proof}
We first approximate the required function by a positive mixture of intervals of unrestricted lengths. Write $w(x)=x^\alpha\sqrt{1-x}$. Approximate $g$ in $C^3$ by a Bernstein polynomial $P$, a positive combination of $x^i(1-x)^j$. The derivative convergence follows by writing derivatives as Bernstein sums of scaled forward differences. For each term, put $\gamma=i+\alpha-1/2$. If $\gamma>0$, then
\[
 \int_0^x\sqrt{x-u}\,u^{\gamma-1}\,du
       =x^{i+\alpha}\int_0^1\sqrt{1-z}\,z^{\gamma-1}\,dz.
\]
For $\gamma=0$ use the unit mass at $0$. Do the same at the other end with exponent $j$ in place of $\gamma$, using the unit mass at $1$ when $j=0$. Multiplying gives the positive interval representation of $wP$.

Now remove short intervals by multiplying the measure by $1-\theta((v-u)/\delta)$, where $\theta$ is smooth, between zero and one, equal to one up to $1/2$ and zero from $1$ onwards. Write the discarded contribution as $wE_\delta$. We claim that $N(E_\delta)\to0$ for fixed $P$.

Here are the estimates at the left endpoint. For $0\leq x\leq 1/2$ and $\delta<1/4$ only $j>0$ contributes. For $\gamma>0$, putting $u=xz$, $v=x+s$, we obtain, up to a constant,
\[
 E_\delta(x)=\frac{x^i}{\sqrt{1-x}}\int_0^1\!\sqrt{1-z}\,z^{\gamma-1}
 \int_0^\delta\!\sqrt s(1-x-s)^{j-1}
 \theta\left(\frac{x(1-z)+s}{\delta}\right)ds\,dz .
\]
For $\gamma=0$ omit the outer integral and put $z=0$. Thus for $x\leq2\delta$ the derivative of order $k\leq3$ is $O(\delta^{3/2-k})$. For $2\delta\leq x\leq1/2$ the endpoint mass gives zero. Using $u=x-r$, $v=x+s$ instead, the 2 square roots integrate to $O(\delta^3)$ over $r+s\leq\delta$, and the remaining factor is proportional to
\[
 \frac{(x-r)^{\gamma-1}(1-x-s)^{j-1}}{x^\alpha\sqrt{1-x}}.
\]
Its derivative of order $k$ is $O(x^{-3/2-k})$, since $x-r\geq x/2$. The same bounds hold at the right endpoint by reflection, interchanging the 2 endpoint exponents. Integration gives $N(E_\delta)=O(\sqrt\delta)$.

We are left with $wQ$, where $Q=P-E_\delta$ can be made arbitrarily close to $g$ in $N$. Hence $R=g/Q$ is arbitrarily close to one in $N$. Indeed $Q$ is bounded below, and $\|Q'\|_\infty\leq\|Q'\|_1+\|Q''\|_1$, so the assertion follows by differentiating the quotient.

Finally the smallness of $N(R-1)$ is preserved on every subinterval after rescaling to $[0,1]$. For the third derivative use $(x-u)(v-x)\leq x(1-x)$, and for the others this follows directly by substitution. Multiply each remaining $K_{uv}$ by $R$ and apply Lemma \ref{shortlocal} on $[u,v]$. This corrects the approximation exactly, while keeping all lengths at least $\delta/4$. The new measure is finite since on the unit interval the factors from the 2 changes of endpoint are at most $\sqrt 2$ and the coefficient integrals are uniformly bounded. A linear change of variable gives the same assertion on any compact interval.
\end{proof}

We can now prove the finite rate assertions of Theorem F from the introduction. By a translate we mean a shift by a scalar, common to all the output blocks.

\begin{thm}\label{finiteclass}
For $a\in\mathbb R$, $b\geq-1$, put
\[
             D_\pm=1+2b\pm |a|\sqrt{1+b}.
\]
The law $\nu_{ab}$ occurs at finite rate precisely when $D_->0$. Some translate of $\nu_{ab}$ occurs at finite rate precisely when $D_+>0$. In both cases one Wishart column suffices.
\end{thm}

\begin{proof}
Call an atom or an endpoint where the density blows up an exceptional point. We first count these points. For $b>-1$ put $s=\sqrt{1+b}$ and $L=a-2s$, $H=a+2s$. With $w=G_{SC(a,s^2)}(z)$ we have
\[
 z=a+1/w+s^2w,\qquad
 G_{\nu_{ab}}(z)=\frac{1}{z-w}=\frac{w}{1+aw+bw^2}.
\]
On the 2 exterior intervals the parameter $w$ runs through $(-1/s,0)$ and $(0,1/s)$. Thus each root of $1+aw+bw^2$ in these intervals gives an atom at $z=w$. On $(L,H)$ the density, by taking the imaginary part, is
\[
        f(x)=\frac{\sqrt{(x-L)(H-x)}}{2\pi(1+ax+bx^2)}.
\]
At either endpoint the density vanishes as a square root unless $w=\pm1/s$ is a root, in which case $z=w$ there and the density diverges as an inverse square root. Indeed at such an endpoint $e$ we have $|w-e|$ of order $\sqrt{|z-e|}$, so that $|z-w|$ has the same order. These formulas account for the whole law by Stieltjes inversion.

Consequently the exceptional points are all nonzero. Their number is the number of roots in $[-1/s,1/s]$. For $b<0$ the 2 roots have opposite signs. For $b>0$ the product $1/b>1/s^2$ rules out 2 roots in the interval. Thus a singular endpoint is always an outer endpoint of the full support, even if there is an atom on the other side. Since the polynomial equals $1$ at zero and takes the values $D_\pm/s^2$ at the 2 ends in some order, there are no exceptional points precisely when $D_->0$, and at most one precisely when $D_+>0$. For $b=-1$ we have 2 nonzero atoms and both tests fail. The necessity now follows from Theorem \ref{edge} and its exterior estimate $|zG(z)|\leq C_0$. Indeed only zero can be exceptional at finite rate, and a translation can move at most one point to zero. Even varying translations stay bounded by the argument of Corollary \ref{arctranslate}, so that one can first pass to a subsequence.

For sufficiency let us explain how to use the interval representation in Theorem \ref{regmixture}, rescaled by an affine change of variable. On a positive interval $[l,h]$, allowing $l=0$, apply it to $xf(x)$ whenever it has the required form. Dividing by $x$ gives a positive mixture of Marchenko-Pastur laws, by the formula at the start of this section. Write $c$ for the multiplier and $r$ for the rate. The mixing weights acquire the factor $2\pi c$ and the rates stay bounded because $v-u$ is bounded below.

If there are no exceptional points, $L<0<H$ by centering. On $[0,H]$ the function $xf(x)$ is $x\sqrt{H-x}$ times a smooth strictly positive function. Thus we use exponent $1$, and do the same after reflecting the negative half. If there is a single exceptional point, move it to zero and reflect if necessary. For an atom we are left with an ordinary square root density on $[l,h]$, $l>0$, so $xf(x)$ works with exponent $1/2$. For a singular endpoint the factor $x$ converts $x^{-1/2}$ into $x^{1/2}$, giving the same exponent with $l=0$.

In all cases we obtain an ordinary probability mixture of $c\pi_r$ with bounded parameters, allowing negative $c$ for reflection and $c=0$ for an atom at zero. Choose $T$ larger than all the rates, take $M=1$, $n=\lceil Td\rceil$, and approximate the mixing probability weakly by equal weights on $n$ pairs $(c_j,r_j)$ in its compact support. Set
\[
 \varphi(C)_{jj}=c_j\sum_{i=1}^{\lfloor d r_j\rfloor} C_{ii},\qquad
 \varphi(C)_{jk}=0\quad(j\ne k).
\]
The output is a direct sum of scaled Wishart matrices. The ordinary Marchenko-Pastur moment calculation \cite{mp} is uniform on the compact parameter set by the finite Wick formula. Averaging proves the result.
\end{proof}

For the sum of $q$ free signs we have $a=0$, $b=-1/q$ after normalization. Both tests read $1-2/q>0$. Thus the Bernoulli and arcsine laws require unbounded rate, whereas the Kesten law of the $3$-regular tree already occurs at finite rate.

Here are some examples at mean zero and variance one.
\[
 \begin{array}{|l|c|c|l|}\hline
 \text{law}&\text{as given}&\text{up to translation}&\text{exceptional points}\\ \hline
 \text{semicircle}&\text{yes}&\text{yes}&\text{none}\\ \hline
 \text{Kesten, }q=3&\text{yes}&\text{yes}&\text{none}\\ \hline
 \pi_1-1&\text{no}&\text{yes}&-1\text{, singular edge}\\ \hline
 2\pi_{1/4}-1/2&\text{no}&\text{yes}&-1/2\text{, atom}\\ \hline
 \text{arcsine}&\text{no}&\text{no}&\pm\sqrt2\text{, singular edges}\\ \hline
 \text{fair sign}&\text{no}&\text{no}&\pm1\text{, atoms}\\ \hline
 \end{array}
\]

We can even see the rate going to infinity as we approach the arcsine. Allow a real parameter $q>2$ and let $\mu_q$ be the dilation of $\nu_{0,-1/q}$ by $\sqrt q$. At the right endpoint $e=2\sqrt{q-1}$ its Cauchy transform has the value
\[
 G_{\mu_q}(e)=\frac{1}{e-q/\sqrt{q-1}}=\frac{\sqrt{q-1}}{q-2}
\]
by the Jacobi fraction. The opposite value occurs at $-e$. After any translation at least one of the endpoints has absolute value at least $e$. Thus the exterior estimate of Theorem \ref{edge} forces
\[
 2+2\sqrt{t_0}\geq\frac{2(q-1)}{q-2},\qquad
 t_0\geq\frac{1}{(q-2)^2}.
\]
For the tree of degree 3 this only gives $t_0\geq1$. We can do much better for the particular construction of Theorem \ref{finiteclass}. How large must the rates of the Marchenko-Pastur laws be in that mixture?

\begin{prop}\label{mixrate}
Suppose $\mu_q$, with $q>2$, is an ordinary probability mixture of the laws of $c\pi_r$ with real $c$ and $r\leq T<\infty$. Then, with $s=\sqrt T$,
\[
            \frac{4(q-1)}{q-2}
            < (1+s)(1+\sqrt{1+s^2}-s).
\]
In particular $T>41.28$ for the sum of $3$ free signs.
\end{prop}

\begin{proof}
Almost every component has support in $[-e,e]$ and no atom at zero. Thus $r\geq1$ and $0<|c|\leq e/(1+\sqrt r)^2$. Test the mixture against $e^2/(e^2-x^2)$. The function increases with $|x|$, so for each $r$ its largest integral is obtained at the largest allowed $|c|$.

Put $u=\sqrt r$, $h=(1+u)^2$ and let $G$ be the Cauchy transform of $\pi_r$. The integral at this scale is
\[
 \frac12\big(hG(h)-hG(-h)\big)
       =\frac{1+u}2(1+\sqrt{1+u^2}-u).
\]
Indeed $y=zG(z)$ satisfies $y^2-(z+1-r)y+z=0$, giving $hG(h)=1+u$ and $-hG(-h)=(1+u)(\sqrt{1+u^2}-u)$. The answer increases strictly for $u\geq1$, as is seen by differentiating. For $\mu_q$ the integral is $eG_{\mu_q}(e)$ by symmetry. Comparing gives the claimed inequality, initially with equality allowed.

Equality would require $r=T$ and $|c|=e/(1+s)^2$ almost surely. We must have $s>1$ by the inequality. The mixture would then have a gap around zero, whereas $\mu_q$ has positive density there. For $q=3$ the right hand side is still less than $8$ at $s^2=41.28$, by squaring. It reaches $8$ at $s^2\simeq41.28890$.
\end{proof}

It would be interesting to find the least rate for arbitrary block modifications, even for this tree. The last estimate concerns only the mixture construction.

\subsection*{Taking out a semicircle}

What does the finite rate inequality have to do with free addition? We use a semicircular summand in the sense of free addition, as in Biane \cite{bianeheat}. We can now prove the remaining assertion of Theorem F from the introduction.

\begin{thm}\label{catregular}
A centered free Meixner law $\nu_{ab}$ of variance one has a decomposition
\[
             \nu_{ab}=\rho\boxplus SC(0,v)
\]
for a compactly supported probability measure $\rho$ and some $v>0$ if and only if
\[
                      1+2b>|a|\sqrt{1+b}.
\]
Thus this happens precisely for the laws obtained at finite rate without translation. All these laws occur with positive random variance by using only functions of the cat in Theorem \ref{catheat}.
\end{thm}

\begin{proof}
If such a decomposition exists, put $G=G_{\nu_{ab}}$. Addition of $R$-transforms gives $G(z)=G_\rho(z-vG(z))$ first near infinity and then throughout the upper half-plane by analytic continuation. Therefore
\[
                |G(z)|\leq \frac1{Im\, z+v|Im\, G(z)|}.
\]
In particular $|Im\, G|\leq1/\sqrt v$. There can be neither an atom nor an unbounded density. By the endpoint computation in Theorem \ref{finiteclass} we get the strict inequality.

Conversely put $r=1+b$, necessarily positive. If $y=R_{\nu_{ab}}(w)$, the free cumulant equation gives
\[
 w=w(y)=\frac{y}{1+ay+by^2},\qquad
 P(y)=\frac1w+y-vw=\frac1y+a+ry-vw(y).
\]
We seek a Cauchy transform $w(y(z))$ with $P(y(z))=z$. By the root test in Theorem \ref{finiteclass} there is no real zero of the denominator on $[-1/\sqrt r,1/\sqrt r]$. Nonreal zeros, when present, have modulus $1/\sqrt b>1/\sqrt r$. Choose $R>1/\sqrt r$ so close to $1/\sqrt r$ that the denominator stays nonzero on the closed disk and $bR^2<1$. In the lower half of this disk $w(y)$ has negative imaginary part, since
\[
 Im\, w(y)=\frac{(1-b|y|^2)Im\, y}{|1+ay+by^2|^2}.
\]
On the lower semicircle of radius $R$, $Im\, P(y)\leq0$ for all sufficiently small $v>0$, since $r-1/R^2>0$. On the real diameter $P$ is real away from zero. Thus for $Im\, z>0$ the function $y(P(y)-z)$ has no boundary zeros. Its number of zeros in the lower half-disk is constant, and equals one for $z$ high on the imaginary axis by Rouch\'e's theorem on the full circle and the root $y\sim1/z$. Hence this root is simple and analytic throughout the upper half-plane.

It follows that $w(y(z))$ is the Cauchy transform of a probability law $\rho$, by the half-plane characterization and the normalization at infinity. Its real Laurent expansion near infinity gives compact support by Stieltjes inversion. By construction $R_\rho(w)=R_{\nu_{ab}}(w)-vw$, as claimed.
\end{proof}

We can go further and compute exactly how much semicircle we can take out. This is the variance available from a freely added semicircle. The random part of a general block modification need not be such a summand.

\begin{thm}\label{heatmax}
Let $Q(y)=1+ay+by^2$, $r=1+b$. Except for the standard semicircle itself, let $R_0$ be the least modulus of a zero of $Q$. The largest variance of a semicircular summand of $\nu_{ab}$ is
\[
 \boxed{\quad v_*=\max_{0<R<R_0}
       \frac{(r-R^{-2})_+}{1-bR^2}\min_{|y|=R}|Q(y)|^2.\quad}
\]
For the standard semicircle $v_*=1$.
\end{thm}

\begin{proof}
The semicircle case follows by adding variances. Otherwise $bR^2<1$ on the indicated interval by the product of the roots when $b>0$. The expression vanishes near zero and tends to zero as $R\to R_0$, even if the denominator tends to zero, since the minimum vanishes at least quadratically. When $v_*>0$ the preceding disk argument works with a maximizing radius for all $0<v\leq v_*$, by the formula for $Im\, w$.

For necessity reflect the law so that $a\leq0$. On $y=Re^{-i\theta}$, $0\leq\theta\leq\pi$, we have
\[
 |Q(y)|^2=(1-bR^2)^2+a^2R^2+
   2aR(1+bR^2)\cos\theta+4bR^2\cos^2\theta .
\]
When $b\leq0$, we may take $\theta=0$ at the minimum since $1+bR^2>0$ for $R<R_0$. When $b>0$ take
\[
             \cos\theta=\min\left(1,\frac{|a|(1+bR^2)}{4bR}\right).
\]
In particular for $a^2\geq4b$ the minimizing point is again $R$.

Suppose $v>v_*$. In the real minimum case $P'(R)<0$ on $(0,R_0)$, since
\[
             P'(R)=r-R^{-2}-v(1-bR^2)/Q(R)^2 .
\]
Hence $P$ takes this interval from $+\infty$ to $-\infty$ with a real analytic inverse. A proposed $G_\rho$ agrees with $w\circ P^{-1}$ near positive infinity. By continuation through overlapping neighborhoods of the real line it extends with real values across every real point, impossible by Stieltjes inversion.

In the remaining case $b>0$, $a^2<4b$, we have $R_0=1/\sqrt b$. The minimizing points form a continuous path to the pole in the lower half-plane. Along this path we have the strict inequality
\[
               r-R^{-2}-v\frac{1-bR^2}{|Q(y)|^2}<0 .
\]
Consequently $Im\, P(y)>0$ on the nonreal part of the path. Any initial real part can be displaced slightly downwards while keeping the strict inequality. Indeed one can start at any sufficiently small positive radius and use continuity on the compact segment up to a point where the path is already nonreal. The identity
\[
                          G_\rho(P(y))=w(y)
\]
holds near the start by inversion at infinity, hence throughout this path by analytic continuation. At the minimizing point near $R_0$ the squared modulus is $(1-bR^2)^2(1-a^2/(4b))$. Thus $Im\, w(y)\to-\infty$ and $Im\, P(y)\to+\infty$. This contradicts $|G_\rho(z)|\leq1/Im\, z$.
\end{proof}

For $a=0$, $b>0$ the quantity to maximize is $(1+b-R^{-2})(1-bR^2)$ on the positive range. This gives
\[
                       v_*=(\sqrt{1+b}-\sqrt b)^2.
\]
On the other side take $a=0$, $b=-1/q$ with $q>2$. Substituting $x=R^2/q$ gives
\[
             v_*=\max_{1/(q-1)<x<1}
                \frac{(q-1-1/x)(1-x)^2}{q(1+x)} .
\]
For $3$ signs we get $v_*\simeq0.01155$. The variance $2/3$ obtained with returns is about $58$ times as large. Thus there are 3 ways to get the law of the normalized sum. At finite rate we can mix Marchenko-Pastur laws. At high rate we can use powers of the cat alone to obtain a semicircular summand. With returns to 2 strips we can put the full $2/3$ into the random part.

\subsection*{The largest freely infinitely divisible summand}

For the free binomial laws there is a stronger question. Instead of taking out a semicircle, allow an \emph{arbitrary} freely infinitely divisible summand. It might for instance have many different jumps. The answer turns out to need only one.

Recall the distinction with the free divisibility indicator in Theorem \ref{indicator}. There we remove a semicircle from the law obtained by deleting the first Jacobi row and column. Here we remove a free summand from the original law itself. For the evolution under deletion of the first row and column see Anshelevich \cite{ans}.

\begin{thm}\label{jumpmax}
Let $-1\leq b<0$, $h=-b$, $r=1-h$. Among all decompositions
\[
             \nu_{ab}=\rho\boxplus\mu
\]
with $\rho,\mu$ compactly supported and $\mu$ freely infinitely divisible, the largest possible variance of $\mu$ is
\[
 V_b=\max_{0<R<1/\sqrt h}
           \frac{(r-R^{-2})_+(1-hR^2)^2}{1+hR^2}.
\]
It is positive exactly when $b>-1/2$. When positive, the maximizing centered summand is unique, with $R$-transform $V_b w/(1-aw)$. Thus it is a centered free Poisson variable of jump $a$ if $a\ne0$, and a semicircle if $a=0$.
\end{thm}

\begin{proof}
For sufficiency suppose $V_b>0$. Use the construction in Theorem \ref{catregular} with $w(y)=y/(1+ay-hy^2)$, but subtract the proposed $R$-transform instead of $vw$. This gives
\[
          P(y)=1/y+a+ry-\frac{vy}{1-hy^2}.
\]
The lower half-disk argument applies up to $v=V_b$, since the minimum modulus of $1-hy^2$ on the circle is $1-hR^2$. The original $w(y)$ maps the open lower half-plane into itself. Its poles are real, and the analytic root stays strictly below the diameter. This proves existence. Variance zero is always possible.

For the converse center the 2 summands by opposite translations. Let $\sigma$ be the finite positive measure of free cumulants of $\mu$, of mass $v>0$. Thus $R_\mu(w)=G_\sigma(1/w)$. After reflection we can assume the mean of $\sigma/v$ is at least $a$. Write
\[
 L(y)=1/y+a-hy,\qquad P(y)=L(y)+y-G_\sigma(L(y)).
\]
For $Im\, y<0$ we have $Im\, L(y)>0$. Near zero in the lower half-plane we have
\[
              \frac{1}{G_\rho(P(y))}=L(y)
\]
by addition of $R$-transforms. Hence this holds on the component of $Im\, P>0$ in the lower half-plane adjoining zero. Put
\[
 J(y)=\int\frac{d\sigma(x)}{|L(y)-x|^2},\qquad
 B(y)=|y|^{-2}-r+(|y|^{-2}+h)J(y).
\]
Then $Im\, P(y)=(-Im\, y)B(y)$. On our component, Cauchy-Schwarz gives
$Im(1/G_\rho(P(y)))\geq Im\, P(y)$. Consequently
\[
                  (|y|^{-2}+h)J(y)\leq1 .
\]

Let $s=\max supp\,\sigma$ and take $R_s>0$ with $L(R_s)=s$. We claim that $B(R)\leq0$ somewhere on $(0,R_s]$, using the same integral on the real axis with infinity allowed. Otherwise $B$ is strictly positive on this interval. By lower semicontinuity and positivity near zero, the component above contains a thin lower strip along the interval and a lower half-neighborhood of $R_s$. Indeed every compact subinterval admits such a strip by a finite covering. Thus $J$ is bounded there. Passing to the real axis by Fatou and using $L'(R_s)<0$ gives
\[
              \int |u-x|^{-2}\,d\sigma(x)\leq C
\]
for all real $u$ in an open interval about $s$. Integration in $u$ and Tonelli's theorem contradict $s\in supp\,\sigma$.

At the point $R$ given by the claim, $L(R)\geq s\geq a$. Equality $L(R)=a$ would force $\sigma=v\delta_a$ and $J(R)=\infty$, which is impossible. Hence $R<1/\sqrt h$. Jensen's inequality now gives
\[
 \frac{v}{(L(R)-a)^2}\leq J(R)\leq\frac{r-R^{-2}}{R^{-2}+h}.
\]
This is precisely the desired bound after multiplication by $(L(R)-a)^2$. Equality requires both that the mean be $a$ and that the strictly convex function $x\to(L(R)-x)^{-2}$ give equality in Jensen. Thus $\sigma=v\delta_a$. Finally the interval $1/\sqrt r<R<1/\sqrt h$ is nonempty exactly when $b>-1/2$.
\end{proof}

There is a direct explanation for the absence of $a$ in $V_b$. Denote the residual law after subtracting the centered jump of variance $v$ and size $a$ by $\rho_a$, including the semicircle at $a=0$. In the proof we have $P_a(y)=P_0(y)+a$ and $1/w_a(y)=1/w_0(y)+a$. Thus, writing $F=1/G$,
\[
                 F_{\rho_a}(z)=F_{\rho_0}(z-a)+a .
\]
This simply adds $a$ to every diagonal entry of the Jacobi matrix except the first, by the Schur complement. It is reversible, so the residual law exists for exactly the same values of $v$. The same operation takes $\nu_{0b}$ to $\nu_{ab}$ and the semicircle of variance $v$ to the centered free Poisson law of jump $a$ and variance $v$.

Theorem \ref{catpulse} realizes this optimal free decomposition on the same Wishart column, using only functions of $U_C$. The optimum is independent of the skewness parameter $a$. It concerns a freely independent summand. In contrast, the ordinary coin need not be free from the conditional fluctuations. For $b=-1/q$ with $q>2$ it allows the larger random variance $1-1/q$. For the arcsine the distinction is even sharper. No nonconstant freely infinitely divisible summand is possible, whereas the coin puts $1/2$ of the variance into the random part.

For a numerical comparison with the coin we can evaluate the maximum without a search over radii.

\begin{cor}\label{rootmax}
For $-1/2<b<0$, the largest variance of a freely infinitely divisible summand of $\nu_{ab}$ is
\[
             V_b=y^3,\qquad 3y-y^3=2(1+2b),\qquad 0<y<1 .
\]
Equivalently we have $V_b=8\sin^3\big(\frac13\arcsin(1+2b)\big)$.
\end{cor}

\begin{proof}
Write $c=1+2b$, and put $x=-bR^2$, $t=(1-x)/(1+x)$ in Theorem \ref{jumpmax}. On the interval giving positive values the expression becomes
\[
              \frac{2t^2(c-t)}{1-t^2},\qquad 0<t<c .
\]
Its derivative is $2t(2c-3t+t^3)/(1-t^2)^2$. Now $3t-t^3$ increases strictly from $0$ to $2$ on $[0,1]$, and $3c-c^3>2c$. Thus the maximizing point $y$ is unique and substitution of $2c=3y-y^3$ gives $y^3$. Finally put $y=2\sin\theta$ with $0<\theta<\pi/6$ and use $3y-y^3=2\sin(3\theta)$.
\end{proof}

\section{Spectral projections of the cat}

What do the 2 colors really do in the construction of the arcsine law? We can get the law without them by Theorem \ref{catheat}. But then the variance comes entirely from the mean. Could another coloring of the spectral circle do better?

Our aim here is to rule this out at the powers of 3. We also obtain a result for high powers of the cat over arbitrary moduli. The 2 results have a common explanation. The 2 ends of the interval require opposite signs, while a spectral projection of the cat can be seen from many different output coordinates.

\subsection*{Where the variance can go}

Return to $n=3^k$, $Q=4n/3$ and $U=U_C$ as in Section 7. We use $E_1=tr\otimes id$, with normalized trace. The argument will work at every rate, with one column throughout.

The program \texttt{digitcheck.py} checks the phase and return counts below at small sizes. We record a feature of the cat which holds without any regularity assumption on the weights. Every spectral projection, even one corresponding to a single point on the circle, has a partial trace bounded below on every output sector. We begin with a norm estimate, followed by the sharp operator inequality.

\begin{lem}\label{catlower}
Let $n=3^k$ and $F=f(U)\geq0$. Write $E_1(F)=S+H$, keeping in $S$ the Fourier powers with exponent divisible by $4$. Then
\[
 \|E_1(F)\|_p\leq C_p\,tr\,F,\qquad
 S\geq \tfrac12(tr\,F)I,\qquad
 \|H\|_2\leq C\sqrt{k/n}\,tr\,F
\]
for every fixed $1\leq p<\infty$.
\end{lem}

\begin{proof}
It suffices by positivity and linearity to treat $F=Q\Pi_z$, with $\Pi_z$ the spectral projection at a $Q$-th root $z$. By Lemma \ref{catgrid} we have $8/9\leq tr\,F\leq4/3$. With the notation of Proposition \ref{catflat} write
\[
 E_1(F)=\frac1n\sum_{j=0}^{Q-1}z^{-j}P_j=S+H,
 \qquad S=\frac1n\sum_{m=0}^{q-1}z^{-4m}P_{4m}.
\]
Before taking the partial trace the sum for $S$ is $q$ times the spectral projection of $U^4$ at $z^4$. It preserves each residue of the second coordinate $y$ modulo 3. On such a residue keep only the first coordinates $x$ with $2x+y\ne0$ modulo 3. This discards positive compressions. For $0<m<q$ the first coordinate never returns on the retained part, by the formula for $C^{4m}-I$ in Lemma \ref{catgrid}. Thus only the identity contributes there, giving $S\geq(2/3)I$.

To estimate $H$ first take the classes $j=1,2$ modulo 4. In either class $a-1$ is a unit and $P_j=L_\alpha$ with $\alpha=(1-e)/(a-1)$, allowing noninvertible multipliers. The slope determines $C^j$ modulo every $3^r$ dividing $n$. Indeed
\[
 (a-1)(1+3\alpha+\alpha^2)=1-\alpha,\qquad
 b=(1+\alpha)(a-1),
\]
and the parenthesis on the left is a unit. Thus within one class the Gram entries are
\[
 tr(P_j^*P_l)=\frac{\gcd(n,\alpha_j-\alpha_l)}n
             =\frac{\gcd(q,(j-l)/4)}q,
\]
by the period modulo $3^r$. Their row sums are $O(k)$, so after division by $n$ each class contributes $O(\sqrt{k/n})$ in $2$-norm. The remaining class follows by adjoints. The operator norms of these sums are bounded too. For the class $2$ the matrices are permutations and for the class $1$ we use
$\sum_{m=0}^{q-1}\sqrt{3\gcd(q,m)}=O(n)$.

Finally split $S-I$ according to $h=\gcd(q,m)<q$. Each piece has norm at most one since $P_{4m}=3hL_{\alpha_m}$ and there are at most $q/h$ terms. Its squared $2$-norm is $O((h/q)(1+\log(q/h)))$ by the Gram estimate of Proposition \ref{catflat}. Interpolating with the operator norm gives a summable bound over $q/h=3,9,\ldots,q$ for every fixed $p\geq2$. This gives the first assertion as well.
\end{proof}

Is the error $H$ really needed? A small normalized $2$-norm would still allow an exceptional direction. We show that there is no such direction, by using the units modulo $n$.

\begin{thm}\label{sharpcat}
For $n=3^k$, $k\geq6$, and every $F=f(U)\geq0$ we have
\[
                   E_1(F)\geq\frac12(tr\,F)I.
\]
The constant $1/2$ is optimal at each such size, already for the spectral projection at $1$.
\end{thm}

\begin{proof}
As in Lemma \ref{catlower} take $F=Q\Pi_z$. We use $S,H$ from its proof. Write $H=B+B^*+D$, where $B,D$ come from the classes $1,2$ modulo $4$. Put $3^l=ord(z^4)$. On writing $u=u_m=b/(a+e+2)$ for the parameter of $C^{4m}$ in Proposition \ref{catflat}, the multipliers for $S,B,D$ are respectively
\[
 \frac{1-5u}{1+5u},\qquad \frac{-2u}{1+3u},\qquad
 -\frac{1-u}{1+u}.
\]
Indeed for $D$ we can use $-C^{4m}$, since $C^{Q/2}=-I$ by the period formula. For $B$ multiply $C^{4m}$ by $C$ and use the slope formula in Lemma \ref{catlower}. In all 3 sums the phase is $z^{-4m}$ up to a constant. We have
\[
 u_{m+j}=\frac{u_m+u_j}{1+5u_mu_j},\qquad
 v_3(u_j)=1+v_3(j)\quad(0<j<q),
\]
so $u_m$ runs once through the multiples of $3$ modulo $n$.

The sums commute with multiplication by units modulo $n$. We can therefore work on one character space at a time. The conductor of a character is the smallest divisor of $n$ through which it factors, with conductor $1$ for the trivial character. For a character $\chi$ of conductor $3^r$, the corresponding subspace has one normalized character vector on each shell of additive order $3^h$, $r\leq h\leq k$. Indeed the units act transitively there, with stabilizer the units equal to $1$ modulo $3^h$. Choose the vectors so that $L_v$ acts by $\chi(v)$ for units $v$. Then $S,D$ are scalar on this subspace. For $r\geq1$ multiplication by $3^s v$ sends the vector at $h$ to the one at $h-s$ with coefficient $3^{s/2}\chi(v)$, or to zero if $h-s<r$. This follows by counting preimages.

Suppose $r\geq2$. On $1+3^{r-1}\mathbb Z$ the character is a primitive additive character of the last digit. Group the terms of $B$ according to $s=v_3(u)\geq1$, with $s+r\leq k$. Translating $m$ by $j=3^{s+r-2}$ multiplies the second slope, after cancellation of $3^s$, by
\[
                  1+u_j/u\quad\hbox{modulo }3^r.
\]
The resulting character factor is a primitive cube root, constant along the translation orbit and different on the 2 unit residues of $u/3^s$ modulo $3$. The phase $z^{-4j}$ must cancel that cube root, so must itself have order $3$. Thus the sum vanishes unless $s+r=l+1$, and even then at most half the terms survive. Hence $B$ is a single shift with
\[
              \|B\|\leq 3^{-1-s/2},
\]
since there are $2n/3^{s+1}$ terms before cancellation. For $D$ the same argument with $j=3^{r-2}$ gives the ratio $1-2u_j$ modulo $3^r$, so $D$ vanishes unless $r=l+1$. In particular $B,D$ cannot both contribute.

For $r\leq1$ the term $D$ vanishes if $l>0$. In $B$ all groups with $s<l$ vanish by translation by $3^{l-1}$, since the unit part of the slope is unchanged modulo $3$. Including the zero multiplier and putting $a=\max(1,l)$ we obtain
\[
 \|B\|\leq \sum_{s=a}^{k-1}\frac23\,3^{-s/2}+3^{-k/2}
 \leq \frac{2\cdot3^{-a/2}}{3(1-1/\sqrt3)}.
\]

It remains to consider the subspaces where $B$ or $D$ contributes. If $l=0$ we have $r\leq1$ and $S=(2k+1)/3$, which suffices since $\|D\|\leq1/3$. For $l>0$ we have $r\leq l+1$ and in fact
\[
                         S=2(k-l)/3.
\]
Indeed in the sum for $S$ translate by $j=3^{l-1}$. On $v_3(m)<l-1$ the weight $3\gcd(q,m)$ stays fixed. The first slope changes by a factor $1-10u_j$ modulo $3^{l+1}$. For $r\leq l$ its character is trivial. For $r=l+1$ the character of $1-2u_j$ cancels the phase change since $D$ contributes, so the character of $1-10u_j$ cannot do so. Thus all these shells vanish. For $v_3(m)=l-1$ the 2 nonzero residues of $m/3^{l-1}$ now give the 2 primitive cube roots, contributing $-1/3$ together. Each deeper shell contributes $2/3$, besides the identity.

If both $B$ and $D$ vanish we are done by the lemma. Otherwise for $k-l\geq2$ the estimates give $S+B+B^*+D\geq2/3$. Indeed for $r\geq2$ only one of $B+B^*$ and $D$ contributes, with norm at most $\max(2/(3\sqrt3),1/3)$. For $r\leq1$ use the geometric bound above, since $2\|B\|$ is at most $1.83$, $0.61$ and $0.36$ for $1\leq l\leq2$, $l=3$ and $l\geq4$ respectively, while $k\geq6$. For $k-l=1$ we have $tr\,F=8/9$ by Lemma \ref{catgrid} and need only bound the error by $2/9$. This follows for $B+B^*$ from the same geometric bound when $r\leq1$ since $l\geq5$, and for $r\geq2$ because $s=k-r$, so the single shift connects only the 2 extreme shells and $\|B+B^*\|=\|B\|$ when $B\ne0$.

Finally if $D$ contributes in this last case then $r=k$. Translate by $j=3^{k-4}$. Since $2(k-3)\geq k$, the ratio for the third slope is
\[
           1-2u_j\frac{1-5u^2}{1-u^2}\quad\hbox{modulo }3^k.
\]
On $1+3^{k-3}\mathbb Z$ the character is a primitive additive character modulo $27$. The fraction equals $1-4u^2$ modulo $27$ and is constant there on each orbit. Cancellation of the phase therefore prescribes $u^2$ modulo $27$. Among multiples of $3$ this takes the values $0,9$ in proportions $1/3,2/3$. Thus at most $2/3$ of the terms survive, giving $\|D\|\leq2/9$ as required.

To see equality take $z=1$ and a character of conductor $3^k$ on the units. Such a character exists since the characters separate $1$ and $1+3^{k-1}$. Then $B=D=0$. In $S$, translation by $3^{k-2}$ kills the shells $v_3(m)<k-2$ since the first slope changes by the factor $1-10u_{3^{k-2}}$ modulo $n$, detected by the character. The remaining $m\ne0$ give the 2 primitive cube roots with weight $1/3$ each. Thus $S=2/3$, whereas $tr(Q\Pi_1)=4/3$ by the orbit count.
\end{proof}

The program \texttt{units.py} checks the slopes and the equality case by integer arithmetic.

\subsection*{The first and last digits}

We now keep digits at both ends of each coordinate. Fix $q=3^r$ with $2r\leq k$. On $\mathbb C^n$ take the simultaneous eigenspaces of the residue modulo $q$ and translation by $n/q$. Label them by $(x,\xi)\in\mathbb Z_q^2$, using $x$ for the residue and $e^{2\pi i\xi/q}$ for the eigenvalue. Denote the corresponding projections by $P_{x\xi}$. Their ranks are $n/q^2$. The projections at a finer level refine those at a coarser one. On 2 legs the labels are $(x,y,\xi,\eta)$ and $U$ acts on them by $C$ on $(x,y)$ and $C^{-1}$ on $(\xi,\eta)$.

For an output matrix $D$ write $\mathcal P_q(D)$ for its block diagonal part with respect to the projections at level $q$. Put $N=3^{\lfloor k/2\rfloor}$. We consider the following property, allowing the level to vary with $k$,
\[
              \|D-\mathcal P_q(D)\|_2\to0
                       \quad\text{whenever}\quad q/N\to0 .
\]

\begin{lem}\label{catdigits}
Let $t=n/d$, $d,k\to\infty$, $A=f(U)=A^*$, with $t\,tr\,|A|^j$ bounded for every integer $j\geq2$ and $tE_1(A)$ bounded in every finite norm. Suppose the output matrices $D_i$ are bounded in every finite norm and have the above property. Then
\[
                 tE_1(A\widehat D_1 A\ldots\widehat D_{l-1} A),
                 \qquad \widehat D=I\otimes D,
\]
has these same $2$ properties, for every $l\geq1$.
\end{lem}

\begin{proof}
For $l=1$ write $A=\sum_j c_j U^j$ as in Lemma \ref{catgrid}. Thus $\sum |c_j|^2=O(1/t)$. Fix a sequence of levels $q_0=o(N)$. In $tE_1(A)=d^{-1}\sum c_j P_j$, with $P_j$ as in Proposition \ref{catflat}, the terms with $4\nmid j$ have total $2$-norm $O(\sqrt{k/t}/d)=o(1)$ by the Gram row sums of Lemma \ref{catlower}. In the remaining terms restrict the source coordinate $y$ to valuations less than a fixed $J$. The discarded part has $2$-norm $O(3^{-J/4})+o(1)$ by the fourth moment of $tE_1(A)$. The restriction itself commutes with the projections at level $q_0$ for large $k$.

For $j=4m$ and $q_0\mid3m$ the multipliers are $1$ modulo $q_0$, so commute with these projections. For the other $m$ the coefficient of $L_{\alpha_m}$ is bounded by $q_0 |c_{4m}|/d$. On the restricted coordinates each multiplier agrees with at most $3^J$ multipliers at any point, by the congruence formula in Proposition \ref{catflat}. Thus the $2$-norm of the remaining sum there is $O_J(q_0/(d\sqrt t))=o(1)$. Now let $J\to\infty$.

Here and below we use $|B|_{p,t}=(t\,tr\,|B|^p)^{1/p}$. For an output projection $P$ and $p\geq2$, compression and scalar Jensen in an eigenbasis of the compression give
\[
 |A\widehat P|_{p,t}^p\leq t\,tr(|A|^p\widehat P)
 \leq C_{p\theta}(tr\,P)^\theta\qquad(0<\theta<1)
\]
by Lemma \ref{catlower} and interpolation of the scalar moments. The same holds on the other side. Thus for $s>p$ we have
\[
                 |\widehat L A\widehat D|_{p,t}
                     \leq C\|L\|_s\|D\|_u
\]
for sufficiently large finite $u$. Indeed for the 2 support projections the smaller of the 2 trace bounds applies. Split this minimum by geometric interpolation, giving exponents $\alpha,\beta>0$ with $\alpha+\beta<1/p$, $\alpha>1/s$, $\beta>1/u$. After normalizing both norms to one, sum over dyadic singular value ranges above one and the part below one. The 2 sums converge by the trace bounds $2^{-js},2^{-ju}$ for the parts above $2^j$.

For $l\geq2$ this gives the claimed finite norm bounds. Test the partial trace against a matrix of norm one in the dual exponent $b>1$, factored into 2 matrices of norm one in exponent $2b$. Put these at the 2 ends. In weighted H\"older use exponent $2$ at both ends if $l=2$, and otherwise an exponent strictly between $2$ and $2b$, splitting the remaining reciprocal exponent equally over all interior letters. Attach each $D_i$ to the letter on its left and apply the last estimate. Choose a finer level $q$ with $q_0/q,q/N\to0$. Replace the $D_i$ by their block diagonals at level $q$. The discarded parts tend to zero in all finite norms by interpolation, so the preceding estimates apply to the differences. Now truncate the singular values within each block. This costs arbitrarily little by the higher moment bounds and preserves the labels at level $q$.

Call a source label bad if some power of the cat returns both first-leg labels $x,\xi$ modulo $q$ but changes a second-leg label modulo $q_0$. Let $P$ be the sum of the corresponding projections on both legs. We claim that
\[
                   t\,tr(P A^2)\leq C q_0/q .
\]
It suffices to estimate $tr(P Q\Pi_z)$ for each spectral projection of $U$, where $Q=4n/3$, by the lower multiplicity in Lemma \ref{catgrid}. For a bad label put
\[
              \beta=\gcd(q,x,y,\xi,\eta),\qquad q'=q/\beta .
\]
Its contribution to this trace is at most $C\beta/q^3$. Indeed expand $Q\Pi_z$ in powers of $U$. For a trace on the label to be nonzero the positions must return modulo $n/q$, since the residue and translation projections only connect points differing by multiples of $n/q$. If one position has valuation $\log_3\beta$ this forces divisibility of the exponent by $4n/(3q\beta)$, by Lemma \ref{catgrid}. If a dual coordinate has that valuation use Fourier transformation. There are thus $O(q\beta)$ terms, each bounded by the trace $1/q^4$ of the label.

Also $U^{Q/q}$ acts on the label by the phase with exponent a fixed unit times
\[
                 H=x\xi+2x\eta+2y\xi-y\eta\ (q) ,
\]
since $C^{Q/q}=I+(n/q)c(2C-3I)$ modulo $n$ with $c$ a unit modulo $q$. This follows from the determinant, the relation between the entries of a power, and the valuation in Lemma \ref{catgrid}. Hence only one value of $H$ can contribute at $z$.

Divide all 4 coordinates by $\beta$, obtaining a primitive label modulo $q'$. Write $H'$ for the same form on this label, so that $\beta^2H'=H$ modulo $q$. Fix a returning power $j$ modulo $4q'/3$ and write
\[
 C^j=\begin{pmatrix}1+u&w\\w&1+v\end{pmatrix},
 \qquad w=u-v,\qquad w^2=u+v+uv .
\]
Put $g=\gcd(u,v,q')$, $R=q'/g$. The second leg changes modulo $q_0$, so $\beta g<q_0$ and $R>q/q_0$. The 2 first-leg return equations, after division by $\beta g$, say that modulo $R$ the 2 vectors of the primitive label are multiples of
\[
                     (-w,u)/g,\qquad (w,v)/g
\]
respectively. Both vectors are primitive. Complete each to a basis modulo $q'$. The 2 complementary coordinates must be multiples of $R$, and at least one of the 2 main coordinates is a unit. The coefficient of the product of the main coordinates in $H'$ is
$(w^2-uv)/g^2=(u+v)/g^2$, a unit. Indeed for $4\nmid j$ check the 3 nonidentity powers modulo 3, and for $4\mid j$ use $(C^j-I)/g=\pm C$ modulo 3.

Fixing a unit main coordinate and both complementary coordinates, $H'$ is affine in the remaining coordinate with unit slope. The prescribed value of $H$ therefore keeps a fraction at most $\beta^2/q$ of its possible values. Thus at most
$2(q')^4\beta^2/(R^2q)$ labels contribute for this power. There are $O(R)$ powers with a given $R$, by the period formula. Multiplying by the preceding trace bound and summing over powers of 3 gives
\[
          tr(P Q\Pi_z)\leq C\sum_{\beta}\sum_{R>q/q_0}
                          \frac1{\beta R}\leq C' q_0/q .
\]

Finally put $B=A\widehat D_1 A\ldots\widehat D_{l-1} A$. Each transition between labels in $B$ is along a cat orbit. Thus the partial trace of $B(I-P)$ is block diagonal at level $q_0$. The remainder $tE_1(BP)$ tends to zero in trace norm as $k\to\infty$. Indeed test against an output contraction and use weighted H\"older with exponent $l$ on all letters. The last letter $AP$ is small in $|\cdot|_{l,t}$ by the claim and interpolation with a higher weighted norm. The off-diagonal part of $tE_1(B)$ at level $q_0$ is therefore small in trace norm. Its higher norms are bounded by twice those of $tE_1(B)$ itself. Interpolation gives the result.
\end{proof}

There is one more consequence of counting labels. If the limiting law is compactly supported, the variance cannot concentrate at a single value of $H$ to arbitrarily high precision.

\begin{lem}\label{catnoatom}
In the notation of Lemma \ref{catdigits} suppose $X_A$ converges in moments to a law supported on $[-R,R]$. Then for $q=3^r\leq N$ we have
\[
              \max_{\alpha\in\mathbb Z_q}
                 t\,tr\big(A^2 1_{H=\alpha}\big)\longrightarrow0
\]
as $q\to\infty$ at any speed.
\end{lem}

\begin{proof}
First keep $r$ fixed. For a label with $y$ a unit, the trace of $Q\Pi_z$ on this label is exactly $1/q^3$ if $z$ has the required value of $H$, and zero otherwise. Indeed return of the positions modulo $n/q$ forces the power to be divisible by $Q/q$. The $q$ remaining powers act by the indicated phases, so their contributions agree when the value matches.

Fix $\alpha$ and take the output projection $P$ given by $y$ a unit and $-5y\eta=\alpha$ modulo $q$. Its trace is $2/(3q)$. For every such output label the condition $H=\alpha$ reduces to
\[
                   (x+2y)(\xi+2\eta)=0\ (q) .
\]
There are $q(1+2r/3)$ solutions by grouping the first factor according to its valuation. Thus, for each matching $z$,
\[
           tr(Q\Pi_z\widehat P)=(1+2r/3)tr\,P .
\]
Since $tr(Q\Pi_z)\leq4/3$, summing with the spectral weights of $tA^2\geq0$ gives
\[
             \tfrac34(1+2r/3)t\,tr(A^2 1_{H=\alpha})tr\,P
                    \leq tr(KP),\qquad K=tE_1(A^2).
\]
Now $I_d\otimes K=E\big((X_A-E(X_A))^2\big)$ gives
$\limsup\|K\|_p\leq4R^2$ for every finite $p$. Apply H\"older on the right, take the upper limit and then let $p\to\infty$. This bounds the upper limit of the maximum at this fixed level by $16R^2/(3+2r)$. The maximum can only decrease on refining the level, proving the result.
\end{proof}

\subsection*{Crossings and the matrix of the resolvent}

Here is where the arithmetic enters the random matrix calculation. We want to apply the noncrossing rule with matrices in the gaps. A partial transpose of a product with such gaps need not be a product of partial transposes.

\begin{lem}\label{catnocross}
Suppose $n=3^k$, $M=1$, $k,d\to\infty$ and $A=f(U)=A^*$, with $X_A$ converging in moments to a compactly supported law. With the current $n,A,t$ let $G_j$ denote the output moment of order $j$ computed by keeping only the noncrossing terms of Proposition \ref{wick}, with $G_0=I$. Then
\[
                  E(tr(X_A^j))-tr\,G_j\longrightarrow0
\]
for every fixed $j$. Also the $G_j$ are bounded in all finite norms and have the digit property of Lemma \ref{catdigits}.
\end{lem}

\begin{proof}
Let the support be contained in $[-R,R]$, $R>0$. In the lower estimates of Lemma \ref{chaos} each of the 4 individual quantities is bounded by the Gaussian moment itself, by Jensen twice. Consequently
\[
 \limsup |A|_{p,t}\leq4R,\quad
 \limsup\|D\|_p\leq R,\quad \limsup\|K\|_p\leq4R^2
\]
for all even $p\geq2$, using $D=tE_1(A)$ and Jensen for $I_d\otimes K=E\big((X_A-E(X_A))^2\big)$. This verifies the assumptions of the digit lemmas. The statement about $G_j$ and in fact about each of its individual terms follows by the noncrossing recursion in Section 2, since the digit property is preserved by products with all higher moments bounded.

First we explain 2 cutoffs. Set $A_0=A1_{|A|\leq 5R}$ and let $P$ be the output projection where $D^2+K\leq 6R^2$. The deleted parts satisfy
\[
 |A-A_0|_{p,t}=o(1)\quad(p\geq2),\qquad tr(I-P)=o(1)
\]
by using arbitrarily high even moments. The same holds for $|A-A_0|_{1,t}$ by the support of the difference. We may work with $A'=\widehat P A_0\widehat P$ in the scalar Wick moments. In fact $tE_1(A-A_0)$ tends to zero in all finite norms by Lemma \ref{catlower} applied to its positive and negative parts. For the centered Gaussian difference the independent copies estimate of Lemma \ref{chaos} tends to zero, using Lemmas \ref{catlower} and \ref{catgrid}. The centered norm is at most twice the decoupled one as explained after Lemma \ref{chaos}. The final compression changes moments by $o(1)$ by H\"older. To have a bounded mean in operator norm we may further cut $P$ down by intersecting with the projection where $|tE_1(A-A_0)|\leq1$.

These replacements also change each noncrossing output moment by $o(1)$ in all finite norms. In the proof of Lemma \ref{catdigits} the weighted estimates hold with $A_0$ too. With $A-A_0$ in one place the constants there tend to zero by Lemma \ref{catlower}. An extra $P$ in a gap or at an end can be replaced by $I$ in the same estimates. The singleton follows from the estimate on the mean. This proves the assertion by induction, including for all the gap matrices. In particular with $A'$ all gap values computed by the recursion are bounded even in operator norm. Indeed $\|A'\|,\|tE_1(A')\|,\|tE_1((A')^2)\|$ are bounded and the row and column estimate of Theorem \ref{master} applies at the 2 ends of each block.

Consider now any word
\[
           F=A'\widehat D_1 A'\ldots\widehat D_{l-1}A'
\]
with these bounded gaps. Its 2 Gram matrices $tE_1(FF^*)$, $tE_1(F^*F)$ are bounded in operator norm. In addition
\[
       \|F^\Gamma\|=O(d),\qquad
       |F^\Gamma 1_{|F^\Gamma|>\epsilon d}|_{2,t}=o(1)
                  \quad(\epsilon>0).
\]
For $l=1$ the stronger $O(\sqrt d)$ bound follows from Lemma \ref{catgrid}. For $l\geq2$ the first estimate follows by writing $F=A' J A'$. Indeed the blocks of $F^\Gamma$ are $\sum_{ab} A'_{ja}J_{ab}A'_{bi}$ at $(i,j)$. Apply $A'_{bi}$ to an incoming vector indexed by $j$, recording $b,i$, then $J$ from $b$ to $a$, and finally sum $A'_{ja}$ over $j,a$, keeping $i$. The first and last costs are $\|d tE_1((A')^2)\|^{1/2}$ each.

For the second estimate we approximate $F$ in $|\cdot|_{2,t}$ by a word with all $P$ removed and all gaps preserving labels at the level $q=N/3^s$, with $s$ a fixed large integer. The error is arbitrarily small in upper limit as $s\to\infty$. This follows from the weighted estimates above and the digit property, since
\[
        \lim_{s\to\infty}\limsup_{k\to\infty}
            \|D_i-\mathcal P_{N/3^s}(D_i)\|_2=0
\]
by a diagonal choice. Partial transpose preserves the weighted $2$-norm.

Write $m=n/q^2$, bounded for fixed $s$. In the approximating word each nonzero block between labels $u,v$ lies along a cat orbit. Its operator norm is at most
\[
 C\|A_0 P_u\|\,\|A_0 P_v\|
 \leq C_m\,\beta q\,\epsilon_q/t,\qquad
          \epsilon_q=\max_\alpha t\,tr(A^2 1_{H=\alpha}) ,
\]
where $P_u$ is the projection on both legs and $\beta$ is the common gcd of the label coordinates with $q$. Indeed $\|A_0P_u\|^2\leq n^2\,tr(P_u A^2)$. By the label count in Lemma \ref{catdigits} the trace of $Q\Pi_z$ on this label is at most $C\beta/q^3$, and only the matching phase contributes. For the zero label use the same estimate from $Q/q^4=O_m(1/q^2)$. This gives the bound since $n=m q^2$.

Transpose in a basis adapted to the first-leg labels, which does not change the singular values of the partial transpose. The norm of each block increases by at most $m$, for example by its Hilbert-Schmidt norm. In a block row the mixed label consists of the first component of the source and the second component of the target, including their dual coordinates. For each power of the cat these determine both full labels uniquely, since the 2 diagonal entries of the power are units. They have the same gcd $\beta$ as the full labels. Thus there are at most $Cq/\beta$ possible blocks in this row, using the period modulo $q/\beta$, and likewise in a column. The row and column sum estimate bounds the norm after partial transpose by $C_m d\epsilon_q=o(d)$ by Lemma \ref{catnoatom}. Approximating in the weighted $2$-norm now proves the asserted tail bound, by cutting at $\epsilon d$ and using approximants of norm at most $\epsilon d/2$.

Finally reduce a crossing term with $A'$ by removing fixed points and multiplying adjacent letters whenever $\sigma(j)=j+1$ cyclically. The remaining letters have the form just considered, possibly multiplied on either end by bounded output matrices. These factors preserve all the estimates, including the tail estimate by the same approximation. The remaining permutation has no fixed points and no adjacencies. With $p$ its length, put $e=\#\{j:\sigma(j)>j\}$, and write $w$ for the number of local minima. Just as in Theorem \ref{master}, Lemma \ref{wire} gives a bound $O(d^{\#\pi-1-e})$. If $\#\pi=e+1$, there is at least one transposed step since $p-e-w\geq p-2e\geq2$. At just this step truncate $F^\Gamma$ in singular values at $\epsilon d$ before transposing back. The wire estimate is now $O(\epsilon)$. The change costs $o(1)$ for fixed $\epsilon$ by the independent copies argument of Theorem \ref{master}. Indeed the changed letter costs $o(1)$ in Gaussian $2$-norm for the difference and the others have bounded higher Gaussian norms by Lemma \ref{chaos}. This proves the result by letting $\epsilon\to0$.
\end{proof}

There is already a consequence for the variance question. For arbitrary real functions of the cat at these sizes we can drop both norm hypotheses in the upper bound of Section 3.

\begin{cor}
Under the assumptions of Lemma \ref{catnocross}, if the limit is $\nu_{ab}$ then
\[
                    \limsup v(X_A)\leq \min(1,1+b)
\]
for every sequence of rates.
\end{cor}

\begin{proof}
At fixed $n,A,t$, multiply both $d$ and the number of columns by $h$. This preserves $v(X_A)$. As $h\to\infty$ the trace moments converge to $tr\,G_j$ by Proposition \ref{wick}. Choose $h$ sufficiently large at each size to approximate successively more of these moments, with $h\to\infty$. The preceding lemma gives the same limiting law. Apply the many column bound of Section 3.
\end{proof}

We next derive an inequality at a point outside the support. Keeping a second resolvent, on the input side, will allow us to handle symbols of either sign. In this calculation $K$ will temporarily denote a different matrix.

\begin{prop}\label{catstability}
In the setting of Lemma \ref{catnocross} let $\mu$ be the limiting law with support in $[a,b]$. For $b<z<b+1$ there are positive output matrices $G=G_+(z)$ with the digit property, and Hermitian matrices $L$ on both legs, such that
\[
 tr\,G\to G_\mu(z),\quad \|G\|\leq 2/(z-b),\quad
 \|G^{-1}\|\leq C,\quad \limsup\|tE_1(L^2)\|_2\leq1 .
\]
Also $t\,tr(\widehat G L\widehat G L)\leq\|G\|_2^2+o(1)$. With $K=\widehat G^{1/2}A\widehat G^{1/2}$ we have
\[
 K=L-LK+o(1),\qquad
 \widehat G^{1/2}(A+cA^2)\widehat G^{1/2}\leq CI+o(1)
\]
in $|\cdot|_{2,t}$, the inequality meaning that the positive part of the excess tends to zero. The constants $c,C>0$ are independent of $z$. The same holds for $-A$ and the reflected law, with matrices denoted by $G_-(z)$ on that side.
\end{prop}

\begin{proof}
We first do a calculation at fixed $n,A,t$. Use the bounded compression $A'$ of Lemma \ref{catnocross}, denoted for now by $A$. In particular $\|A\|,\|tE_1(A)\|,\|tE_1(A^2)\|$ are bounded uniformly. Multiply the original $d$ and the number of columns by the same integer $h$ and let $h\to\infty$. This keeps $t$ fixed. The terms of genus greater than zero disappear, so the scalar moments are the traces of the noncrossing output moments $G_j$ of the compressed matrix. By the preceding proof these scalar moments converge to those of $\mu$ when we next let $n$ grow.

Use $C=B\otimes I_n$, $H=I_h\otimes A$, $X=CHC^*$ in this auxiliary calculation. Besides the output moments, take the input moments
\[
 S_j=\lim_{h\to\infty}E\big((tr_h\otimes id)(HC^*X^j CH)\big) .
\]
Here we average over the copy index and leave the 2 remaining legs alone. Pairing against a deterministic matrix $V$ on both legs for $\tau=t\,tr$ amounts to taking the limiting normalized trace of $X_{AVA}X^j$. Thus the limit exists by the fixed block calculation of Section 2.

As formal Laurent series set $G=\sum_{j\geq0}G_j z^{-j-1}$, $S=\sum_{j\geq0}S_j z^{-j-1}$. Then
\[
 S=A\widehat G(A+S),\qquad
 (zI-tE_1(A)-tE_1(S))G=I.
\]
Indeed the block containing the distinguished letter $AVA$ has any number of further letters $A$ and its gaps give $G$, including the last gap before coming back to the distinguished letter. Reading cyclically from $V$ thus gives $A\widehat G A+A\widehat G A\widehat G A+\ldots$. Reading instead from an ordinary first letter gives the second identity. Writing $W=-G'$ and differentiating the first equation gives
\[
       -S'=(A+S)\widehat W(A+S).
\]
For instance, multiply the differentiated equation by $(I-A\widehat G)^{-1}$ and use $(I-A\widehat G)^{-1}A=A+S$. This uses only the inverse of a formal series with constant term $I$.

We explain carefully how to evaluate these identities just outside the limiting support. Individual approximating spectra need not stay in the limiting interval. Write $G[f],S[f]$ for the 2 moment maps applied to a polynomial $f$. All scalar laws in the auxiliary limit are supported in one fixed interval $[-R_0,R_0]$. Indeed the number of noncrossing terms at order $j$ is at most $4^j$ and the row and column bound of Lemma \ref{catnocross} bounds every term by $C_0^j$. The same holds for $CH^2C^*$ since the 3 bounds hold for $A^2$ too.

Write $\mu_n$ for the auxiliary scalar law. The maps are positive, and $G[1]=I$, $S[1]=A^2$. Both are supported on $[-R_0,R_0]$. Indeed $tr\,G[f]=\mu_n(f)$, and
\[
 |S[f]|_{2,t}^2\leq C_1\mu_n(|f|^4)^{1/2}
\]
by conditional expectation and rectangular H\"older applied to $HC^*f(X)CH$, using the fourth moment of $CH^2C^*$. The weight $t$ gives the same trace denominator on both sides. At fixed $n$ these estimates and positivity give the assertion by continuity and polynomial approximation, so we can use continuous functions throughout. We also have
\[
 \|G[f]\|_2^2\leq\mu_n(|f|^2),\qquad
 \|tE_1(S[f])\|_1\leq C_2\mu_n(|f|^2)^{1/2}.
\]
The first is Jensen's inequality, and the second follows for real $f$ by positivity, testing $|f|$ against $CH^2C^*$, and then by linearity in general.

Let $\chi(x)$ clip the real variable to $[a,b]$. For $z$ outside this segment use
\[
         G=G[(z-\chi(x))^{-1}],\qquad S=S[(z-\chi(x))^{-1}].
\]
These analytic matrices are bounded in operator norm on compact subsets uniformly in $n$. Moreover $|S|_{2,t}$ and $\|tE_1(S)\|$ are bounded there, since for real $f$ we have $-\|f\|_\infty A^2\leq S[f]\leq\|f\|_\infty A^2$. The same bounds hold for derivatives on compact subsets. Each $G$ has the digit property by uniform polynomial approximation and the corresponding property for the moments. For real $z>b$ it is positive with the claimed spectral bounds. Its limiting trace is $G_\mu(z)$ by weak convergence.

For $|z|>R_0+|a|+|b|+1$ the original series identities hold exactly for the unclipped resolvents, by convergence of the series. In passing to the clipped ones the errors tend to zero in weighted $2$-norm on the input side and normalized $2$-norm on the output side. In fact the difference of the 2 scalar functions is zero on $[a,b]$ and tends to zero in every finite norm of $\mu_n$. Use the above estimates and the uniform operator bounds, also for the derivatives. In products with lifted output differences $\widehat D$ use
\[
     |\widehat D A|_{2,t}^2=tr(D^*D\,tE_1(A^2))\leq C\|D\|_2^2 .
\]
The same estimate holds for $S$ in place of $A$, since for a bounded positive $f$ we have $S[f]^2\leq C S[f]\leq C' A^2$, and a bounded complex function is a linear combination of 4 such functions.

The identities therefore hold up to vanishing errors on the whole slit plane. Indeed the residuals of the equations are analytic and locally bounded in their respective Hilbert norms. Test against any sequence of unit vectors in these spaces. Every subsequence of the resulting scalar functions has a locally uniformly converging subsequence, and its limit vanishes by the identity theorem. At any fixed point use unit vectors in the directions of the residuals there. This proves convergence in norm, also for derivatives by Cauchy's formula. In particular with $W=-G'$ we may use the identities
\[
   -S'=(A+S)\widehat W(A+S)+o(1),\qquad
   (zI-tE_1(A)-tE_1(S))G=I+o(1).
\]
When taking $tE_1$ of the first formula we require an error estimate in output norm. Apply the same analytic argument to that equation after taking $tE_1$. The row and column estimate bounds the products in operator norm. At infinity the errors tend to zero in output trace norm by weighted Cauchy-Schwarz for 2 input factors, hence also in $2$-norm by boundedness.

Set
\[
         K=\widehat G^{1/2}A\widehat G^{1/2},\qquad
         L=\widehat G^{1/2}(A+S)\widehat G^{1/2}.
\]
The input series identity gives $L-K=KL=LK$ up to vanishing errors. Moreover $L-K$ is positive up to these errors. The relation $(I-K)(L-K)=K^2$ implies $(K-I)_+\to0$ in weighted $2$-norm. Indeed on the spectral projection $K>1$ the left hand side has nonpositive trace up to $o(1)$, by cyclicity and positivity, and the projection has bounded weighted trace. This gives $A\leq\widehat G^{-1}+o(1)$. Since $A$ and $G^{-1}$ are bounded uniformly even as $z\downarrow b$, putting $J=\widehat G^{-1}-A$ gives $J^2\leq C_2 J+o(1)$ and
\[
             A^2\leq 2J^2+2\widehat G^{-2}
                         \leq 2 C_2 J+C_3\widehat G^{-1}+o(1).
\]
This proves the asserted inequality. We can return to the original $A$ in it and in the relation with $L$, since the cutoffs change $A$ by $o(1)$ in every weighted norm of order at least 2.

It remains to prove stability. Differentiate the output equation and substitute the formula for $-S'$. Here $W=G[(z-\chi(x))^{-2}]$ is uniformly positive and bounded at fixed $z$ since $G[1]=I$. Multiplying the differentiated equation on the left by $G$ and using the original equation and the bound on $G^{-1}$ gives
\[
 W=G\left[I+tE_1\big((A+S)\widehat W(A+S)\big)\right]G+o(1)
\]
in output trace norm. With $B=G^{-1/2}W G^{-1/2}$ we obtain
\[
          B=G+\mathcal T(B)+o(1),\qquad
          \mathcal T(D)=tE_1(L\widehat D L).
\]
Here the error tends to zero in output trace norm by the estimates just proved. The map $\mathcal T$ is positive and self-adjoint for the trace inner product. For any sequence of Hermitian matrices $D$ bounded in operator norm we have
\[
 |tr\,D\mathcal T(D)|\leq tr(DB^{-1}D\mathcal T(B))
                                  \leq tr\,D^2+o(1).
\]
For the first inequality diagonalize $B^{-1/2}D B^{-1/2}$ and use $2|xy|\leq x^2+y^2$ on the entries of $\widehat B^{1/2} L\widehat B^{1/2}$ in this basis. In particular we may take $D=G$. Polarizing with $I\pm D$ for such $D$ with $\|D\|_2=1$ gives $|tr\,D\mathcal T(I)|\leq1+o(1)$. The operator norm of $\mathcal T(I)$ is bounded for fixed $z$ by the bounds on $tE_1(A^2)$ and $tE_1(S^2)$ above. Thus we may test against $\mathcal T(I)$ divided by its $2$-norm along any subsequence where this norm stays away from zero. This proves stability.
\end{proof}

\section{The arcsine and the uniform law}

We can now prove Theorem G from the introduction. The 2 singularities of the Cauchy transform are the key. Even one of them puts a bound on the number of jumps, counted with their intensities. A few digits of the phase then allow us to use both singularities together.

\begin{thm}\label{catarcsine}
Let $n=3^k$, $M=1$, $k,d\to\infty$ and $A=f(U)$ for arbitrary real functions of the cat. Suppose $X_A$ converges in moments to a compactly supported law $\mu$ with outer endpoints $a<b$. If
\[
       \lim_{z\downarrow b}G_\mu(z)=+\infty,\qquad
       \lim_{z\uparrow a}G_\mu(z)=-\infty,
\]
then $v(X_A)\to0$.
\end{thm}

\begin{proof}
Put $\tau=t\,tr$ on the 2 legs of the Choi matrix and $\widehat T=I_n\otimes T$. Upper limits are taken as the dimensions grow, with any auxiliary parameters fixed.

\smallskip
\noindent\emph{The cost of the jumps.} We start at the right endpoint. For $z>b$ close to $b$ put
\[
              G=G_+(z),\qquad K=\widehat G^{1/2}A\widehat G^{1/2}.
\]
By Proposition \ref{catstability} we have $K=L-LK$ up to an error tending to zero in weighted second norm, and
\[
 \limsup\|tE_1(L^2)\|_2\leq1,\qquad
 \tau(\widehat G L\widehat G L)\leq\|G\|_2^2+o(1).
\]
Multiply the relation on the left by $\widehat G^{1/2}$ and on the right by $\widehat G^{-1/2}D$, with $D$ any bounded function of $A$. This gives
\[
       \widehat G A D=\widehat G^{1/2}L\widehat G^{-1/2}D
                       -\widehat G^{1/2}L\widehat G^{1/2}AD+o(1)
\]
in the same norm. The 2 factors before $D,AD$ satisfy
\[
 \begin{split}
 |\widehat G^{1/2}L\widehat G^{-1/2}|_{2,t}^2
       &\leq \|G^{-1}\|tr(G\,tE_1(L^2))\leq C\|G\|_2+o(1),\\
 |\widehat G^{1/2}L\widehat G^{1/2}|_{2,t}^2
       &\leq\|G\|_2^2+o(1).
 \end{split}
\]
Here $C$ is independent of $z$ near the endpoint. On the other hand Theorem \ref{sharpcat} applied to $|AD|^2$ bounds the squared norm on the left below by $\tfrac12\tau(|AD|^2)\|G\|_2^2$. Divide the triangle inequality by $\|G\|_2$, take upper limits, and let $z\downarrow b$. Since $tr\,G\to G_\mu(z)$, we get
\[
                 \limsup\tau(|AD|^2)\leq 2\limsup\|AD\|^2.
\]
Use first $D=1_{\{|A|\leq u\}}$ and then the function equal to $1/x$ on $|x|>u$ and zero elsewhere. For each fixed $u>0$ this gives
\[
 \limsup\tau(A^2 1_{\{|A|\leq u\}})\leq2u^2,\qquad
 \limsup\tau(1_{\{|A|>u\}})\leq2 .
\]
The second bound is uniform as $u$ decreases to zero.

\smallskip
\noindent\emph{Choosing the sign.} Fix a small $p>0$ and use the exterior resolvents of $X_A,-X_A$ at $b+p,-a+p$ respectively. Put
\[
 g_+=G_\mu(b+p),\quad g_-=-G_\mu(a-p),\quad
 T_+=G_+(b+p)/g_+,\quad T_-=G_-(-a+p)/g_- .
\]
The 2 $T$'s are positive, bounded in norm for fixed $p$, and have traces tending to one. Write $F=A1_{\{|A|>u\}}$. We separate the 2 signs using only $l$ digits, for fixed $l$ with $2l\leq k$. Put $Q=4n/3$ and group the eigenvalues $w$ of $U$ according to $w^{Q/3^l}$. Denote the resulting projections by $H_j$.

Here is the observation which makes this possible. Within each group, all the matrices
\[
             E_1(\Pi_w)/(tr\,\Pi_w)
\]
are within $O(\sqrt{(l+1)/3^l}+\sqrt{k/n})$ of one another in normalized $2$-norm. Indeed in Lemma \ref{catlower} keep in $S$ just the powers with exponent divisible by $Q/3^l$. Their coefficients agree within the group. The omitted shells have $q/h>3^l$ in the notation of that lemma, and the stated estimate follows by summing their $2$-norms. Normalizing causes no problem since $tr(Q\Pi_w)\geq8/9$ and the partial traces of $Q\Pi_w$ are bounded in $2$-norm.

Take $H_+$ to be the sum of those $H_j$ with $tr(H_j F)\geq0$, and $H_-=I-H_+$. For $\epsilon=\pm1$ the preceding observation gives
\[
 \liminf\sum_\epsilon\tau(\widehat T_\epsilon H_\epsilon\epsilon F)
        \geq -C_{pu}\sqrt{(l+1)/3^l}.
\]
In fact replace the normalized partial traces within each group by any one of them. The resulting signed contribution is $\geq0$ by the choice of sign and positivity of $T_\epsilon$. The total error uses $\tau|F|\leq\tau A^2/u$. Also, by Theorem \ref{sharpcat},
\[
 \sum_\epsilon\tau(\widehat T_\epsilon H_\epsilon F^2)
                                 \geq \tfrac12\tau F^2-o(1).
\]

\smallskip
\noindent\emph{The upper bound.} By the digit description, every $H_j$ is a sum of products of label projections at level $3^l$. We may replace $T_\epsilon$ throughout by its block diagonal part on the output labels at this level. This preserves the trace and the norm bounds, and changes $T_\epsilon$ by $o(1)$ in every finite norm by the digit property. The preceding lower estimates apply unchanged. The resolvent inequality remains valid too. Indeed the square roots change by $o(1)$ in every finite norm by polynomial approximation. For any such output error $D$ and $i=1,2$,
\[
 |\widehat D A^i|_{2,t}^2
       =tr(D^*D\, tE_1(A^{2i}))=o(1)
\]
by Lemmas \ref{chaos} and \ref{catlower}, and likewise on the other side. Thus the sandwiched expressions change by $o(1)$ in $|\cdot|_{2,t}$. We now have exact commutation with $H_\epsilon$.

Use the smaller of the $2$ constants $c$ from Proposition \ref{catstability} for both signs. For each sign let $P$ be the projection onto the range of $\widehat T_\epsilon^{1/2} H_\epsilon F$. Its weighted trace is at most $\tau(1_{\{|A|>u\}})$. Testing the resolvent inequality at this projection and using Cauchy-Schwarz for its error gives
\[
 \tau\big(P\widehat T_\epsilon^{1/2}
                  (\epsilon A+cA^2)\widehat T_\epsilon^{1/2}\big)
                         \leq C\tau(P)/g_\epsilon+o(1).
\]
Since $P\leq H_\epsilon$ and $P\widehat T_\epsilon^{1/2} H_\epsilon F=\widehat T_\epsilon^{1/2} H_\epsilon F$, replacing $A$ by $F$ on the left gives exactly
$\tau(\widehat T_\epsilon H_\epsilon(\epsilon F+cF^2))$.
To bound this from above we can discard the positive square of the remaining part of $A$, and the linear error costs at most $u\|T_\epsilon\|\tau(P)$.

Sum over both signs, take upper limits and send first $l$ to infinity and then $u$ to zero. The 2 lower estimates and the bounds on the cost of the jumps give
\[
             \tfrac c2\limsup\tau A^2\leq 2C(1/g_++1/g_-).
\]
Now let $p\to0$ to conclude.
\end{proof}

In particular the square root and the logarithm give the same obstruction.

\begin{cor}\label{catheavy}
At powers of $3$ with one column, real functions of the cat can give the arcsine and the uniform law only with vanishing random variance. The same holds for all free Meixner laws with
\[
                     D_+=1+2b+|a|\sqrt{1+b}\leq0
\]
in the notation of Section $10$.
\end{cor}

\begin{proof}
For the arcsine and uniform laws on $[-1,1]$ the Cauchy transforms at $z>1$ are
\[
                  \frac1{\sqrt{z^2-1}},\qquad
                  \frac12\log\frac{z+1}{z-1}
\]
respectively. Both diverge at the right endpoint, and the left endpoint follows by symmetry. Thus the obstruction applies even to the logarithmic singularities of the uniform law of \cite{cycles}. Both laws occur with vanishing random variance by Theorem \ref{catheat}. In the free Meixner case the computation in the proof of Theorem \ref{finiteclass} gives 2 exceptional points for $D_+\leq0$. Both are outer endpoints, with either an atom or an inverse square root singularity.
\end{proof}

\subsection*{An obstruction for high powers}

What if we change the modulus? For the powers used to prescribe the mean we can give a second argument, which works for every modulus. We will not need the resolvent calculation this time.

For a prime power, a uniform residue is invertible with probability at least $1/2$. For general moduli this probability can go to zero. We get around this by revealing the prime factors one at a time. We need the following result only for $s=1/2$.

\begin{lem}\label{crtmoment}
Take $4$ independent uniform residues $X,Z,Y,W$ modulo $q$. For a function $f\geq0$ form
\[
 g(Y,W)=E_{X,Z}(f(XZ-5YW)),\qquad E(g)=1 .
\]
Allow $q,f$ to vary. If $g$ converges in distribution and moments to a bounded random variable $g_0$, then $E(g_0^{-s})<\infty$ for every $s>0$.
\end{lem}

\begin{proof}
Put $S=YW$. Write $k_r(S)$ for the conditional probability of $XZ-5S=r$ given $S$, divided by its unconditional probability. Thus $g=\sum_r b_r k_r$ for probability weights $b_r$. The Chinese remainder theorem writes each kernel as a product of independent local factors $k_{rp}$ over the prime powers $p^a$ exactly dividing $q$.

On such a factor, conditioning on the valuation of $X$ gives $k_{rp}=F_r/E(F_r)$ with
\[
 F_r=(1-1/p)\sum_{j=0}^{a-1}1_{p^j\mid r+5S}+1_{p^a\mid r+5S}.
\]
For $p>5$ the probability of divisibility at level $j$ is at most $(j+1)/p^j$, by the same calculation for $S$. At $j=1$ it is $(1+1_{p\mid r})/p-1/p^2$. Therefore $E(F_r)=1+1_{p\mid r}/p+O(p^{-2})$. For $p=2,3,5$ we have $F_r\geq1/2$ and $E(F_r)$ uniformly bounded, using level $j-1$ in the divisibility bound at $5$.

Fix a large cutoff $N$ and put $u=\log N$, $l=\lfloor cu\rfloor$ with $c>0$ small. Take \emph{any} subset of the primes $p>N$ dividing $q$, and write $k'_r$ for the product over this subset. We claim that for any probability weights $b'_r$,
\[
  g'=\sum_r b'_r k'_r,\qquad \|g'\|_l\leq u^5
  \quad\Longrightarrow\quad
  \delta=Var(g')\leq C\frac{\log u}{u}.
\]
The freedom to change the weights will allow us to use this estimate after conditioning.

For $p>N$ and $2\leq j\leq l$ we have
\[
 E\left(\prod_{i=1}^j k_{r_i p}\right)
 =1+\frac1p\sum_{v\bmod p}(1+1_{v=0})(2^{m_v}-1-m_v)
       +O(C^j/p^2),
\]
where $m_v$ counts the $r_i$ equal to $v$ modulo $p$. Indeed keep just divisibility by $p$ in each $F_r$. On hitting a residue class the corresponding factors become $2+O(1/p)$, with the others $1-1/p$. Dividing by the means gives the formula. Grouping by the largest level of divisibility, the error from higher levels is at most $\sum_{h\geq2}j(h+1)^{j+1}/p^h=O(C^j/p^2)$, uniformly in $a$.

Set $J(r,s)=E(k_r'k_s')$ and $H(r,s)=J(r,s)-1$. Then $H$ is a covariance matrix with entries bounded below by $-C/N$. Also
\[
 E\left(\prod_{i=1}^l k_{r_i}'\right)\ \geq\ \frac12\prod_{i<j} J(r_i,r_j).
\]
Indeed $2^m-1-m\geq\binom m2$. Taking logarithms in the preceding expansion and adding over $p>N$ costs $O(C_1^l/N)$, less than $\log 2$ upon reducing $c$.

We may assume $\delta\geq1/l$. Starting with all residues, remove one $r$ at a time as long as $\sum_{s\ \mathrm{remaining}}b'_s H(r,s)<\delta/4$. The initial sum of $b'_r b'_s H(r,s)$ equals $\delta$. Each removal decreases it by at most $b'_r\delta/2$, since $H(r,r)\geq0$. On the final set $B$ its value is therefore between $\delta/2$ and $2\delta$, the upper bound following from the entrywise estimate. The mass $b'(B)$ is at least $(\delta/2)^{3/2}/u^{10}$, by interpolating the $2$-norm of $\sum_{r\in B}b'_r k_r'$ between its $1$-norm and its $4$-norm.

Normalize the weights on $B$ to a probability $\nu$. For any $v\geq0$ on $B$, Cauchy-Schwarz for $H$ against the constant function gives
\[
 \int J(r,s)v(r)v(s)\,d\nu(r)d\nu(s)
       \geq (1+\delta/32)\left(\int v\,d\nu\right)^2 .
\]
Let $T_j$ be the integral of $\prod_{i<i'}J(r_i,r_{i'})$ over $j$ independent points of law $\nu$, with $T_0=T_1=1$. Fix the first $j-2$ points, use the displayed bound on the last $2$, then ordinary Cauchy-Schwarz over the first ones with their product of pair factors as weight. We obtain
\[
 T_j T_{j-2}\geq (1+\delta/32)T_{j-1}^2,\qquad
 u^{5l}\geq \frac12 b'(B)^l T_l
       \geq \frac12 b'(B)^l (1+\delta/32)^{\binom l2}.
\]
Since $\log(1/b'(B))=O(\log u)$, taking logarithms proves the claim.

We now reveal the factors at $p\leq N$ together, then the remaining ones in increasing order. Write $G_0,G_1,\ldots,g$ for the successive conditional means of $g$. We have
\[
 G_0\geq u^{-3},\qquad G_{j+1}\geq G_j/2 .
\]
Indeed each local factor for $p>5$ is at least $1-2/p-O(p^{-2})$. For the initial product use $\sum_{p\leq N}1/p\leq(1+o(1))\log u$, obtained by bounding the sum by $N^s\log\zeta(1+s)$ with $s=1/(u\log u)$ and $\zeta(1+s)\leq1+1/s$.

Put $a_i=4^{-i}u^{-3}$ for $0\leq i\leq m=\lfloor\log u/\log 4\rfloor$, so $a_m\geq u^{-4}$. Start at time $0$ and for $i\geq1$ stop at the first time $G_j\leq a_i$, if reached. At the $i$-th stop the current mean $G$ is at least $a_i/2$. We include time $0$ as the initial stop.

Fix $D>\|g_0\|_\infty$. For each fixed $N$ we eventually have $\|g\|_l\leq D$. At each stop, outside an event of probability at most $2^{-l}$, the conditional $l$-norm of $g$ is at most $2D$, by Markov's inequality for the conditional mean of $g^l$. Given this history, $g/G$ is a mixture of the remaining kernels with probability weights proportional to $b_r$ times the factors already revealed. Its conditional $l$-norm is at most $4Du^4\leq u^5$. Thus its conditional variance is at most $C\log u/u$.

To reach the next level the conditional mean must fall to $G/2$ or less. At that time the conditional mean of $(g/G-1)^2$ is at least $1/4$ by Jensen's inequality. Averaging over the possible first hitting times bounds the conditional probability of the next stop by $4C\log u/u$. Iterating gives
\[
 \Pr\{g<u^{-4}\}\leq(4C\log u/u)^m+m2^{-l}
          \leq \exp(-c'(\log u)^2)
\]
for large $u$ and some $c'>0$. This passes to the limit by the open set inequality. With $x=u^{-4}$ the bound is smaller than every power of $x$ as $x\downarrow0$, giving all the asserted negative moments.
\end{proof}

We can now go back to the powers of the cat which are close to the identity modulo a large divisor of $n$.

\begin{thm}\label{slowcat}
Suppose $n=hq$, $q\mid h$, and $C^m=I$ modulo $h$. Use one column and arbitrary real functions of $U^m$, with $d\to\infty$. If the limit in moments is compactly supported and its Cauchy transform is unbounded on approach from outside at both ends of the support, the random variance tends to zero.
\end{thm}

\begin{proof}
The argument has 2 parts. We first diagonalize the powers on a product basis. Modulo $n$ we have
\[
 C^m=I+h a\begin{pmatrix}1&2\\2&-1\end{pmatrix}.
\]
Indeed $h^2=0$ modulo $n$, so the correction matrix has trace zero modulo $q$ by the determinant equation. Now use the relation between the diagonal and off-diagonal entries of a power of $C$. We may take $a$ prime to $q$ by transferring $\gcd(a,q)$ from $q$ to $h$.

Write the 2 coordinates as $x+hu,y+hw$, with $0\leq x,y<h$ and $u,w\in\mathbb Z_q$. Only $u,w$ change. Fourier transformation in these 2 variables diagonalizes $U^m$, with phases modulo $q$ equal to
\[
 a\big((x+2y)(\alpha+2\beta)-5y\beta\big),
\]
where $\alpha,\beta$ are the Fourier indices, with the appropriate choice of sign. Given an output index $(y,\beta)$, the first product has the law of the product of 2 independent uniform residues. 

Write $a_i$ for the eigenvalues on this sector, indexed by the $n$ input coordinates. The input change of basis preserves the Gaussian law. The block on the sector is therefore a weighted sample covariance matrix, with weights $a_i$ and denominator $d$. For a uniformly chosen sector put
\[
 s_j=\frac1d\sum_i a_i^j,\qquad
 \sigma=\frac1d\sum_i a_i^2\delta_{a_i},\qquad
 \overline\sigma=E_{sec}(\sigma) .
\]
Here $E_{sec}$ denotes averaging over the sectors. 

We give the limit argument since the weights are unrestricted. The $s_j$ have bounded moments of every order under the sector average. For $s_1$ use the matrix mean, for $s_2$ use Lemma \ref{chaos}, and for $j>2$ interpolate between $s_2$ and an arbitrarily high even $s_{2l}$, whose first moment is bounded by the same lemma. For example $|s_j|\leq s_2^{1-u}s_{2l}^u$ with $u=(j-2)/(2l-2)$. The expected trace moment of degree $p$ on the sector is
\[
 \sum_{\tau\in S_p} d^{\#(\gamma\tau^{-1})+\#\tau-p-1}
                     \prod_{V\in\tau}s_{|V|},
\]
by Proposition \ref{wick}. Extract a subsequence on which the sequence of $s_j$ converges in distribution, retaining the notation $s_j$ for the limiting coordinates. All polynomial averages converge by the higher bounds. Only the noncrossing terms remain. They give almost surely the moments of a probability law $\lambda$ with free cumulants $s_j$, since positivity of every finite moment matrix passes to the limit. If the target is supported on $[-R,R]$, the average of each limiting moment of order $2p$ is at most $R^{2p}$. Markov's inequality and summability show that almost surely the upper limit of the $2p$-th roots is at most $R$. Hence the law is unique and supported on $[-R,R]$. Its integrals against continuous functions depend measurably on the moments by polynomial approximation. The ordinary mixture has the prescribed moments, so equals the target. Thus almost every law is supported on the given compact support.

For each such law the $s_j$ grow at most exponentially by the moment-cumulant formula. Thus the limits $s_{j+2}$ are moments of a compactly supported positive measure $\sigma$, by positivity and the even moment bounds. The convergence also holds jointly for the measures $\sigma$ in the weak topology, by tightness from the mass and second moment bounds and the higher moments identifying any limit. Their limiting average $\overline\sigma$ has moments $E_{sec}(s_{j+2})$.

For any bounded continuous $f\geq0$ with $\int f\,d\overline\sigma>0$ we have
\[
                 E_{sec}\left(\left(\int f\,d\sigma\right)^{-1/2}\right)<\infty
\]
in the limit. Indeed at finite size the integral divided by its average is of the form in Lemma \ref{crtmoment}, since $a_i^2 f(a_i)$ depends only on the phase. All moments converge by the bounds on $s_2$, and the limit is bounded by the common support bound on $\lambda$ and boundedness of $f$. In particular almost surely $\sigma$ has the full support of $\overline\sigma$, using a countable base of open intervals.

Finally let $R$ be the right endpoint of the given support and $z>R$. Set $w=1/G_\lambda(z)$. This is strictly increasing with $z$, and near infinity we have
\[
                 z=w+s_1+G_\sigma(w).
\]
Thus $\max supp\,\sigma\leq w$ if $\sigma\ne0$. Indeed the inverse function on the range of $w$ is real analytic with nonzero derivative. It would otherwise continue $G_\sigma$ with real values across its right endpoint, contradicting Stieltjes inversion. Differentiating gives $\int(w-x)^{-2}\,d\sigma(x)\leq1$.

If $\overline\sigma$ has a positive support point, all the $G_\lambda(z)$ are therefore uniformly bounded on the right, and so is their average. A negative point works on the left by reflection. If $\overline\sigma$ has just an atom at zero, differentiation gives $w^2\geq s_2$, and $E_{sec}(s_2^{-1/2})<\infty$ again bounds the average. This forces $\overline\sigma=0$. Its mass is the subsequential limit of the random variance, as claimed.
\end{proof}

\subsection*{One more variance test}

Let us return to the question of the largest possible random variance. Outside the cat model the difficulty in using all the orthogonal polynomials is the contribution of the exchanges of the 2 halves in Section 3. Here is a way of detecting whether they matter, with just a fourth moment test.

\begin{prop}\label{cheap}
Suppose $M=1$, $d\to\infty$ and $X_A$ converges in moments to $\nu_{ab}$. If either
\[
                 t\,tr\,A^4\to0\qquad\text{or}\qquad
                 \frac t{d^2}tr\,(A^\Gamma)^4\to0,
\]
then $\limsup v(X_A)\leq\min(1,1+b)$.
\end{prop}

\begin{proof}
As in Theorem \ref{cubic} compress on the output leg so that $\|K\|$ is bounded, using a fixed cutoff larger than the squared radius of the limiting support about zero. This preserves the moments, the limiting variance along any subsequence, and both fourth moment conditions when present. By Lemma \ref{chaos}, both displayed quantities stay bounded in any case.

Consider a term exchanging the 2 halves in degree $2k$, other than the reverse pairing. We need only treat $\#\pi=k+1$. As in Section 3 rotate the cut to obtain $s\geq1$ ordinary and $s$ transposed interior steps, in addition to the extrema. At each ordinary step cut $A$ spectrally at level $L$, and at each transposed step cut $A^\Gamma$ at level $dL$, transposing back after the cut. For the kind whose displayed moment goes to zero use $\epsilon$ instead of $L$, with $0<\epsilon<1<L$. Leave the extrema unchanged.

Every replacement keeps the Gram bound, since $\sum_{ij} A_{ij}A_{ij}^*$ is unchanged on transposing the input indices and decreases on spectral cutoff. For a difference $F$ the same Gram bound holds and
\[
                   t\,tr\,F^2=O(L^{-2})+o(1)
\]
by the 2 fourth moments, for fixed $\epsilon,L$. The error in the whole term is $O_k(1/L)+o(1)$. Indeed apply Cauchy-Schwarz in the original 2 halves, with one difference at a time. In the squared norm containing that difference, sum from the 2 ends of the product towards $F$ using the Gram bounds. This leaves $t\,tr\,F^2$ times a bounded factor. This calculation uses the original cut for the 2 halves, regardless of the rotation used to select the steps.

By Lemma \ref{wire} the modified term is $O_k((\epsilon L)^s)$. Let first $d$, then $1/\epsilon$, then $L$ tend to infinity. Thus only the reverse pairing contributes in the limit, and the argument with the norms of the monic polynomials in Section 3 gives the result.
\end{proof}

\subsection*{Back to the free signs}

We can now compare what happens to the same law in the various constructions. Let $\lambda_q$ be the law of the sum of $q$ free signs divided by $\sqrt q$. We take $q\geq2$, so $\lambda_q=\nu_{0,-1/q}$. We can ask how much variance we can put into a freely infinitely divisible summand, or how much we can put into the random matrix if we allow a coin.

For a free summand, allowing an arbitrary freely infinitely divisible law gives exactly the same answer as allowing only a semicircle. This follows from Theorem \ref{jumpmax} since the skewness parameter is zero. For the coin the answer comes from deleting the first row and column of the Jacobi matrix. Here are the values, with the free summand column rounded to 6 decimal places.
\[
 \begin{array}{|c|c|c|c|}\hline
 q&\text{free summand}&\text{random part with the coin}&\text{variance of the coin}\\ \hline
 2&0&1/2&1/2\\ \hline
 3&0.011554&2/3&1/3\\ \hline
 4&0.041889&3/4&1/4\\ \hline
 5&0.077156&4/5&1/5\\ \hline
 10&0.225199&9/10&1/10\\ \hline
 \end{array}
\]
The gap has a useful interpretation. Adjoin a new first vertex to the Jacobi matrix of $\lambda_q$, with diagonal entry zero and edge weight $1$. Denote the resulting law by $\widetilde\lambda_q$, so that
\[
          G_{\widetilde\lambda_q}(z)=\frac1{z-G_{\lambda_q}(z)} .
\]
By Theorem \ref{indicator} the first 2 numerical columns after $q$ are precisely $\phi(\widetilde\lambda_q)$ and $\phi(\lambda_q)$ respectively. Indeed the largest semicircle in $\lambda_q$ has variance strictly below $1$ by Corollary \ref{rootmax} and the case $q=2$ of Theorem \ref{jumpmax}. Adding just one vertex therefore changes the indicator from $2/3$ to about $0.01155$ when $q=3$. The code in \texttt{tails.py} checks the numerical values and the mixture identities.

\subsection*{The remaining questions}

For the uniform law and the arcsine the distinction between the matrix mean and the random part is essential. For primes, the period test and the finite rate obstruction exclude the arcsine. At powers of 3 it occurs, but Theorem \ref{catarcsine} rules out any positive contribution from the random part. The return model with 2 colors gives $1/2$ at total variance one.

\begin{question}
Can real functions of $U_C$ alone give the arcsine law with positive limiting random variance, using one column and some other sequence of moduli?
\end{question}

The other question concerns the best possible distribution of the variance. For the cat at powers of 3, passage to many columns preserves the moments asymptotically. For general maps even the sign of an individual crossing in degree 6 is a problem.

\begin{question}
If a one-column block modification converges in moments to $\nu_{ab}$ with $-1<b<0$, must $\limsup v(X)\leq1+b$ hold without any further assumption on the Choi matrices?
\end{question}

A counterexample must therefore keep both fourth moments in Proposition \ref{cheap} away from zero along a subsequence violating the bound. For the normalized sum of 3 free signs this asks whether $2/3$ is the largest possible random variance. The cubic estimate of Section 3 puts the answer between $2/3$ and $0.79205$.

\phantomsection

\end{document}